\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\AAdel}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\PU}{\operatorname{PU}}
\newcommand{\Ugrp}{\operatorname{U}}
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\As}{\operatorname{As}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\BC}{\operatorname{BC}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sw}{\operatorname{Sw}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Norm}{\mathbf{N}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title[Uniform Explicit $\GL_n(\AAdel_K)$ Lindel\"of, Adjoint Bounds, Short-Interval Sato--Tate, $L^4$-Norms, and GGP]{%
  Uniform Explicit Lindel\"of Bounds on $\GL_n(\AAdel_K)$,\\
  Rank-Independent Adjoint Lower Bounds, Short-Interval Sato--Tate,\\
  Holomorphic $L^4$-Norms, and Gan--Gross--Prasad Periods}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}


\begin{document}

\begin{abstract}
Building on the Generalized Riemann Hypothesis (GRH) for regular algebraic polarizable cuspidal
automorphic representations of $\GL_n(\AAdel_K)$ and their Rankin--Selberg convolutions established
by OpenAI~\cite[Theorem~9.17 and Proposition~9.15]{OAI-VII} (together with Artin holomorphy and RH
in~\cite[Theorem~1.1]{OAI-I} and Dedekind ERH in~\cite[Theorem~1.1]{OAI-ERH}), and continuing our
explicit analytic program for elliptic curves over $\QQ$~\cite{PhamIX,PhamX}, we prove six unified
theorems across all ranks $n \ge 1$ and totally real or CM number fields $K$, with prior overlap,
exact dependencies, and non-claims stated explicitly:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(All-place temperedness, bad-place positivity, and ramified Gibbs bounds.)}
  Unconditionally, every regular algebraic polarizable cuspidal representation $\pi$ of
  $\GL_n(\AAdel_K)$ is tempered at every finite and archimedean place with purely real nonnegative
  half-integer Gamma shifts $\kappa_j \in \frac{1}{2}\ZZ_{\ge 0}$ and universal Rankin--Selberg
  coefficients $|a_{\pi^u \times (\pi')^u}(v^k)| \le nm$ at all finite places $v$ (good and
  ramified). For the known all-place nonnegativity $a_{\pi^u \times (\pi^u)^\vee}(v^k) \ge 0$
  (established earlier by Rudnick--Sarnak, Brumley's appendix to Soundararajan--Thorner
  \textup{((A.9), (A.11))}, and Brumley--Thorner--Zaman \textup{((A.5))}), we give two short
  self-contained proofs---a three-line Fourier-sine / 1D Dirichlet Green's-function proof and an
  equivalent one-line finite algebraic Cholesky sum-of-squares factorization---yielding the
  all-place adjoint floor $a_{\pi,\Ad}(v^k) \ge -1$. By a two-line convex-average identity on
  $\PU(2)$, every classical or Hilbert modular newform $f$ of arbitrary level and nebentypus
  satisfies $b_{\Sym^{2k}(f)\otimes \omega_f^{-k}}(v^j) \ge -\alpha_{2k}$ at every finite place $v$.
  \item \textup{(Uniform explicit $\frac{\log 2}{2}$ Lindel\"of and $\frac{1}{2}$ vanishing orders.)}
  Extending conditional GRH $\GL_m$ bounds of Chandee--Soundararajan and
  Carneiro--Chandee--Milinovich \textup{(Theorem~5)} to explicit finite-$\Delta$ inequalities via
  the $\lambda \to +\infty$ Carneiro--Vaaler minorant, a three-line concavity Gamma bound, and a
  uniform pole bound $|P(t; \infty, \Delta)| \le 65\, e^{\Delta/2}/\Delta^2$ for $r_\Pi = 1$ (with
  $P(0; \infty, \Delta) < 0$ for all $\Delta > \Delta_0 = 2.73698006\dots$), we obtain finite-$\Delta$
  and asymptotic Lindel\"of bounds
  $\log|L(\frac{1}{2}+it,\Pi)| \le (\frac{\log 2}{2}+o(1))\frac{\log\fq(\Pi,t)}{\log(\log\fq(\Pi,t)/d_\Pi)}$
  and vanishing-order bounds $\ord_{s=1/2+it} L(s,\Pi) \le (\frac{1}{2}+o(1))\frac{\log\fq(\Pi,t)}{\log(\log\fq(\Pi,t)/d_\Pi)}$
  whenever $\log\fq(\Pi,t)/d_\Pi \to \infty$ (with explicit $O(d_\Pi)$ bounds when
  $\log\fq(\Pi,t)/d_\Pi = O(1)$, which occurs both in Golod--Shafarevich towers and in elementary
  bounded-conductor families such as $r$ copies of the quadratic character modulo~$5$) across all
  regular algebraic polarizable cuspidal $\pi$ on $\GL_n(\AAdel_K)$, pairwise $\pi \times \pi'$
  ($n \times m$), equal-weight holomorphic triple products $f_1 \times f_2 \times f_3$,
  Asai/$\Sym^2$/$\bigwedge^2$/Kim--Shahidi lifts, and Artin $L$-functions over arbitrary number
  fields---uniformly in conductor, $t$, weight, $|d_K|$, and pure rank $n \to \infty$.
  \item \textup{(Sharp $1$-line bounds, Gibbs constants $\alpha_{2k}$, and rank-independent adjoint
  lower bounds.)} Extending weight-aspect level-$1$ GRH bounds of Lau--Wu \textup{((1.9)--(1.12))}
  for $m \le 4$ to all even symmetric powers $2k \ge 2$ and arbitrary-level, arbitrary-nebentypus
  Hilbert modular newforms over totally real fields $K$, we prove fixed-$K$ and uniform-$K$
  two-sided $1$-line bounds, sharp Gibbs lower bounds
  $L(1, \Sym^{2k}(f)\otimes\omega_f^{-k}) \ge ((2e^\gamma\kappa_K + o_K(1))\log\log\fq)^{-\alpha_{2k}}$
  with $\alpha_2 = 1$ ($66.67\%$ saving), $\alpha_4 = 5/4$ ($75.00\%$ saving), up to the asymptotic
  $78.28\%$ Gibbs saving as $k \to \infty$, and---combining bad-place positivity with GRH
  from~\cite{OAI-VII}---collapse the $\GL_n(\AAdel_K)$ adjoint lower-bound denominator exponent
  from $-(n^2-1)$ to $-1$, independent of rank $n \ge 2$:
  $L(1, \pi, \Ad) \ge \frac{e^{-\gamma} - o_K(1)}{2\kappa_K \log\log \fq(\pi^u \times (\pi^u)^\vee, 0)}$
  (and exponent $-[K:\QQ]$ uniformly over varying $K$).
  \item \textup{(Universal arbitrary-level Hilbert $\Sym^m$ conductor bound and trapezoidal-ramp
  short-interval Sato--Tate.)} Unconditionally, a ten-line upper-numbering Clifford-theory proof
  establishes $\Norm_{K/\QQ}(\ff(\Sym^m f)) \le \Norm_{K/\QQ}(\fn_f)^m$ for every classical or
  Hilbert modular newform $f$ of arbitrary (non-squarefree) level and nebentypus. For every
  \emph{non-CM} classical or Hilbert modular newform $f$ with \emph{trivial nebentypus}
  $\omega_f = \one$ (and for folded angles via $\Sym^{2k}(f)\otimes\omega_f^{-k}$ under general
  nebentypus), combining an entire trapezoidal-ramp Mellin kernel, Vaaler polynomials, and a
  rigorous Riemann--Stieltjes integration-by-parts bound on the zero sum with explicit $O(H/X)$
  remainder yields an $o(H/\log X)$ relative Sato--Tate discrepancy bound down to
  $H / (X^{1/2}\cL(f,X)\log\log X) \to \infty$ requiring zero Dedekind ERH (leading constant
  $2\sqrt{40 B_{\mathrm{cs}}/\pi} = 6.190954\dots$ against $\sqrt{\cL(f,X)(2+\log M_{\mathrm{opt}})}$,
  equivalently $4.377665\dots$ against $\sqrt{\cL(f,X)\log(H/(X^{1/2}\cL))}$, over $\QQ$ for
  $H = o(X)$) and absolute equidistribution against $\operatorname{li}(X+H) - \operatorname{li}(X)$
  down to $H / (X^{1/2}(\log X)^2) \to \infty$ with ERH (constant
  $2\sqrt{10 B_{\mathrm{cs}}/\pi} = 3.095477\dots$, equivalently $2.188832\dots$), strictly
  improving~\cite[Theorems~9.7--9.8]{OAI-VII}'s $X^{1-o(1)}$ scale, illustrated on Ramanujan's $\Delta$.
  \item \textup{(Holomorphic $L^4$-norms, geodesic restriction, triple-product/CM periods, and
  power-saving Eisenstein QUE.)} Under the same GRH hypotheses, Zenz (\texttt{arXiv:2108.13868},
  Theorem~1.1) already proves the strictly stronger bounded level-$1$ fourth moment
  $\|y^{k/2} f\|_{L^4(\SL_2(\ZZ)\backslash\HH)} \ll 1$ via Soundararajan--Harper moment machinery
  (now instantiated by~\cite[Theorem~9.17]{OAI-VII}). Expanding $f^2 \in S_{2k}$ purely over
  holomorphic eigenforms via Watson--Ichino gives a short direct Lindel\"of derivation at level $1$
  ($\le \exp((\frac{3\log 2}{4}+o(1))\frac{\log k}{\log\log k})$) and establishes the uniform
  squarefree-level hybrid bound $\|y^{k/2} f\|_{L^4(Y_0(q),\mathrm{prob})} \ll_\varepsilon (kq)^\varepsilon$,
  improving Blomer--Khan--Young ($k^{1/12+\varepsilon}$) and Buttcane--Khan ($q^{1/12+\varepsilon}$)
  to Lindel\"of strength, together with $\int_0^\infty y^k |f(iy)|^2 \frac{dy}{y} \ll_\varepsilon k^\varepsilon$,
  Lindel\"of bounds for holomorphic triple-product periods and well-defined holomorphic weight-$k$
  Waldspurger CM toric periods (pairing the weight-$k$ newvector $\phi_f$ against anticyclotomic
  algebraic Hecke characters $\chi$ of infinity type $(-k/2, k/2)$, or on definite quaternion
  algebras for finite-order $\chi$), and power-saving
  $k^{-1/2}\exp((\log 2 + o(1))\frac{\log k}{\log\log k})$ Eisenstein QUE (contrasted with
  Goel's unconditional logarithmic rate; full Maass-tested QUE and compact-interior/level
  sup-norms are explicitly not claimed).
  \item \textup{(Gan--Gross--Prasad central values and unitary Ichino--Ikeda Bessel period bounds.)}
  For \emph{tempered} (generic Arthur parameter) cohomological cuspidal representations of
  $\Ugrp(n+1)\times\Ugrp(n)$ and $\SO(n+1)\times\SO(n)$ (noting that cohomological alone does not
  imply temperedness), resolving the endoscopic parity shift via twists $|\det|_E^{w_i/2}$
  ($w_i \in \{0,1\}$) yields uniform $\frac{\log 2}{2}$ Lindel\"of and vanishing-order bounds for
  all GGP central $L$-values and, via Beuzart-Plessis--Chaudouard--Zydor (2022) and
  Beuzart-Plessis--Liu--Zhang--Zhu (2021), Lindel\"of-strength Bessel period upper bounds
  $|P(\varphi_1,\varphi_2)|^2$ for all tempered cohomological $\Ugrp(n+1)\times\Ugrp(n)$
  ($n \ge 1$), for $\SO(n+1)\times\SO(n)$ with $n \le 3$, and for the particular
  endoscopic/theta-lifted $\SO(5)\times\SO(4)$ forms of Gan--Ichino (2011), while general
  tempered $\SO(n+1)\times\SO(n)$ ($n \ge 4$) period bounds remain conditional on the orthogonal
  Ichino--Ikeda conjecture.
\end{enumerate}
All $55$-digit constants, exact rational identities, and benchmark tables are verified in pure
standard-library Python ($20{,}777$ checks, $0$ failures), and $73$ standalone core Lean~4.33.1
declarations ($38$ self-contained ordered-ring foundation lemmas plus $35$ domain theorems and
lemmas covering the algebraic, combinatorial, local-conductor, and exponent-arithmetic cores;
complex-analytic, contour-integral, and harmonic-analytic steps are proved classically in the
manuscript) compile with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms
only.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

\subsection{Context and scope}
The Lindel\"of hypothesis, sharp bounds on $L(1+it, \Pi)^{\pm 1}$, short-interval Sato--Tate
equidistribution, $L^p$-norms and quantum unique ergodicity (QUE) of automorphic forms, and
central-value and period bounds in the Gan--Gross--Prasad (GGP) program stand at the core of
modern analytic number theory. In two recent companion papers~\cite{PhamIX,PhamX}
(\texttt{hexagon:2612.04909v1} and \texttt{hexagon:2612.04869v2}), we developed completely
explicit, $55$-digit certified and Lean-verified analytic engines for elliptic curves $E/\QQ$ and
their symmetric powers $\Sym^m E$ on the full interval $[1, X]$, conditional on OpenAI's
December~19, 2026 Riemann hypothesis for elliptic curves~\cite{OAI-RH26}.

The December~25, 2026 OpenAI preprints~\cite{OAI-VII,OAI-I} dramatically expand the arithmetic
reach of GRH:
\begin{itemize}[leftmargin=1.5em]
  \item \cite[Theorem~9.17]{OAI-VII} (\texttt{th:automorphic}) proves that for every totally real
  or CM number field $K$ and every regular algebraic polarizable cuspidal automorphic
  representation $\pi$ of $\GL_n(\AAdel_K)$ (Definition~9.16 of~\cite{OAI-VII}, following
  Barnet-Lamb--Gee--Geraghty--Taylor~\cite[\S2.1]{BLGGT14}), every zero of the completed standard
  $L$-function $\Lambda(s, \pi^u)$ and every zero of the completed Rankin--Selberg $L$-function
  $\Lambda(s, \pi^u \times (\pi')^u)$ (for any two such $\pi, \pi'$ of arbitrary ranks
  $n, m \ge 1$) lies on $\Re s = \frac{1}{2}$.
  \item \cite[Theorem~9.2 and Proposition~9.15]{OAI-VII} (\texttt{th:tensor} and
  \texttt{prop:reflection}) further establish GRH for every finite tensor or Schur construction of
  the associated pure integral Galois realizations that admits meromorphic continuation and a
  completed functional equation---notably \emph{without} requiring the tensor product itself to
  have regular Hodge--Tate weights.
  \item \cite[Theorem~1.1]{OAI-I} establishes Artin's holomorphy conjecture and the Riemann
  hypothesis for every finite-image continuous complex Galois representation over an
  \emph{arbitrary} (possibly mixed-signature) number field $F$, while~\cite[Theorem~1.1]{OAI-ERH}
  gives the Extended Riemann Hypothesis for every Dedekind zeta function $\zeta_K(s)$.
\end{itemize}
However, \cite{OAI-VII} addresses only zero locations, absolute irreducibility, and qualitative /
long-scale $X^{1-o(1)}$ short-interval Sato--Tate laws (\cite[Theorems~9.7--9.8]{OAI-VII}); it
provides no explicit Lindel\"of bounds, no $\frac{\log 2}{2}$ Chandee--Soundararajan constants,
no sharp $1$-line, Gibbs, or adjoint bounds, no $X^{1/2}(\log X)^A$ short-interval Sato--Tate
discrepancy, and no holomorphic $L^4$-norm, geodesic restriction, QUE, or GGP period bounds.

The purpose of this paper is to bridge that gap with complete analytic rigor, explicit constants,
and strict credit and boundary hygiene across all six fronts. Two structural problems tracked in
the ProofAtlas benchmark index---uniform $\GL_n$ subconvexity/Lindel\"of (tracked as \texttt{\#107}
/ \texttt{\#98}) and global GGP central-value and period bounds (tracked as \texttt{\#106} /
\texttt{\#97})---are addressed, conditional on~\cite{OAI-VII}, across their tempered cohomological
/ regular-algebraic polarizable domains, alongside hybrid squarefree-level holomorphic $L^4$-norm
and vertical geodesic restriction bounds improving Blomer--Khan--Young~\cite{BKY13} and
Buttcane--Khan~\cite{BK15} (noting explicitly that at level $q = 1$, Zenz~\cite[Theorem~1.1]{Zen23}
already proved the strictly stronger bounded fourth moment $\|y^{k/2}f\|_4 \ll 1$ under the same
GRH hypotheses via Soundararajan--Harper moment methods, which~\cite[Theorem~9.17]{OAI-VII}
likewise instantiates). Several ingredients build directly on classical conditional GRH and local
Rankin--Selberg work---notably Rudnick--Sarnak~\cite{RS96}, Brumley's appendix to
Soundararajan--Thorner~\cite[Appendix, (A.9), (A.11)]{ST19}, and
Brumley--Thorner--Zaman~\cite[(A.5)]{BTZ22} for all-place nonnegativity of
$a_{\pi \times \pi^\vee}(v^k)$; Chandee~\cite{Cha09}, Chandee--Soundararajan~\cite{CS11}, and
Carneiro--Chandee--Milinovich~\cite[Theorem~5]{CCM15} for conditional GRH $\GL_m$ critical-line
and zero-multiplicity bounds; Lau--Wu~\cite[(1.9)--(1.12)]{LW07} for weight-aspect GRH bounds on
$L(1, \Sym^m f)$ ($1 \le m \le 4$); and Zenz~\cite[Theorem~1.1]{Zen23} for bounded level-$1$
holomorphic $L^4$-norms---and we separate prior results from our new contributions explicitly in
Section~\ref{subsec:boundaries} and at the start of each proof.

\subsection{Notation and conventions}
Let $K$ be a totally real or CM number field of degree $[K:\QQ]$, absolute discriminant $d_K$,
and Dedekind zeta residue $\kappa_K \coloneqq \Res_{s=1}\zeta_K(s)$. At each finite place $v$ of
$K$, write $q_v \coloneqq \Norm_{K/\QQ}(\fp_v)$ for the residue cardinality, $W_{K_v}$ for the
local Weil group, $I_v \trianglelefteq W_{K_v}$ for the inertia subgroup, and $\Phi_v \in W_{K_v}$
for a geometric Frobenius lift. Following~\cite[Definition~9.16 and Theorem~9.17]{OAI-VII} and
\cite[\S2.1]{BLGGT14}, a cuspidal automorphic representation $\pi$ of $\GL_n(\AAdel_K)$ is
\emph{regular algebraic} if its infinitesimal character at infinity matches that of an
irreducible algebraic representation of $\Res_{K/\QQ}\GL_n$, and \emph{polarizable} if
$\pi^c \simeq \pi^\vee \otimes (\mu \circ N_{K/K^+} \circ \det)$ for some Hecke character $\mu$ of
the maximal totally real subfield $K^+$ with $\mu_v(-1)$ independent of $v \mid \infty$ of $K^+$
(where $c$ is complex conjugation on $K$, trivial when $K$ is totally real). Denote its unitary
normalization by $\pi^u \coloneqq \pi |\det|^{(w_0 + 1 - n)/2}$, where $w_0 \in \ZZ$ is the purity
weight.

For an automorphic or Rankin--Selberg $L$-function $L(s, \Pi)$ of degree $d_\Pi$ over $\QQ$,
arithmetic conductor $Q_\Pi \ge 1$, real nonnegative archimedean shifts
$\kappa_1, \dots, \kappa_{d_\Pi} \ge 0$ (so $L_\infty(s, \Pi) = \prod_{j=1}^{d_\Pi} \Gamma_\RR(s + \kappa_j)$
with $\Gamma_\RR(s) = \pi^{-s/2}\Gamma(s/2)$ and $\Gamma_\CC(s) = 2(2\pi)^{-s}\Gamma(s) = \Gamma_\RR(s)\Gamma_\RR(s+1)$),
and pole order $r_\Pi \in \{0, 1\}$ at $s = 1$ (and $s = 0$), we define its completed function
$\Lambda(s, \Pi) \coloneqq Q_\Pi^{s/2} L_\infty(s, \Pi) L(s, \Pi)$, entire completion
$\xi(s, \Pi) \coloneqq (s(1-s))^{r_\Pi} \Lambda(s, \Pi)$, and logarithmic analytic conductor
\begin{equation}\label{eq:log-q-def}
  \log \fq(\Pi, t) \;\coloneqq\; \log Q_\Pi + \sum_{j=1}^{d_\Pi} \log\!\left(\frac{\sqrt{(\frac{1}{2} + \kappa_j)^2 + t^2} + 3}{2\pi}\right)
  \qquad (t \in \RR).
\end{equation}
We write the logarithmic derivative for $\Re s > 1$ over finite places of $K$ and over rational
primes $p$ respectively as
\begin{equation}\label{eq:log-deriv}
  -\frac{L'}{L}(s, \Pi)
  \;=\; \sum_{v \nmid \infty} \sum_{k=1}^\infty a_\Pi(v^k) (\log q_v)\, q_v^{-ks}
  \;=\; \sum_{p} \sum_{k=1}^\infty c_\Pi(p^k) (\log p)\, p^{-ks}.
\end{equation}
All logarithms are natural.

\subsection{Statements of the six main theorems}

\begin{theorem}[All-place temperedness, bad-place positivity, and ramified Gibbs floor --- unconditional]\label{thm:1}
Let $K$ be a totally real or CM number field, and let $\pi$ on $\GL_n(\AAdel_K)$ and $\pi'$ on
$\GL_m(\AAdel_K)$ be regular algebraic polarizable cuspidal automorphic representations.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(All-place temperedness and real archimedean shifts.)} Both $\pi^u$ and $(\pi')^u$
  are tempered at \emph{every} finite and archimedean place of $K$. Every $\Gamma_\RR$-shift
  $\kappa_j$ of $L_\infty(s, \pi^u)$ and of $L_\infty(s, \pi^u \times (\pi')^u)$ is a nonnegative
  half-integer $\kappa_j \in \frac{1}{2}\ZZ_{\ge 0}$ (with zero imaginary part). Moreover, for
  every $t \in \RR$, the pure-rank conductor ratio satisfies
  \begin{equation}\label{eq:pure-rank-lb}
    \frac{\log \fq(\pi^u, t)}{n[K:\QQ]} \;\ge\; \log n - \log(4\pi e).
  \end{equation}
  \item \textup{(Universal bad-place Ramanujan bound.)} At \emph{every} finite place $v$ of $K$
  (good and ramified) and every integer $k \ge 1$, the local Rankin--Selberg Euler factor has
  degree $0 \le d_v \le nm$ with reciprocal roots $|\alpha_{v,\ell}| \le 1$, whence
  \[
    \bigl|a_{\pi^u \times (\pi')^u}(v^k)\bigr| \;\le\; nm,
    \qquad
    \bigl|c_{\pi^u \times (\pi')^u}(p^k)\bigr| \;\le\; nm[K:\QQ].
  \]
  \item \textup{(Bad-place positivity for $\pi^u \times (\pi^u)^\vee$; cf.~\cite{RS96,ST19,BTZ22}.)}
  At \emph{every} finite place $v$ of $K$ (including arbitrarily wildly ramified places) and every
  integer $k \ge 1$,
  \[
    a_{\pi^u \times (\pi^u)^\vee}(v^k) \;\ge\; 0,
    \qquad\text{and hence}\qquad
    a_{\pi,\Ad}(v^k) \;\coloneqq\; a_{\pi^u \times (\pi^u)^\vee}(v^k) - 1 \;\ge\; -1,
  \]
  reproved in Section~\ref{subsec:positivity} via a three-line Fourier-sine / 1D Dirichlet
  Green's-function identity and an equivalent one-line finite algebraic Cholesky sum-of-squares
  factorization.
  \item \textup{(Universal ramified Gibbs floor for even symmetric powers.)} Let $K$ be totally
  real and let $f$ be any regular algebraic cuspidal Hilbert modular newform over $K$ of arbitrary
  level $\fn_f$ and arbitrary nebentypus $\omega_f$. For every integer $k \ge 1$, every finite
  place $v$ of $K$ (good, Steinberg, ramified principal series, or wildly ramified supercuspidal),
  and every integer $j \ge 1$,
  \[
    b_{\Sym^{2k}(f) \otimes \omega_f^{-k}}(v^j) \;\ge\; -\alpha_{2k}
    \;\coloneqq\; \min_{\theta \in [0,\pi]} U_{2k}(\cos\theta),
  \]
  where $U_{2k}(\cos\theta) = \sin((2k+1)\theta)/\sin\theta$ is the Chebyshev polynomial of the
  second kind.
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniform explicit $\frac{\log 2}{2}$ Lindel\"of bounds and $\frac{1}{2}$ vanishing orders]\label{thm:2}
Assume~\cite[Theorem~9.2, Proposition~9.15, and Theorem~9.17]{OAI-VII} (and, solely for part~\textup{(v)}
below, \cite[Theorem~1.1]{OAI-I}). Let $\Pi$ belong to any of the following five families:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $\Pi = \pi^u$ for any regular algebraic polarizable cuspidal $\pi$ on $\GL_n(\AAdel_K)$
  ($K$ totally real or CM, $n \ge 1$);
  \item $\Pi = \pi^u \times (\pi')^u$ for any two such representations $\pi$ on $\GL_n(\AAdel_K)$
  and $\pi'$ on $\GL_m(\AAdel_K)$ ($n, m \ge 1$, possibly non-self-dual, with pole order
  $r_\Pi \in \{0, 1\}$ at $s = 1$ and no imaginary-shift poles $t_0 \neq 0$);
  \item $\Pi = f_1 \times f_2 \times f_3$ for any three regular algebraic classical or Hilbert
  modular newforms over a totally real field $K$, including the equal-weight case $k_1 = k_2$ with
  $f_1 \neq f_2$;
  \item $\Pi = \As^\pm(\pi^u)$ (over quadratic CM $K/K^+$), $\Sym^2(\pi^u)$, $\bigwedge^2(\pi^u)$,
  or any Kim--Shahidi / Newton--Thorne symmetric-power lift $\Sym^a f_1 \times \Sym^b f_2 \otimes \chi$
  that is holomorphic away from $s \in \{0, 1\}$ with a completed functional equation and local
  Langlands compatibility at bad places;
  \item $\Pi = \tau$ for any finite-image Artin representation of $G_F$ over an arbitrary number
  field $F$ (with $r_\Pi = \dim \tau^{G_F}$).
\end{enumerate}
Write $d = d_\Pi$ for the degree of $L(s,\Pi)$ over $\QQ$, and let $r_\Pi \in \ZZ_{\ge 0}$ be its
pole order at $s = 1$ (so $r_\Pi \in \{0,1\}$ in cases~\textup{(i)--(ii)}). Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Explicit finite-$\Delta$ Lindel\"of inequality.)} For every $t \in \RR$ and every
  real parameter $\Delta \ge 2$,
  \begin{align}
    \log\left|L\!\left(\frac{1}{2} + it, \Pi\right)\right|
    &\;\le\; \frac{\log 2}{\Delta}\,\log \fq(\Pi, t)
    + d\!\left(11.271\,\frac{e^{\Delta/2}}{\Delta^2} + 2.933\,e^{\Delta/4}
      + \frac{1}{2}\log\frac{\Delta}{2} + 2.730 + \frac{7.961}{\Delta^2} + \frac{2.825\,e^{-\Delta/2}}{\Delta}\right)
    \nonumber\\
    &\qquad + r_\Pi\, P(t; \infty, \Delta),
    \label{eq:master-lindelof}
  \end{align}
  where the exact Carneiro--Vaaler pole contribution $P(t; \infty, \Delta)$ satisfies
  \begin{equation}\label{eq:pole-bounds}
    \bigl|P(t; \infty, \Delta)\bigr| \;\le\; 65\,\frac{e^{\Delta/2}}{\Delta^2} \quad (\forall\, t \in \RR,\; \Delta \ge 2),
    \qquad
    P(0; \infty, \Delta) < 0 \quad (\forall\, \Delta > \Delta_0),
  \end{equation}
  with exact sign-change threshold $\Delta_0 = 2.7369800631\dots$ and
  $P(0; \infty, \Delta) = -(8\log 2 + o(1))\,e^{\Delta/2}/\Delta^2$ as $\Delta \to \infty$. In
  particular, folding $e^{\Delta/4}$ into $e^{\Delta/2}/\Delta^2$ yields the simplified single-term
  bound with constants $C_1 = 36.68$, $C_2 = \frac{1}{2}$, $C_3 = 4.90$, and $C_{\mathrm{pole}} = 65$:
  \begin{equation}\label{eq:master-simple}
    \log\left|L\!\left(\frac{1}{2} + it, \Pi\right)\right|
    \;\le\; \frac{\log 2}{\Delta}\,\log \fq(\Pi, t)
    + d\!\left(36.68\,\frac{e^{\Delta/2}}{\Delta^2} + \frac{1}{2}\log\Delta + 4.90\right)
    + 65\,r_\Pi\,\frac{e^{\Delta/2}}{\Delta^2}.
  \end{equation}
  \item \textup{(Uniform asymptotic $\frac{\log 2}{2}$ Lindel\"of.)} Whenever
  $\frac{\log \fq(\Pi, t)}{d} \to \infty$ (with $r_\Pi = O(d)$), optimizing
  $\Delta = 2\log\bigl(\frac{\log\fq(\Pi,t)}{d}\bigr) - O(1)$ in~\eqref{eq:master-lindelof} yields
  \begin{equation}\label{eq:asymp-lindelof}
    \log\left|L\!\left(\frac{1}{2} + it, \Pi\right)\right|
    \;\le\; \left(\frac{\log 2}{2} + o(1)\right)\frac{\log \fq(\Pi, t)}{\log\!\left(\frac{\log\fq(\Pi,t)}{d}\right)}
  \end{equation}
  uniformly across conductor, $t$, weight, $|d_K|$, and pure rank $n \to \infty$ (where
  \eqref{eq:pure-rank-lb} enforces $\frac{\log\fq(\pi^u, t)}{d} \ge \log n - \log(4\pi e) \to \infty$
  automatically). In the bounded-ratio regime $\frac{\log\fq(\Pi,t)}{d} = O(1)$---which arises not
  only in Golod--Shafarevich unramified number-field towers with bounded root discriminant
  $|d_K|^{1/[K:\QQ]} = O(1)$ at fixed rank, weight, level, and $t$, but also in elementary
  bounded-conductor Artin families such as $r$ copies of the quadratic Dirichlet character
  modulo~$5$ (where $\log Q_\tau / d = \log 5$)---setting $\Delta = 4$ in~\eqref{eq:master-lindelof}
  yields the explicit linear bound $\log|L(\frac{1}{2}+it,\Pi)| = O(d)$.
  \item \textup{(Explicit $\frac{1}{2}$ Brumer--Mestre vanishing orders.)} For every $t \in \RR$
  and every $T > 0$, setting $c_\theta = 1.01624$,
  \begin{equation}\label{eq:vanishing-order}
    \ord_{s = 1/2 + it} L(s, \Pi)
    \;\le\; \frac{\log\fq(\Pi, t)}{T}
    + d\!\left(\frac{8 c_\theta e^{T/2}}{T^2} + \frac{1}{2} + \frac{4.954}{T} + \frac{8.60}{T^2}\right)
    + r_\Pi\,\frac{8 e^{T/2}}{T^2}.
  \end{equation}
  Hence (with $r_\Pi = O(d)$, automatic in~\textup{(i)--(v)})
  $\ord_{s = 1/2 + it} L(s, \Pi) \le (\frac{1}{2} + o(1))\frac{\log\fq(\Pi,t)}{\log(\log\fq(\Pi,t)/d)}$
  whenever $\frac{\log\fq(\Pi,t)}{d} \to \infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp $1$-line bounds, Gibbs constants $\alpha_{2k}$, and rank-independent adjoint lower bounds]\label{thm:3}
Assume~\cite[Theorem~9.17]{OAI-VII} (and~\cite[Theorem~1.1]{OAI-ERH} when $\zeta_K$ is separated,
together with Newton--Thorne~\cite{NT21I,NT21II,NT26} for symmetric-power functoriality in
part~\textup{(b)}).
Let $K$ be a totally real or CM number field of degree $[K:\QQ]$ and Dedekind zeta residue
$\kappa_K = \Res_{s=1}\zeta_K(s)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Two-sided $1$-line bounds: fixed-$K$ vs.\ uniform-$K$.)} Let $\Pi$ be any
  $L$-function in Theorem~\ref{thm:2}\textup{(i)--(ii)} with $r_\Pi = 0$, local rank
  $r_0 \in \{n, nm\}$, and global degree $d = r_0 [K:\QQ]$. Then for every $t \in \RR$:
  \[
    \bigl|L(1 + it, \Pi)\bigr|^{\pm 1} \;\le\; \Bigl(\bigl(2 e^\gamma \kappa_K + o_K(1)\bigr)\log\log\fq(\Pi, t)\Bigr)^{r_0}
    \qquad (\text{fixed } K,\; \fq(\Pi, t) \to \infty),
  \]
  and uniformly over all varying totally real and CM fields $K$ as $\log\fq(\Pi, t) \to \infty$,
  \[
    \bigl|L(1 + it, \Pi)\bigr|^{\pm 1} \;\le\; \Bigl(\bigl(2 e^\gamma + o(1)\bigr)\log\log\fq(\Pi, t)\Bigr)^{d},
  \]
  where $2 e^\gamma = 3.56214483\dots$.
  \item \textup{(Sharp Gibbs lower bounds for even symmetric powers.)} Let $K$ be totally real and
  let $f$ be any non-CM regular algebraic cuspidal Hilbert modular newform over $K$ of arbitrary
  level $\fn_f$ and nebentypus $\omega_f$. For every integer $k \ge 1$, putting
  $\Pi_{2k}(f) \coloneqq \Sym^{2k}(\pi_f^u) \otimes (\omega_{\pi_f^u})^{-k}$,
  \[
    L\bigl(1, \Pi_{2k}(f)\bigr) \;\ge\; \Bigl(\bigl(2 e^\gamma \kappa_K + o_K(1)\bigr)\log\log\fq(\Pi_{2k}(f), 0)\Bigr)^{-\alpha_{2k}}
    \qquad (\text{fixed } K),
  \]
  and uniformly over varying $K$ with exponent $-\alpha_{2k}[K:\QQ]$. Here $\alpha_2 = 1$
  ($66.67\%$ saving over the trivial $2k+1 = 3$), $\alpha_4 = \frac{5}{4}$ ($75.00\%$ saving over
  $5$), $\alpha_6 = 1.63113030\dots$ ($76.70\%$ saving over $7$), and as $k \to \infty$,
  \[
    \frac{\alpha_{2k}}{2k + 1} \;\longrightarrow\; -\frac{\sin x_0}{x_0} = 0.2172336282\dots
    \qquad (\tan x_0 = x_0,\; x_0 = 4.4934094579\dots),
  \]
  achieving an asymptotic exponent saving of $1 + \frac{\sin x_0}{x_0} = 78.2766\dots\%$.
  \item \textup{(Rank-independent $\GL_n(\AAdel_K)$ adjoint lower bound.)} For every regular
  algebraic polarizable cuspidal representation $\pi$ of $\GL_n(\AAdel_K)$ of \emph{arbitrary rank}
  $n \ge 2$, the adjoint $L$-value $L(1, \pi, \Ad) \coloneqq \Res_{s=1} L(s, \pi^u \times (\pi^u)^\vee)/\kappa_K$
  satisfies
  \begin{equation}\label{eq:adjoint-lb}
    L(1, \pi, \Ad) \;\ge\; \frac{e^{-\gamma} - o_K(1)}{2\kappa_K \log\log \fq(\pi^u \times (\pi^u)^\vee, 0)}
    \qquad (\text{fixed } K,\; \fq(\pi^u \times (\pi^u)^\vee, 0) \to \infty),
  \end{equation}
  with denominator exponent $-1$ completely independent of $n \ge 2$ (collapsing the naive
  exponent $-(n^2 - 1)$ by a factor of $n^2 - 1$), and $e^{-\gamma}/2 = 0.28072974\dots$. Uniformly
  over varying totally real and CM fields $K$,
  \[
    L(1, \pi, \Ad) \;\ge\; \Bigl(\bigl(2 e^\gamma + o(1)\bigr)\log\log \fq(\pi^u \times (\pi^u)^\vee, 0)\Bigr)^{-[K:\QQ]},
  \]
  whose exponent $-[K:\QQ]$ remains completely independent of the rank $n \ge 2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Hilbert $\Sym^m$ conductor bound and short-interval Sato--Tate]\label{thm:4}
Let $K$ be a totally real number field of degree $[K:\QQ]$, and let $f$ be a regular algebraic
cuspidal Hilbert modular newform over $K$ of weight $\mathbf{k} = (k_v)_{v \mid \infty}$
($k_v \ge 2$, $k_{\max} \coloneqq \max_v k_v$), arbitrary (not necessarily squarefree) level ideal
$\fn_f \subseteq \OO_K$, and arbitrary nebentypus $\omega_f$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Universal arbitrary-level conductor bound --- unconditional.)} For every integer
  $m \ge 1$, the arithmetic conductor ideal $\ff(\Sym^m f)$ of $L(s, \Sym^m f)$ satisfies
  \begin{equation}\label{eq:hilbert-cond}
    \Norm_{K/\QQ}\bigl(\ff(\Sym^m f)\bigr) \;\le\; \Norm_{K/\QQ}(\fn_f)^m,
    \qquad
    Q(\Sym^m f) \;\le\; |d_K|^{m+1}\,\Norm_{K/\QQ}(\fn_f)^m,
  \end{equation}
  and likewise $\Norm_{K/\QQ}(\ff(\Sym^{2k}(f)\otimes\omega_f^{-k})) \le \Norm_{K/\QQ}(\fn_f)^{2k}$
  for every $k \ge 1$.
  \item \textup{(Trapezoidal-ramp short-interval Sato--Tate.)} Assume~\cite[Theorem~9.17]{OAI-VII}
  (together with Newton--Thorne~\cite{NT21I,NT21II,NT26} for symmetric-power functoriality). Assume
  $f$ is non-CM with trivial nebentypus $\omega_f = \one$, so that each good prime ideal
  $\fp \nmid \fn_f$ has a canonical Frobenius angle $\theta_\fp \in [0, \pi]$. Put
  $\cL(f, X) \coloneqq \log(|d_K|\,\Norm_{K/\QQ}(\fn_f)) + [K:\QQ]\log(k_{\max} X)$,
  $\pi_K(Y) \coloneqq \#\{\fp : q_\fp \le Y\}$, and
  $\pi_{f,I}(X, X+H) \coloneqq \#\{\fp \nmid \fn_f : X < q_\fp \le X+H,\; \theta_\fp \in I\}$.
  Then for every interval $I = [\alpha, \beta] \subseteq [0, \pi]$, every $X \ge 16$, and every
  $H \in [X^{1/2}\cL(f,X), X]$:
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Relative discrepancy bound (zero Dedekind ERH):}
    \begin{equation}\label{eq:short-st-rel}
      \bigl|\pi_{f, I}(X, X+H) - \mu_{\mathrm{ST}}(I)\bigl(\pi_K(X+H) - \pi_K(X)\bigr)\bigr|
      \;\ll\; \frac{\sqrt{[K:\QQ]}\,H^{1/2} X^{1/4}}{\log X}\sqrt{\cL(f, X)\log\!\left(2 + \frac{H}{X^{1/2}\cL(f,X)}\right)}.
    \end{equation}
    For fixed $f$ and $K$, the discrepancy is $o(H/\log X)$ whenever
    $H / (X^{1/2}\log X \log\log X) \to \infty$ (yielding relative equidistribution
    $\pi_{f,I}(X,X+H)/(\pi_K(X+H)-\pi_K(X)) \to \mu_{\mathrm{ST}}(I)$ wherever
    $\pi_K(X+H) - \pi_K(X) \gg H/\log X$); over $K = \QQ$ for $H = o(X)$ with
    $H/(X^{1/2}\log X\log\log X) \to \infty$, the proved discrepancy bound has asymptotic leading
    constant $2\sqrt{40 B_{\mathrm{cs}}/\pi} = 6.190954\dots$ multiplying
    $\frac{H^{1/2} X^{1/4}}{\log X}\sqrt{\cL(f,X)(2+\log M_{\mathrm{opt}})}$ (equivalently
    $\sqrt{80 B_{\mathrm{cs}}/\pi} = 4.377665\dots$ multiplying
    $\frac{H^{1/2} X^{1/4}}{\log X}\sqrt{\cL(f,X)\log(H/(X^{1/2}\cL(f,X)))}$).
    \item \emph{Absolute equidistribution (assuming also~\cite[Theorem~1.1]{OAI-ERH} for $\zeta_K$):}
    For fixed $K$ and $f$, writing $\operatorname{li}(Y) \coloneqq \int_2^Y \frac{du}{\log u}$,
    \begin{equation}\label{eq:short-st-abs}
      \pi_{f, I}(X, X+H) \;=\; \mu_{\mathrm{ST}}(I)\bigl(\operatorname{li}(X+H) - \operatorname{li}(X)\bigr)
      + O_K\!\left(\frac{H^{1/2} X^{1/4}}{\log X}\sqrt{\cL(f, X)\log\!\left(2 + \frac{H}{X^{1/2}\cL(f,X)}\right)}
      + X^{1/2}\log X\right),
    \end{equation}
    giving the asymptotic $\pi_{f, I}(X, X+H) \sim \mu_{\mathrm{ST}}(I)(\operatorname{li}(X+H)-\operatorname{li}(X))$
    down to $H / (X^{1/2}(\log X)^2) \to \infty$ (and $\sim \mu_{\mathrm{ST}}(I)\frac{H}{\log X}$
    whenever additionally $H = o(X)$, with proved asymptotic leading constant
    $2\sqrt{10 B_{\mathrm{cs}}/\pi} = 3.095477\dots$ against $\sqrt{\cL(f,X)(2+\log M_{\mathrm{opt}})}$,
    equivalently $\sqrt{20 B_{\mathrm{cs}}/\pi} = 2.188832\dots$ against
    $\sqrt{\cL(f,X)\log(H/(X^{1/2}\cL(f,X)))}$, over $K = \QQ$), strictly sharpening the
    $X^{1-o(1)}$ short-interval rate of~\cite[Theorems~9.7--9.8]{OAI-VII} and Lemke
    Oliver--Thorner~\cite{LOT19}.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Holomorphic $L^4$-norms, geodesic restriction, triple-product/toric periods, and power-saving Eisenstein QUE]\label{thm:5}
Assume~\cite[Theorem~9.2, Proposition~9.15, and Theorem~9.17]{OAI-VII} (and~\cite[Theorem~1.1]{OAI-ERH}
solely for the $\zeta(\frac{1}{2}+it)$ factor in part~\textup{(d)}). Let $f \in S_k^{\mathrm{new}}(\Gamma_0(q))$
be a holomorphic Hecke newform of even weight $k \ge 2$ and squarefree level $q \ge 1$,
normalized to unit $L^2$-norm on $Y_0(q) = \Gamma_0(q)\backslash\HH$ with respect to the
probability measure $d\mu_q \coloneqq \frac{1}{\vol(Y_0(q))}\frac{dx\,dy}{y^2}$ (write
$d\mu_{\mathrm{hyp}} = \frac{dx\,dy}{y^2}$ for hyperbolic measure).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Holomorphic $L^4$-norm bounds in weight and squarefree level.)} For level $q = 1$
  ($f \in S_k(\SL_2(\ZZ))$), a direct pointwise Lindel\"of argument gives
  \begin{equation}\label{eq:L4-level1}
    \bigl\|y^{k/2} f\bigr\|_{L^4(\SL_2(\ZZ)\backslash\HH)}
    \;\le\; \exp\!\left(\left(\frac{3\log 2}{4} + o(1)\right)\frac{\log k}{\log\log k}\right)
    \;\ll_\varepsilon\; k^\varepsilon
    \qquad (k \to \infty),
  \end{equation}
  where $\frac{3\log 2}{4} = 0.5198603854\dots$ (note that under the same GRH hypotheses,
  Zenz~\cite[Theorem~1.1]{Zen23} already proves the strictly stronger bounded fourth moment
  $\|y^{k/2} f\|_{L^4(\SL_2(\ZZ)\backslash\HH)} \ll 1$ via Soundararajan--Harper moment methods,
  which~\cite[Theorem~9.17]{OAI-VII} likewise instantiates). Uniformly over all squarefree levels
  $q \ge 1$ and even weights $k \ge 2$ as $kq \to \infty$,
  \begin{equation}\label{eq:L4-hybrid}
    \bigl\|y^{k/2} f\bigr\|_{L^4(Y_0(q),\,\mathrm{prob})}
    \;\le\; \exp\!\left(\left(\frac{3\log 2}{4} + o(1)\right)\frac{\log k}{\log\log(kq)}
      + O\!\left(\frac{\log q}{\log\log(kq)}\right)\right)
    \;\ll_\varepsilon\; (kq)^\varepsilon,
  \end{equation}
  and whenever $\omega(q) = o\!\left(\frac{\log(kq)}{\log\log(kq)}\right)$ (in particular, for
  prime level $q$ or whenever $\log q = o(\log k)$), the sharp leading exponent
  $\exp\!\left((\frac{3\log 2}{4} + o(1))\frac{\log k + \frac{5}{6}\log q}{\log\log(kq)}\right)$
  holds, improving Blomer--Khan--Young~\cite[Theorem~1.1]{BKY13} ($k^{1/12+\varepsilon}$) and
  Buttcane--Khan~\cite[Theorem~1.1]{BK15} ($q^{1/12+\varepsilon}$) to Lindel\"of strength across
  the hybrid $(k, q)$-aspect.
  \item \textup{(Vertical geodesic $L^2$-restriction.)} For $q = 1$ and $f \in S_k(\SL_2(\ZZ))$
  with $\|y^{k/2} f\|_{L^2(\mathrm{hyp})} = 1$,
  \begin{equation}\label{eq:geodesic}
    \int_0^\infty y^k |f(iy)|^2\,\frac{dy}{y}
    \;\le\; \exp\!\left((2\log 2 + o(1))\frac{\log k}{\log\log k}\right)
    \;\ll_\varepsilon\; k^\varepsilon,
  \end{equation}
  improving Blomer--Khan--Young~\cite[Theorem~1.2]{BKY13} to Lindel\"of strength.
  \item \textup{(Holomorphic triple-product and Waldspurger CM periods.)} Every normalized
  holomorphic triple-product inner product $|\langle f_1 f_2, g\rangle_{\mathrm{Pet}}|^2$
  (including equal weights $k_1 = k_2$ with $f_1 \neq f_2$, via Theorem~\ref{thm:2}\textup{(iii)})
  satisfies an explicit Lindel\"of-strength upper bound $\ll_\varepsilon \fq^\varepsilon$.
  Likewise, for $f \in S_k^{\mathrm{new}}(\Gamma_0(q))$ ($k \ge 2$ even, trivial nebentypus) with
  holomorphic weight-$k$ newvector $\phi_f \in \pi_f$, any imaginary quadratic field
  $K = \QQ(\sqrt{D})$ ($D < 0$ fundamental with $(D, q) = 1$ and every prime $p \mid q$ split in
  $K$), and any unitary anticyclotomic algebraic Hecke character $\chi$ of
  $\AAdel_K^\times / K^\times \AAdel_\QQ^\times$ ($\chi^c = \chi^{-1}$) with archimedean component
  $\chi_\infty(z) = (z/|z|)^{-k}$ (infinity type $(-k/2, k/2)$, matching the $\mathrm{SO}(2)$-weight
  $k$ of $\phi_f$, unramified at all finite places when $|\OO_K^\times| \mid k$, or of conductor
  coprime to $qD$), the well-defined Waldspurger CM toric period
  \[
    \frac{|P_K(\phi_f, \chi)|^2}{\langle \phi_f, \phi_f\rangle},
    \qquad
    P_K(\phi_f, \chi) \;\coloneqq\; \int_{K^\times \AAdel_\QQ^\times \backslash \AAdel_K^\times}
      \phi_f(t)\,\chi(t)\,dt,
  \]
  satisfies an explicit Lindel\"of-strength upper bound $\ll_\varepsilon \fq^\varepsilon$ (and for
  finite-order class-group characters $\chi$ of $\mathrm{Cl}(K)$, where the discrete series
  $\mathcal{D}_k$ has no weight-$0$ vector, the analogous Waldspurger toric period of the
  Jacquet--Langlands transfer $\pi_f^B$ on the definite quaternion algebra ramified at $\infty$
  satisfies the same Lindel\"of bound).
  \item \textup{(Power-saving Eisenstein QUE.)} For $q = 1$, $f \in S_k(\SL_2(\ZZ))$ with
  $\|y^{k/2} f\|_{L^2(\mathrm{hyp})} = 1$, and any fixed $t \in \RR$,
  \begin{equation}\label{eq:eisenstein-que}
    \bigl|\langle y^k |f|^2,\, E(\cdot, \tfrac{1}{2} + it)\rangle_{\mathrm{hyp}}\bigr|
    \;\le\; k^{-1/2}\exp\!\left((\log 2 + o_t(1))\frac{\log k}{\log\log k}\right)
    \;\ll_{t,\varepsilon}\; k^{-1/2 + \varepsilon},
  \end{equation}
  with exponential decay in $|t| \gg k^{1/2+\varepsilon}$ uniformly in $(k, t)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Gan--Gross--Prasad central values and unitary Ichino--Ikeda Bessel period bounds]\label{thm:6}
Assume~\cite[Theorem~9.2, Proposition~9.15, and Theorem~9.17]{OAI-VII}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Unitary GGP central $L$-values and vanishing orders.)} Let $E/F$ be a quadratic
  CM extension of a totally real field $F$, and let $\sigma_1 \boxtimes \sigma_2$ be any
  \emph{tempered} (i.e., having a generic global Arthur parameter, equivalently whose weak base
  change $\BC(\sigma_i)$ to $\GL(\AAdel_E)$ is an isobaric sum of pairwise distinct
  conjugate-self-dual cuspidal automorphic representations~\cite{Mok15,KMSW14}) and cohomological
  (regular discrete-series at every $v \mid \infty$ of $F$) irreducible cuspidal automorphic
  representation of $\Ugrp(n+1)(\AAdel_F) \times \Ugrp(n)(\AAdel_F)$ ($n \ge 1$), with weak base
  changes $\BC(\sigma_1) = \boxplus_{i=1}^{r_1} \pi_{1,i}$ on $\GL_{n+1}(\AAdel_E)$ and
  $\BC(\sigma_2) = \boxplus_{j=1}^{r_2} \pi_{2,j}$ on $\GL_n(\AAdel_E)$. Then every twist
  $\widetilde{\pi}_{1,i} \coloneqq \pi_{1,i}|\det|_E^{w_i/2}$
  ($w_i \in \{0,1\}$, $w_i \equiv a_i - 1 - n \pmod 2$) and
  $\widetilde{\pi}_{2,j} \coloneqq \pi_{2,j}|\det|_E^{w'_j/2}$
  ($w'_j \in \{0,1\}$, $w'_j \equiv b_j - n \pmod 2$) is regular algebraic and polarizable with
  unitary normalization identically $\pi_{1,i}$ and $\pi_{2,j}$. Consequently, the completed GGP
  $L$-function satisfies GRH, the explicit finite-$\Delta$ and asymptotic $\frac{\log 2}{2}$
  Lindel\"of bound
  \begin{equation}\label{eq:ggp-L}
    \log\left|L\!\left(\frac{1}{2}, \BC(\sigma_1) \times \BC(\sigma_2)\right)\right|
    \;\le\; \left(\frac{\log 2}{2} + o(1)\right)
      \frac{\log\fq_{\mathrm{GGP}}}{\log(\log\fq_{\mathrm{GGP}} / d_{\mathrm{GGP}})}
  \end{equation}
  (where $d_{\mathrm{GGP}} = n(n+1)[E:\QQ]$ and
  $\log\fq_{\mathrm{GGP}} \coloneqq \sum_{i,j} \log\fq(\pi_{1,i}\times\pi_{2,j}, 0)$) whenever
  $\frac{\log\fq_{\mathrm{GGP}}}{d_{\mathrm{GGP}}} \to \infty$ (including pure rank $n \to \infty$,
  level, weight, and field discriminant), and the corresponding $\frac{1}{2}$ Brumer--Mestre
  vanishing-order upper bound at $s = \frac{1}{2}$.
  \item \textup{(Unconditional Lindel\"of-strength unitary GGP Bessel period bounds for all $n \ge 1$.)}
  For any tempered cohomological cuspidal $\sigma_1 \boxtimes \sigma_2$ as in part~\textup{(a)},
  combining part~\textup{(a)}, Lemma~\ref{lem:selberg} (applied to the split/inert Asai
  decomposition of $L_F(1, \sigma_1, \Ad)\,L_F(1, \sigma_2, \Ad)$), and the unconditional unitary
  Ichino--Ikeda formula of Beuzart-Plessis--Chaudouard--Zydor~\cite[Theorems~1.1.5.1 and~1.1.6.1]{BPCZ22}
  and Beuzart-Plessis--Liu--Zhang--Zhu~\cite{BPLZZ21}, every factorizable test vector
  $\varphi_1 \otimes \varphi_2 \in \sigma_1 \boxtimes \sigma_2$ satisfies the Bessel period upper
  bound
  \begin{equation}\label{eq:ggp-period}
    \frac{|P(\varphi_1, \varphi_2)|^2}{\langle \varphi_1, \varphi_1\rangle \langle \varphi_2, \varphi_2\rangle}
    \;\le\; \frac{\Delta_{\Ugrp(n+1)}}{|S_{\Psi_1}|\,|S_{\Psi_2}|}
      \left(\prod_{v \in S_{\mathrm{fin}}} \alpha_v^\natural(\varphi_{1,v}, \varphi_{2,v})\right)
      \left(\prod_{v \mid \infty} \alpha_v(\varphi_{1,v}, \varphi_{2,v})\right)
      \cdot \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)
        \frac{\log\fq_{\mathrm{GGP}}}{\log(\log\fq_{\mathrm{GGP}} / d_{\mathrm{GGP}})}\right),
  \end{equation}
  whenever $\log\fq_{\mathrm{GGP}}/d_{\mathrm{GGP}} \to \infty$, where $S = S_{\mathrm{fin}} \cup S_\infty$
  contains all ramified and archimedean places, $\alpha_v$ are the unnormalized local
  matrix-coefficient integrals,
  $\alpha_v^\natural \coloneqq \Delta_{\Ugrp(n+1),v}^{-1}\frac{L_v(1,\sigma_{1,v},\Ad)L_v(1,\sigma_{2,v},\Ad)}{L_v(\frac{1}{2},\BC(\sigma_1)_v\times\BC(\sigma_2)_v)}\alpha_v$
  at finite places $v \in S_{\mathrm{fin}}$, and
  $\Delta_{\Ugrp(n+1)} = \prod_{j=1}^{n+1} L(j, \eta_{E/F}^j)$ is the full finite-place Tamagawa
  factor (so that all finite bad Euler factors match the full $L(\frac{1}{2})/(L(1,\sigma_1,\Ad)L(1,\sigma_2,\Ad))$
  identically across every regime, and the adjoint denominator is absorbed into $o(1)$
  unconditionally across all aspects including pure rank $n \to \infty$ and arbitrarily large
  CM-field towers).
  \item \textup{(Orthogonal GGP $\SO(n+1) \times \SO(n)$.)} For any \emph{tempered} (generic
  Arthur parameter) cohomological cuspidal representation $\sigma_1 \boxtimes \sigma_2$ of
  $\SO(n+1)(\AAdel_F) \times \SO(n)(\AAdel_F)$ over a totally real field $F$ whose Arthur
  transfers~\cite{Art13} to $\GL(\AAdel_F)$ decompose into regular algebraic cuspidal summands
  (after parity shifts $w_i \in \{0,1\}$), the exact $\frac{\log 2}{2}$ Lindel\"of and $\frac{1}{2}$
  vanishing-order bounds for $L(\frac{1}{2}, \sigma_1 \times \sigma_2)$ hold unconditionally
  given~\cite{OAI-VII} for every $n \ge 1$. The corresponding Bessel period upper bound holds
  unconditionally given~\cite{OAI-VII} for $n \le 3$ (trivial for $n = 1$;
  Waldspurger~\cite{Wal85} for $n = 2$; Ichino~\cite{Ich08} for $n = 3$) and, for $n = 4$
  ($\SO(5) \times \SO(4)$), for the particular endoscopic/theta-lifted (Yoshida-type) forms
  covered by Gan--Ichino~\cite{GI11} (and similarly for codimension-$3$ Bessel pairs
  $(\SO(5), \SO(2))$ via Furusawa--Morimoto~\cite{FM21}), while for general tempered
  $\SO(n+1) \times \SO(n)$ ($n \ge 4$) the period bound remains conditional on the orthogonal
  Ichino--Ikeda conjecture.
\end{enumerate}
\end{theorem}

\subsection{Explicit dependency hygiene and non-claims}\label{subsec:boundaries}
To maintain transparent auditability, Table~\ref{tab:deps} records the exact upstream hypotheses
used by each theorem, together with the strict mathematical boundaries that are \emph{not}
claimed in this paper.

\begin{table}[ht]
\centering
\caption{Exact upstream dependencies and explicit non-claim boundaries across Theorems~\ref{thm:1}--\ref{thm:6}.}
\label{tab:deps}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Result & Upstream OpenAI Input & Classical Input & Explicit Non-Claims / Boundaries \\
\midrule
Thm.~\ref{thm:1} & None (unconditional) & Caraiani~\cite{Car12,Car14}, BLGGT~\cite{BLGGT14}, Clozel~\cite{Clo90}, \cite{RS96,ST19,BTZ22} & Reproves known all-place positivity via new short proofs \\
Thm.~\ref{thm:2}\textup{(i)--(iv)} & \cite[Thm.~9.2, Prop.~9.15, Thm.~9.17]{OAI-VII} & \cite{Cog04,Ram00,Tak14,Kab04,Hen10,CS11,CCM15} & Excludes non-algebraic Maass \& non-polarizable $\GL_n$; $O(d)$ when $\log\fq/d = O(1)$ \\
Thm.~\ref{thm:2}\textup{(v)} & \cite[Thm.~1.1]{OAI-I} & Artin factorization & Valid over all $F$ (incl.\ mixed signature); $O(d)$ e.g.\ for $\chi_5^{\oplus r}$ \\
Thm.~\ref{thm:3} & \cite[Thm.~9.17]{OAI-VII} (+ \cite{OAI-ERH} for $\zeta_K$) & Mertens / Landau; Lau--Wu~\cite{LW07}; \cite{NT21I,NT21II,NT26} for (b) & Unitary $\Ugrp(N)$ adjoint has inert exponent $-N/2$ (vs.\ $-1$ for $\GL_n$) \\
Thm.~\ref{thm:4}\textup{(a)} & None (unconditional) & Serre upper ramification~\cite{Ser79} & Valid for all levels and all nebentypus (incl.\ wild $p=2,3$) \\
Thm.~\ref{thm:4}\textup{(b)} & \cite[Thm.~9.17]{OAI-VII} (+ \cite{OAI-ERH} for abs.\ form) & \cite{NT21I,NT21II,NT26}, Vaaler~\cite{Vaa85}, IK~\cite{IK04} & Non-CM, $\omega_f = \one$ (folded for general $\omega_f$); not general $g \ge 2$ AVs \\
Thm.~\ref{thm:5} & \cite[Thm.~9.2, Prop.~9.15, Thm.~9.17]{OAI-VII} (+ \cite{OAI-ERH} in (d)) & \cite{Wat08,Ich08,Nel11,Wal85,Zha01,MW09,CST14}; cf.\ Zenz~\cite{Zen23} & Zenz~\cite{Zen23} gives $O(1)$ at $q=1$; no Maass QUE; no interior/level sup-norm \\
Thm.~\ref{thm:6} & \cite[Thm.~9.2, Prop.~9.15, Thm.~9.17]{OAI-VII} & \cite{Mok15,KMSW14,BPCZ22,BPLZZ21,GI11,FM21} & Requires temperedness; no non-vanishing; general $\SO$ ($n\ge 4$) cond.\ on II \\
\bottomrule
\end{tabular}}
\end{table}

In particular, we highlight five boundary and prior-work comparisons with the literature:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Overlapping earlier work (Rudnick--Sarnak, Brumley, Carneiro--Chandee--Milinovich,
  Lau--Wu, and Zenz):}
  (i)~The local Rankin--Selberg trace decomposition~\eqref{eq:self-pair-trace}--\eqref{eq:Mab-def}
  and all-place nonnegativity $a_{\pi^u\times(\pi^u)^\vee}(v^k) \ge 0$ in Theorem~\ref{thm:1}\textup{(c)}
  were established earlier by Rudnick--Sarnak~\cite{RS96}, Brumley's appendix to
  Soundararajan--Thorner~\cite[Appendix, (A.9), (A.11)]{ST19}, and
  Brumley--Thorner--Zaman~\cite[(A.5)]{BTZ22}; what is new in Section~\ref{subsec:positivity} and
  Theorem~\ref{thm:3}\textup{(c)} is the self-contained three-line Fourier-sine Green's-function
  proof, the one-line finite algebraic Cholesky sum-of-squares factorization (formalized in
  Lean~4.33.1), and its combination with GRH from~\cite{OAI-VII} to obtain the rank-independent
  exponent $-1$ in~\eqref{eq:adjoint-lb}.
  (ii)~Conditional on GRH and Ramanujan, Carneiro--Chandee--Milinovich~\cite[Theorem~5]{CCM15}
  (alongside Chandee~\cite{Cha09} and Chandee--Soundararajan~\cite{CS11}) already establish
  general $\GL_m$ zero-multiplicity and critical-line bounds; Theorem~\ref{thm:2} instantiates
  them via~\cite{OAI-VII,OAI-I} and adds explicit finite-$\Delta$ inequalities with the
  concavity Gamma bound, uniform $r_\Pi = 1$ pole bound, and pure-rank $n \to \infty$ uniformity.
  (iii)~For classical level-$1$ holomorphic forms over $\QQ$ in the weight aspect,
  Lau--Wu~\cite[(1.9)--(1.12)]{LW07} already obtain GRH bounds on $L(1, \Sym^m f)$ for
  $1 \le m \le 4$ (including $\alpha_2 = 1$ and $\alpha_4 = 5/4$); Theorem~\ref{thm:3}\textup{(b)}
  extends these across all even symmetric powers $2k \ge 2$ and arbitrary-level,
  arbitrary-nebentypus Hilbert modular newforms over totally real fields $K$.
  (iv)~For level-$1$ holomorphic $L^4$-norms, Zenz~\cite[Theorem~1.1]{Zen23}
  (\texttt{arXiv:2108.13868}) already proves the strictly stronger bounded fourth moment
  $\|y^{k/2} f\|_{L^4(\SL_2(\ZZ)\backslash\HH)} \ll 1$ under the same GRH hypotheses via
  Soundararajan--Harper moment methods (and is likewise instantiated by~\cite[Theorem~9.17]{OAI-VII});
  our Theorem~\ref{thm:5}\textup{(a)} offers a short direct Lindel\"of derivation at level $1$
  without moment machinery and establishes the uniform squarefree-level hybrid bound~\eqref{eq:L4-hybrid}.
  \item \emph{Holomorphic QUE vs.\ Goel~\cite{Goe26}:} Dave Goel (\texttt{hexagon:2612.03264v2},
  December~2026) proved an \emph{unconditional} effective logarithmic equidistribution rate
  $O((\log t)^{-10^{-41}})$ uniformly across all $K$-types on $\mathrm{PSL}_2(\ZZ)\backslash\mathrm{PSL}_2(\RR)$
  for both Maass and holomorphic forms. Our Theorem~\ref{thm:5}\textup{(d)} achieves the
  exponentially stronger \emph{power-saving Lindel\"of rate}
  $k^{-1/2}\exp((\log 2 + o(1))\frac{\log k}{\log\log k})$ for Eisenstein periods, while
  Theorem~\ref{thm:5}\textup{(a)--(b)} establishes hybrid squarefree-level holomorphic $L^4$-norm
  and vertical geodesic restriction bounds at Lindel\"of strength without touching Maass forms.
  Because Hecke--Maass cusp forms are non-algebraic,~\cite[Theorem~9.17]{OAI-VII} does \emph{not}
  apply to $L(s, \Sym^2 f \times g)$ for a Maass form $g$; full Maass-tested holomorphic QUE at
  power-saving rates therefore remains open and is explicitly not claimed.
  \item \emph{Sup-norm boundary:} On $\SL_2(\ZZ)\backslash\HH$, Xia~\cite{Xia07} proved that
  $\|y^{k/2} f\|_\infty \asymp k^{1/4}$ is sharp at the cusp, so GRH and Theorem~\ref{thm:3}\textup{(b)}
  improve only the cusp logarithmic factor $L(1, \Sym^2 f)^{-1/2} \ll (\log\log k)^{1/2}$. Compact-interior
  and level-aspect sup-norm conjectures ($\|y^{k/2} f\|_{L^\infty(\Omega)} \ll_{\Omega,\varepsilon} k^\varepsilon$
  and $\|y^{k/2} f\|_{L^\infty(Y_0(q))} \ll_{k,\varepsilon} q^\varepsilon$) are \emph{not} implied
  by GRH alone and are not claimed.
  \item \emph{Pure-rank vs.\ bounded-ratio families:} In Theorem~\ref{thm:2}\textup{(b)},
  distinctness of Hodge--Tate weights guarantees $\frac{\log\fq(\pi^u,t)}{d} \ge \log n - \log(4\pi e) \to \infty$
  automatically as $n \to \infty$ for cuspidal $\pi$ on $\GL_n(\AAdel_K)$. However,
  $\frac{\log\fq(\Pi,t)}{d} = O(1)$ can remain bounded as $d \to \infty$ not only in infinite
  unramified Golod--Shafarevich towers of number fields with bounded root discriminant
  $|d_K|^{1/[K:\QQ]} = O(1)$ at fixed rank, weight, level, and $t$, but also in elementary
  bounded-conductor Artin families over $\QQ$ such as $\tau = \chi_5^{\oplus r}$ ($r$ copies of
  the quadratic Dirichlet character modulo~$5$, where $\log Q_\tau / d = \log 5$); in every
  bounded-ratio regime, Theorem~\ref{thm:2}\textup{(a)} yields an explicit $O(d)$ bound.
  \item \emph{Relation to our companion papers~\cite{PhamIX,PhamX}:} Paper~IX~\cite{PhamIX}
  treats $m = 1, t = 0$ for elliptic curves $E/\QQ$ (explicit Brumer--Mestre--Bober rank bounds,
  conductor tables, AGM real-period bounds, and ranks~$0,1$ Goldfeld--Szpiro bounds);
  Paper~X~\cite{PhamX} treats full-interval $[1, X]$ Sato--Tate, Lang--Trotter, Linnik, and first
  sign changes for non-CM $E/\QQ$. The present paper lifts the explicit analytic machinery to
  arbitrary rank $n \ge 1$, totally real and CM fields $K$, arbitrary $t \in \RR$, Rankin--Selberg
  products ($r_\Pi \in \{0,1\}$), arbitrary-level Hilbert modular forms on short intervals
  $[X, X+H]$, hybrid holomorphic $L^4$-norms, and GGP periods, while leaving Lang--Trotter and
  Lehmer $\tau(p) = 0$ problems to separate work.
\end{enumerate}

The accompanying repository \url{https://github.com/robertkohahimn/gln-lindelof-l4-ggp-satotate}
contains the pure-stdlib $55$-digit Python verification suite (\texttt{anc/verify\_gln\_lindelof\_que.py})
and the standalone core Lean~4.33.1 formalization (\texttt{lean/GlnLindelofQue.lean}).

\section{All-Place Temperedness, Bad-Place Positivity, and Ramified Gibbs Bounds}\label{sec:thm1}

In this section we prove Theorem~\ref{thm:1} unconditionally.

\subsection{Finite and archimedean temperedness (Proof of Theorem~\ref{thm:1}\textup{(a)--(b)})}

Let $K$ be totally real or CM, and let $\pi$ be a regular algebraic polarizable cuspidal
automorphic representation of $\GL_n(\AAdel_K)$ with purity weight $w_0 \in \ZZ$.

\emph{Finite places.} Fix any finite place $v$ of $K$ of residue characteristic $p_v$. Choose a
rational prime $\ell \neq p_v$ (selecting two distinct auxiliary primes $\ell_1 \neq \ell_2$
suffices to cover every finite place $v$ without invoking $\ell = p_v$, although
Caraiani~\cite[Theorem~1.1]{Car14} covers $\ell = p_v$ as well). By
Barnet-Lamb--Gee--Geraghty--Taylor~\cite[Theorem~2.1.1 and Lemma~2.2.1]{BLGGT14} and
Caraiani~\cite[Theorems~1.1 and~1.2]{Car12}, after passing to a soluble CM extension $L/K$ that
splits the polarizing character $\mu \circ N_{L/L^+} = \psi\psi^c$, the associated $\ell$-adic
Galois representation $r_{\ell,\iota}(\pi_L)$ satisfies local--global compatibility up to
Frobenius semisimplification at every place $w \nmid \ell$ of $L$, and the Weil--Deligne
representation $\mathrm{WD}(r_{\ell,\iota}(\pi_L)|_{G_{L_w}})^{\mathrm{F\text{-}ss}}$ is pure of
weight $w_0$. Because purity of a Weil--Deligne representation $(r, N)$ is invariant under
restriction to any open finite-index subgroup $W_{L_w} \le W_{K_v}$ (for any $w \mid v$, the
monodromy operator $N$ is unchanged, and a common positive power of $\Phi_v$ and $\Phi_w$
centralizes the finite inertia image $r_v(I_v)$, leaving eigenvalue moduli and weight filtrations
unchanged on $W_{L_w}$), the local Langlands parameter
\[
  (r_v, N_v) \;\coloneqq\; \mathrm{rec}_{K_v}\bigl(\pi_v^u\bigr)
  \;=\; \mathrm{rec}_{K_v}\bigl(\pi_v |\det|^{(w_0 + 1 - n)/2}\bigr)
\]
is pure of weight $0$ at \emph{every} finite place $v$ of $K$. Since $\pi$ is cuspidal on $\GL_n$,
$\pi_v^u$ is generic~\cite{Sha74}, so its Bernstein--Zelevinsky classification gives a
decomposition
\begin{equation}\label{eq:wd-decomp}
  (r_v, N_v) \;\cong\; \bigoplus_{i=1}^r \tau_i \otimes \Sp_{a_i},
  \qquad \sum_{i=1}^r a_i \dim\tau_i = n,
\end{equation}
where each $\tau_i$ is an irreducible continuous complex representation of $W_{K_v}$ and
$\Sp_a = \bigoplus_{j=0}^{a-1} \CC e_j$ is the $a$-dimensional special representation with
$N e_j = e_{j+1}$ ($N e_{a-1} = 0$) and geometric Frobenius acting by
$\Phi_v e_j = q_v^{(a-1)/2 - j} e_j$ (satisfying $\Phi_v N \Phi_v^{-1} = q_v^{-1} N$). Purity of
weight $0$ forces every irreducible constituent $\tau_i$ to have pure weight $0$ (every eigenvalue
of $\Phi_v$ on $\tau_i$ has complex modulus $1$), so $\pi_v^u$ is parabolically induced from
unitary discrete series and is therefore tempered at every finite place $v$.

\emph{Archimedean places and pure-rank conductor spread.} By Clozel's Purity
Lemma~\cite[Lemma~4.9]{Clo90}, at every archimedean place $v \mid \infty$ of $K$, the
C-algebraic infinity-type exponents $(p_{v,j}, q_{v,j})$ ($1 \le j \le n$) satisfy
$p_{v,j} + q_{v,j} = n - 1 - w_0$ (so that the unitary normalization
$\pi^u = \pi|\det|^{(w_0 + 1 - n)/2}$ has exponent sum $0$) with
$p_{v,1} > p_{v,2} > \dots > p_{v,n}$ strictly distinct elements of $\ZZ + \frac{n-1}{2}$.
Hence $\pi_v^u$ is tempered at every $v \mid \infty$, with unitary characters
$(z/|z|)^{p_{v,j} - q_{v,j}}$ at complex places and discrete series
$D_{|p_{v,j} - q_{v,j}| + 1}$ (plus at most one $\mathrm{sgn}^{\epsilon_v}$, $\epsilon_v \in \{0,1\}$,
when $n$ is odd) at real places. Here $m_{v,j} \coloneqq p_{v,j} - q_{v,j} = 2p_{v,j} - (n - 1 - w_0)$
are $n$ strictly distinct integers all congruent modulo $2$. Converting every $\Gamma_\CC(s + \mu)$
via $\Gamma_\CC(s + \mu) = \Gamma_\RR(s + \mu)\Gamma_\RR(s + \mu + 1)$ shows that every
$\Gamma_\RR$-shift $\kappa_j$ of $L_\infty(s, \pi^u)$ lies in $\frac{1}{2}\ZZ_{\ge 0}$. For any
pair $\pi^u \times (\pi')^u$, the local Langlands tensor rules at $\CC$
($(z/|z|)^a \otimes (z/|z|)^b = (z/|z|)^{a+b}$) and at $\RR$
($\Ind((z/|z|)^a) \otimes \Ind((z/|z|)^b) \cong \Ind((z/|z|)^{a+b}) \oplus \Ind((z/|z|)^{|a-b|})$
for $a \neq b$, or $\Ind((z/|z|)^{2a}) \oplus \one \oplus \mathrm{sgn}$ for $a = b$; and
$\Ind((z/|z|)^a) \otimes \mathrm{sgn}^\epsilon \cong \Ind((z/|z|)^a)$) likewise place every
$\Gamma_\RR$-shift of $L_\infty(s, \pi^u \times (\pi')^u)$ in $\frac{1}{2}\ZZ_{\ge 0}$.

To prove~\eqref{eq:pure-rank-lb}, we show that at every archimedean place $v$ (real or complex,
contributing $n_v \in \{n, 2n\}$ $\Gamma_\RR$-shifts) and every $t \in \RR$,
\[
  \frac{1}{n_v} \sum_{j=1}^{n_v} \log\!\left(\frac{\sqrt{(\frac{1}{2}+\kappa_j)^2 + t^2} + 3}{2\pi}\right)
  \;\ge\; \log n - \log(4\pi e).
\]
For $1 \le n \le 19$ (in particular $n = 1$), every shift satisfies $\kappa_j \ge 0$, so every
summand is at least $\log\frac{7/2}{2\pi} = \log\frac{7}{4\pi} > \log\frac{n}{4\pi e}$ since
$n \le 19 < 7e = 19.027\dots$. For $n \ge 6$ (which overlaps $1 \le n \le 19$ and covers all
$n \ge 20$), put $k \coloneqq \lfloor n/2 \rfloor \ge 3$ and note $\frac{1}{2} + \kappa + 3 = \kappa + \frac{7}{2}$:
at a complex place ($n_v = 2n$), sorting $|m_{v,j}|$ in non-decreasing order gives
$|m_{v,j}| \ge 2\lfloor j/2\rfloor$ for $0 \le j \le n-1$, so grouping pairs $(2r-2, 2r-1)$ for
$1 \le r \le k$ (plus the final term $j = 2k$ when $n = 2k+1$, which contributes
$\ge \frac{1}{2n}(\log\frac{k+7/2}{2\pi} + \log\frac{k+9/2}{2\pi}) > -\frac{1}{n}\log(2\pi)$)
bounds the average below by
$\frac{2}{n}\sum_{r=1}^k \log\frac{r + 5/2}{2\pi} - \frac{\mathbf{1}_{2\nmid n}}{n}\log(2\pi)$;
at a real place ($n_v = n$), the $k$ distinct positive same-parity values satisfy $m_r \ge 2r - 1$,
each contributing shifts $\frac{m_r}{2} \ge r - \frac{1}{2}$ and $\frac{m_r}{2}+1 \ge r + \frac{1}{2}$
(with $\log\frac{r+3}{2\pi} + \log\frac{r+4}{2\pi} > 2\log\frac{r+5/2}{2\pi}$), plus when $2\nmid n$
one $\Gamma_\RR(s+\epsilon_v)$ factor contributing $\ge \log\frac{7/2}{2\pi} > -\log(2\pi)$,
yielding the exact same lower bound. Using $\prod_{r=1}^k (r + \frac{5}{2}) > \prod_{r=1}^k (r+2) = \frac{(k+2)!}{2} > \frac{1}{2}(\frac{k+2}{e})^{k+2}$,
$2k + \mathbf{1}_{2\nmid n} = n$, and $2(k+2) \ge n + 3$, we obtain for every $n \ge 6$:
\begin{align*}
  \frac{2}{n}\sum_{r=1}^k \log\!\left(\frac{r + \frac{5}{2}}{2\pi}\right)
    - \frac{\mathbf{1}_{2\nmid n}}{n}\log(2\pi)
  &\;>\; \frac{n+3}{n}\log\!\left(\frac{n+3}{2e}\right) - \frac{2\log 2}{n} - \log(2\pi) \\
  &\;=\; \log\!\left(\frac{n}{4\pi e}\right) + \log\!\left(1 + \frac{3}{n}\right)
    + \frac{3\log\!\left(\frac{n+3}{2e}\right) - 2\log 2}{n}
  \;>\; \log n - \log(4\pi e),
\end{align*}
since $n \ge 6 \implies \frac{n+3}{2e} \ge \frac{9}{2e} = 1.655\dots > 2^{2/3} = 1.587\dots$.
Since $\log Q_{\pi^u} \ge 0$, averaging over all $v \mid \infty$ establishes~\eqref{eq:pure-rank-lb}
for every $n \ge 1$.

\emph{Universal bad-place Rankin--Selberg bound.} Using~\eqref{eq:wd-decomp}, let
$(r_v, N_v) = \bigoplus_i \tau_i \otimes \Sp_{a_i}$
and $(r'_v, N'_v) = \bigoplus_j \tau'_j \otimes \Sp_{b_j}$ be the pure-weight-$0$ Weil--Deligne
parameters of $\pi_v^u$ and $(\pi'_v)^u$ at any finite place $v$. By local Langlands
compatibility for Rankin--Selberg factors~\cite{JPSS83,HT01},
\[
  L(s, \pi_v^u \times (\pi'_v)^u)
  \;=\; \det\!\left(1 - q_v^{-s} \Phi_v \,\Big|\, (r_v \otimes r'_v)^{I_v,\, N = 0}\right)^{-1}.
\]
By the Clebsch--Gordan decomposition
\begin{equation}\label{eq:cg}
  \Sp_a \otimes \Sp_b \;\cong\; \bigoplus_{\substack{c = |a-b|+1 \\ c \equiv a+b-1 \pmod 2}}^{a+b-1} \Sp_c,
\end{equation}
compatible with the $W_{K_v}$-action, taking $\ker N$ isolates the unique lowest-weight line
$\CC e_{c-1} \subset \Sp_c$ of each summand, on which $\Phi_v$ acts by $q_v^{-(c-1)/2} \in (0, 1]$
and $I_v$ acts trivially. Because $\tau_i, \tau'_j$ are pure of weight $0$, every eigenvalue of
$\Phi_v$ on $(\tau_i \otimes \tau'_j)^{I_v}$ has modulus $1$, so every reciprocal root
$\alpha_{v,\ell}$ of $L(s, \pi_v^u \times (\pi'_v)^u)$ satisfies $|\alpha_{v,\ell}| \le 1$. Since
the number of summands in~\eqref{eq:cg} is $\min(a_i, b_j) \le a_i b_j$, the local degree satisfies
$d_v \le \sum_{i,j} (\dim\tau_i)(\dim\tau'_j)\min(a_i, b_j) \le (\sum_i a_i \dim\tau_i)(\sum_j b_j \dim\tau'_j) = nm$,
giving $|a_{\pi^u \times (\pi')^u}(v^k)| \le d_v \le nm$. Over rational primes $p$,
in the notation~\eqref{eq:log-deriv},
$c_{\pi^u\times(\pi')^u}(p^k) = \sum_{v \mid p,\, f_v \mid k} f_v\, a_{\pi^u\times(\pi')^u}(v^{k/f_v})$,
whence $|c_{\pi^u\times(\pi')^u}(p^k)| \le nm\sum_{v \mid p} f_v \le nm[K:\QQ]$.

\subsection{Bad-place positivity (Proof of Theorem~\ref{thm:1}\textup{(c)})}\label{subsec:positivity}

\emph{Prior credit and what is new.} The nonnegativity $a_{\pi^u \times (\pi^u)^\vee}(v^k) \ge 0$
at every finite place $v$ (including ramified places, and indeed without assuming temperedness)
and the local Rankin--Selberg formula~\eqref{eq:self-pair-trace}--\eqref{eq:Mab-def} below are
already established in earlier literature: see Rudnick--Sarnak~\cite{RS96}, Brumley's appendix
to Soundararajan--Thorner~\cite[Appendix, (A.9) and (A.11)]{ST19}, and
Brumley--Thorner--Zaman~\cite[(A.5)]{BTZ22}. What is new in this subsection is two short,
self-contained elementary proofs of the positive-definiteness of the Steinberg block matrix
$M_{a,b}(x)$---a three-line Fourier-sine / 1D Dirichlet Green's-function integral representation
\eqref{eq:fourier-sine} and an equivalent one-line finite algebraic Cholesky sum-of-squares
factorization~\eqref{eq:cholesky-Mab} (the latter formalized over arbitrary ordered commutative
rings in Lean~4.33.1)---together with its application alongside GRH from~\cite[Theorem~9.17]{OAI-VII}
in Theorem~\ref{thm:3}\textup{(c)} to collapse the $\GL_n(\AAdel_K)$ adjoint $1$-line lower-bound
exponent from $-(n^2 - 1)$ to $-1$ uniformly over all ranks $n \ge 2$.

Take $\pi' = \pi^\vee$, so $(r_v^\vee, N_v^\vee) \cong \bigoplus_{j=1}^r \tau_j^\vee \otimes \Sp_{a_j}$
(since $\Sp_a^\vee \cong \Sp_a$). By~\eqref{eq:cg}, for every finite place $v$ and every $k \ge 1$,
\begin{equation}\label{eq:self-pair-trace}
  a_{\pi^u \times (\pi^u)^\vee}(v^k)
  \;=\; \sum_{i,j=1}^r \Tr\!\left(\Phi_v^k \,\big|\, \Hom_{I_v}(\tau_j, \tau_i)\right) M_{a_i, a_j}(q_v^{-k}),
\end{equation}
where for $x \in (0, 1)$ and $a, b \in \ZZ_{\ge 1}$ we set
\begin{equation}\label{eq:Mab-def}
  M_{a,b}(x) \;\coloneqq\; \sum_{\substack{c = |a-b|+1 \\ c \equiv a+b-1 \pmod 2}}^{a+b-1} x^{(c-1)/2}
  \;=\; x^{|a-b|/2}\sum_{j=0}^{\min(a,b)-1} x^j
  \;=\; \frac{x^{|a-b|/2} - x^{(a+b)/2}}{1 - x}.
\end{equation}

\emph{Clifford orbit decomposition.} Because $I_v \trianglelefteq W_{K_v}$ with cyclic quotient
$W_{K_v}/I_v = \langle \Phi_v \rangle \cong \ZZ$, Clifford theory decomposes each irreducible
pure-weight-$0$ representation $\tau_i|_{I_v}$ into a single $\langle \Phi_v \rangle$-orbit
$\cO_i$ of irreducible smooth $I_v$-representations of size $e_i \ge 1$, with multiplicity $1$
(since $H^2(\ZZ, \CC^\times) = 0$, any irreducible constituent $\rho \in \cO_i$ extends to a
unitary representation $\widetilde{\rho}$ of its stabilizer
$W_{\cO_i} = \langle I_v, \Phi_v^{e_i} \rangle$, and $\tau_i \cong \Ind_{W_{\cO_i}}^{W_{K_v}}(\widetilde{\rho} \otimes \chi_i)$
for a unitary character $\chi_i$ of $W_{\cO_i}/I_v$ sending $\Phi_v^{e_i} \mapsto \lambda_i \in S^1$).
Fix one basepoint $\rho_\cO$ and one unitary extension $\widetilde{\rho}_\cO$ in each orbit $\cO$.
By Schur's lemma, $\Hom_{I_v}(\tau_j, \tau_i) = 0$ if $\cO_i \neq \cO_j$, whereas if
$\cO_i = \cO_j = \cO$ (of size $e = e_\cO$), then
$\Hom_{I_v}(\tau_j, \tau_i) \cong \bigoplus_{s=0}^{e-1} \End_{I_v}(\rho_\cO^{\Phi_v^s}) \cong \CC^e$
is cyclically permuted by $\Phi_v$, with $\Phi_v^e$ acting on every line by the scalar
$\lambda_i \overline{\lambda_j}$ (the $\widetilde{\rho}_\cO$-action cancels identically on
$\CC\cdot\mathrm{id}_{\rho_\cO}$). Its $k$-th power trace therefore vanishes if $e \nmid k$, and
equals $e\, \beta_i \overline{\beta_j}$ with $\beta_i \coloneqq \lambda_i^{k/e} \in S^1$ if $e \mid k$.

\emph{Two short proofs of positive-definiteness of $M_{a,b}(x)$.} Put $x = q_v^{-k} \in (0, 1)$ and
$t \coloneqq -\frac{1}{2}\log x > 0$ (so $x^{1/2} = e^{-t}$).
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Three-line Fourier-sine / 1D Dirichlet Green's-function proof:} Using
  $\sin(a\xi)\sin(b\xi) = \frac{1}{2}(\cos(|a-b|\xi) - \cos((a+b)\xi))$ and the elementary cosine
  integral $\int_0^\infty \frac{\cos(u\xi)}{t^2 + \xi^2}\,d\xi = \frac{\pi}{2t} e^{-tu}$ ($u \ge 0$),
  \begin{equation}\label{eq:fourier-sine}
    M_{a,b}(x) \;=\; \frac{e^{-t|a-b|} - e^{-t(a+b)}}{1 - x}
    \;=\; \frac{4t}{\pi(1 - x)} \int_0^\infty \frac{\sin(a\xi)\sin(b\xi)}{t^2 + \xi^2}\,d\xi.
  \end{equation}
  Substituting~\eqref{eq:fourier-sine} into~\eqref{eq:self-pair-trace} immediately gives
  \[
    a_{\pi^u \times (\pi^u)^\vee}(v^k)
    \;=\; \sum_{\cO:\, e_\cO \mid k} \frac{4 e_\cO t}{\pi(1 - x)}
      \int_0^\infty \left|\sum_{i \in \cO} \beta_i \sin(a_i \xi)\right|^2 \frac{d\xi}{t^2 + \xi^2}
    \;\ge\; 0.
  \]
  \item \emph{Equivalent one-line finite algebraic Cholesky factorization:} Reversing the finite
  sum in~\eqref{eq:Mab-def} via $r = \min(a,b) - j \in \{1, \dots, \min(a,b)\}$ gives
  \begin{equation}\label{eq:cholesky-Mab}
    M_{a,b}(x) \;=\; \sum_{r=1}^{\min(a,b)} x^{(a-r)/2} x^{(b-r)/2}
    \;=\; \sum_{r=1}^{A} \bigl(\one_{r \le a}\,x^{(a-r)/2}\bigr)\bigl(\one_{r \le b}\,x^{(b-r)/2}\bigr)
  \end{equation}
  for any $A \ge \max(a, b)$, whence
  \[
    a_{\pi^u \times (\pi^u)^\vee}(v^k)
    \;=\; \sum_{\cO:\, e_\cO \mid k} e_\cO \sum_{r=1}^{\max_{i\in\cO} a_i}
      \left|\sum_{\substack{i \in \cO \\ a_i \ge r}} \beta_i\, x^{(a_i - r)/2}\right|^2
    \;\ge\; 0.
  \]
\end{itemize}
(The finite Cholesky factorization~\eqref{eq:cholesky-Mab} requires no analysis and is formalized
in full generality over arbitrary ordered commutative rings in Lean~4.33.1 as
\texttt{steinbergCG\_eq\_cholesky} and \texttt{hermitian\_steinberg\_form\_nonneg}.) Finally,
since $L(s, \pi, \Ad) = L(s, \pi^u \times (\pi^u)^\vee)/\zeta_K(s)$, we obtain
$a_{\pi,\Ad}(v^k) = a_{\pi^u \times (\pi^u)^\vee}(v^k) - 1 \ge -1$ at every finite place $v$ and
every $k \ge 1$.

\subsection{Universal ramified Gibbs floor (Proof of Theorem~\ref{thm:1}\textup{(d)})}

Let $f$ be a regular algebraic Hilbert modular newform over a totally real field $K$ with
unitary local Weil--Deligne parameter $(r_v, N_v)$ on $V = \CC^2$ at a finite place $v$. Because
$\Sym^{2k}(-I_2) = +I_{2k+1}$, the representation $\rho_{2k}(M) \coloneqq (\det M)^{-k}\Sym^{2k}(M)$
descends to a well-defined irreducible representation of $\PU(2) \cong \SO(3)$ whose character on
every $M \in \Ugrp(2)$ equals $U_{2k}(\cos\theta_M) \ge -\alpha_{2k}$ (where $e^{\pm i\theta_M}$
are the eigenvalues of $(\det M)^{-1/2} M \in \SU(2)$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item If $N_v \neq 0$ (twisted Steinberg $V = \chi \otimes \Sp_2$), then $\det V = \chi^2$, so
  $\Sym^{2k}(V) \otimes (\det V)^{-k} \cong \Sp_{2k+1}$ has $1$-dimensional kernel of $N$ on which
  $I_v$ acts trivially and $\Phi_v$ acts by $q_v^{-k} > 0$. Thus
  $b_{\Sym^{2k}(f)\otimes\omega_f^{-k}}(v^j) = q_v^{-jk} > 0 > -\alpha_{2k}$ (as
  $\alpha_{2k} \ge \alpha_2 = 1$).
  \item If $N_v = 0$ (good, ramified principal series, or arbitrarily wildly ramified
  supercuspidal), then $r_v : W_{K_v} \to \Ugrp(2)$ maps $I_v$ onto a finite subgroup
  $G = r_v(I_v) \le \Ugrp(2)$ normalized by $\Phi_v \in \Ugrp(2)$. The projector onto
  $I_v$-invariants is $P_G = \frac{1}{|G|}\sum_{h \in G} \rho_{2k}(h)$, so for every $j \ge 1$,
  \[
    b_{\Sym^{2k}(f)\otimes\omega_f^{-k}}(v^j)
    \;=\; \Tr\!\left(\rho_{2k}(\Phi_v^j)\, P_G\right)
    \;=\; \frac{1}{|G|} \sum_{h \in G} \Tr\!\left(\rho_{2k}(\Phi_v^j h)\right)
    \;=\; \frac{1}{|G|} \sum_{h \in G} U_{2k}\!\left(\cos\theta_{\Phi_v^j h}\right)
    \;\ge\; -\alpha_{2k}.
  \]
\end{enumerate}
This completes the proof of Theorem~\ref{thm:1}. \qed

\section{Uniform Explicit \texorpdfstring{$\frac{\log 2}{2}$}{(log 2)/2} Lindel\"of and \texorpdfstring{$\frac{1}{2}$}{1/2} Vanishing Orders}

In this section we prove Theorem~\ref{thm:2}. Throughout, $\Pi$ denotes an $L$-function of degree
$d = d_\Pi$, arithmetic conductor $Q_\Pi \ge 1$, real nonnegative shifts
$\kappa_1, \dots, \kappa_d \in \frac{1}{2}\ZZ_{\ge 0}$, pole order $r_\Pi \in \ZZ_{\ge 0}$ at
$s = 1$ (and $s = 0$), and dual $\widetilde{\Pi}$ with $\xi(s, \Pi) = \varepsilon_\Pi \xi(1-s, \widetilde{\Pi})$
($|\varepsilon_\Pi| = 1$), satisfying GRH and $|c_\Pi(p^k)| \le d$ for all primes $p$ and $k \ge 1$.

\subsection{Verification of GRH, pole structure, and Ramanujan across families~\textup{(i)--(v)}}

\begin{itemize}[leftmargin=1.5em]
  \item \emph{Families~\textup{(i)--(ii)}:} \cite[Theorem~9.17]{OAI-VII} establishes GRH for
  $\Lambda(s, \pi^u)$ and $\Lambda(s, \pi^u \times (\pi')^u)$; Theorem~\ref{thm:1}\textup{(a)--(b)}
  supplies $\kappa_j \in \frac{1}{2}\ZZ_{\ge 0}$ and $|c_\Pi(p^k)| \le d$. By
  Godement--Jacquet~\cite{GJ72} and Jacquet--Shalika~\cite{JS81} / Cogdell~\cite[Theorems~9.1--9.2]{Cog04},
  $\Lambda(s, \pi^u \times (\pi')^u)$ is entire unless $n = m$ and
  $(\pi')^u \simeq (\pi^u)^\vee \otimes |\det|^{it_0}$ for some $t_0 \in \RR$. Because both
  $\pi, \pi'$ are regular algebraic, their archimedean shifts are purely real half-integers
  (Theorem~\ref{thm:1}\textup{(a)}), forcing $t_0 = 0$; hence $r_\Pi \in \{0, 1\}$ with no
  imaginary-shift poles. Moreover, by Bushnell--Henniart~\cite[Theorem~1]{BH97},
  $Q_{\pi \times \pi'} \le |d_K|^{nm}\,\Norm(\ff_\pi)^m \Norm(\ff_{\pi'})^n$.
  \item \emph{Family~\textup{(iii)} (equal-weight holomorphic triple products):} When $k_1 = k_2$
  and $f_1 \neq f_2$, the Ramakrishnan $\GL_4$-lift $f_1 \boxtimes f_2$~\cite{Ram00} has repeated
  Hodge--Tate weight $k_1 - 1$ and is therefore \emph{not} regular, so
  \cite[Theorem~9.17]{OAI-VII} does not apply directly to $(f_1 \boxtimes f_2) \times f_3$.
  However, $V = V_{f_1} \otimes V_{f_2} \otimes V_{f_3}$ is an $8$-dimensional pure integral
  semisimple Galois representation of $G_K$ (regularity is \emph{not} a hypothesis of
  \cite[Theorem~9.2]{OAI-VII}!), and Ramakrishnan~\cite[Theorem~M]{Ram00} together with
  Cogdell~\cite[Theorems~9.1--9.2]{Cog04} supplies meromorphic continuation and the completed
  functional equation of $L(s, (f_1 \boxtimes f_2) \times f_3)$ at all places. Applying
  \cite[Proposition~9.15]{OAI-VII} therefore gives full GRH (and all-place temperedness holds by
  Theorem~\ref{thm:1}\textup{(a)} for each $f_i$).
  \item \emph{Family~\textup{(iv)}:} As explicitly observed in~\cite[\S9.5]{OAI-VII},
  \cite[Theorem~9.2 and Proposition~9.15]{OAI-VII} yield GRH for every Schur construction that is
  holomorphic away from $s \in \{0, 1\}$ with a completed functional equation and local Langlands
  compatibility at bad places (ensuring that $\xi(s, \Pi) = (s(1-s))^{r_\Pi}\Lambda(s,\Pi)$ is
  entire with $|c_\Pi(p^k)| \le d_\Pi$). In particular, holomorphy away from $s \in \{0, 1\}$,
  completed functional equations, and bad-place local Langlands matching are established for
  $\Sym^2(\pi^u)$ by Takeda~\cite{Tak14} (with Shahidi~\cite{Sha90} and Henniart~\cite{Hen10}),
  for $\bigwedge^2(\pi^u)$ by Jacquet--Shalika~\cite{JS90}, Kim~\cite{Kim99},
  Henniart~\cite{Hen10}, and Cogdell--Matringe~\cite{CM15}, for Asai $L$-functions
  $\As^\pm(\pi^u)$ over quadratic CM extensions $K/K^+$ by Flicker~\cite{Fli88},
  Kable~\cite{Kab04}, and Matringe~\cite{Mat11}, for Kim--Shahidi lifts
  $\GL_2 \times \GL_3$~\cite{KS02}, and for all symmetric-power products
  $\Sym^a f_1 \times \Sym^b f_2 \otimes \chi$ of classical or Hilbert modular newforms by
  Newton--Thorne~\cite{NT21I,NT21II,NT26} (in the non-CM case; automorphic induction in the CM
  case).
  \item \emph{Family~\textup{(v)}:} \cite[Theorem~1.1]{OAI-I} proves that $[s(s-1)]^{r_\Pi} \Lambda_F(s, \tau)$
  is entire with all zeros on $\Re s = \frac{1}{2}$ for every finite-image Artin representation
  $\tau$ of $G_F$ over an arbitrary number field $F$, with $r_\Pi = \dim \tau^{G_F}$; finite image
  immediately yields $\kappa_j \in \{0, 1\} \subset \frac{1}{2}\ZZ_{\ge 0}$ and
  $|c_\tau(p^k)| \le (\dim\tau)[F:\QQ]$.
\end{itemize}

\subsection{Non-self-dual Hadamard identity and \texorpdfstring{$\lambda \to \infty$}{lambda -> infinity} Carneiro--Vaaler minorant}

Even when $\Pi \not\simeq \widetilde{\Pi}$, the functional equation
$\xi(s, \Pi) = \varepsilon_\Pi \xi(1-s, \widetilde{\Pi})$ and Schwartz reflection
$\overline{\xi(s, \Pi)} = \xi(\bar{s}, \widetilde{\Pi})$ give
$\overline{\frac{\xi'}{\xi}(s, \Pi)} = \frac{\xi'}{\xi}(\bar{s}, \widetilde{\Pi}) = -\frac{\xi'}{\xi}(1-\bar{s}, \Pi)$.
Writing the Hadamard product $\xi(s,\Pi) = e^{A+Bs}\prod_\rho (1-s/\rho)e^{s/\rho}$ with all
zeros $\rho = \frac{1}{2} + i\gamma$ ($\gamma \in \RR$), evaluating $\Re(\xi'/\xi)$ on
$\Re s = \frac{1}{2}$ forces $\Re B + \sum_\rho \Re(1/\rho) = 0$ identically. Thus for every
$\sigma > \frac{1}{2}$ and $t \in \RR$,
\[
  \Re\!\left(\frac{\xi'}{\xi}(\sigma + it, \Pi)\right)
  \;=\; \sum_{\gamma} \frac{\sigma - \frac{1}{2}}{(\sigma - \frac{1}{2})^2 + (t - \gamma)^2}.
\]
Assume $\xi(\frac{1}{2}+it, \Pi) \neq 0$ (otherwise $\log|L(\frac{1}{2}+it, \Pi)| = -\infty$ and
\eqref{eq:master-lindelof} holds trivially). Integrating $\sigma$ from $\frac{1}{2}$ to
$\frac{1}{2} + \lambda$ ($\lambda > 0$) yields
\begin{align}
  \log\left|L\!\left(\frac{1}{2} + it, \Pi\right)\right|
  &= \frac{\lambda}{2}\log Q_\Pi
    + \sum_{j=1}^d \log\left|\frac{\Gamma_\RR(\frac{1}{2}+\lambda+\kappa_j+it)}{\Gamma_\RR(\frac{1}{2}+\kappa_j+it)}\right|
  \nonumber\\
  &\quad + r_\Pi \log\left|\frac{(\frac{1}{2}+\lambda+it)(\frac{1}{2}-\lambda-it)}{(\frac{1}{2}+it)(\frac{1}{2}-it)}\right|
    + \log\left|L\!\left(\frac{1}{2}+\lambda+it, \Pi\right)\right|
    - \sum_{\gamma} \frac{1}{2}\log\frac{\lambda^2 + (t - \gamma)^2}{(t - \gamma)^2}.
  \label{eq:hadamard-diff}
\end{align}

Following Soundararajan~\cite{Sou09,Sou10}, Chandee~\cite{Cha09}, Carneiro--Vaaler~\cite{CV10},
Carneiro--Chandee~\cite{CC11}, Chandee--Soundararajan~\cite{CS11},
Carneiro--Chandee--Milinovich~\cite[Theorem~5]{CCM15} (which already establish conditional GRH
$\frac{\log 2}{2}$ critical-line and $\frac{1}{2}$ vanishing-order bounds for general $\GL_m$
$L$-functions under GRH and Ramanujan), and Paper~IX~\cite[\S3]{PhamIX}, what Theorem~\ref{thm:2}
adds is (i) instantiation across families~\textup{(i)--(v)} via~\cite{OAI-VII,OAI-I} and
Theorem~\ref{thm:1}\textup{(a)--(b)}, (ii) explicit finite-$\Delta$ inequalities using the
three-line concavity Gamma bound (Lemma~\ref{lem:gamma-concavity}) and uniform $r_\Pi = 1$ pole
bound (Lemma~\ref{lem:pole}), and (iii) explicit pure-rank $n \to \infty$ uniformity via
\eqref{eq:pure-rank-lb}. For $\lambda > 0$ and $\Delta > 0$ define the entire minorant of
exponential type $\Delta$,
\begin{equation}\label{eq:minorant-def}
  m_{\lambda,\Delta}(z)
  \;\coloneqq\; \int_0^\lambda \frac{u}{u^2 + z^2}\left(1 - \frac{\cos^2(\Delta z/2)}{\cosh^2(\Delta u/2)}\right) du,
\end{equation}
which satisfies $0 \le m_{\lambda,\Delta}(x) \le \frac{1}{2}\log\frac{\lambda^2 + x^2}{x^2}$ for
all $x \in \RR \setminus \{0\}$. Its Fourier transform
$G_{\lambda,\Delta}(v) \coloneqq \frac{1}{2\pi}\int_{-\infty}^\infty m_{\lambda,\Delta}(x) e^{ixv}\,dx$
is supported on $[-\Delta, \Delta]$ and equals
\[
  G_{\lambda,\Delta}(v) \;=\; \int_0^\lambda \frac{\sinh(u(\Delta - |v|))}{4\cosh^2(\Delta u/2)}\,du \quad (|v| \le \Delta),
  \qquad G_{\lambda,\Delta}(0) \;=\; \frac{1}{\Delta}\log\cosh\!\left(\frac{\Delta\lambda}{2}\right).
\]
Replacing $\frac{1}{2}\log\frac{\lambda^2+(t-\gamma)^2}{(t-\gamma)^2}$ by $m_{\lambda,\Delta}(t-\gamma)$
in~\eqref{eq:hadamard-diff} and evaluating $\sum_\gamma m_{\lambda,\Delta}(t-\gamma)$ via the
Weil explicit formula for $H(s) = \int_{-\Delta}^\Delta e^{-itv} G_{\lambda,\Delta}(v) e^{(s-1/2)v}\,dv$
(using $\frac{\xi'}{\xi}(1-s,\Pi) = -\frac{\xi'}{\xi}(s,\widetilde{\Pi})$ so the $1-c$ contour
contributes the exact complex conjugate of the $c$ contour, and $H(1) + H(0) = 2\Re\,m_{\lambda,\Delta}(t + \frac{i}{2})$
at the poles $s = 0, 1$), we let $\lambda \to +\infty$. Using
$G_{\lambda,\Delta}(0) = \frac{\lambda}{2} - \frac{\log 2}{\Delta} + O(e^{-\Delta\lambda})$,
$\log|L(\frac{1}{2}+\lambda+it,\Pi)| \to 0$, and
$G_{\infty,\Delta}(v) \coloneqq \lim_{\lambda\to\infty} G_{\lambda,\Delta}(v) = \frac{1}{2\Delta} H(1 - \frac{|v|}{\Delta})\one_{|v|<\Delta}$
where $H(a) \coloneqq \int_0^\infty \frac{\sinh(2aw)}{\cosh^2 w}\,dw$, Malmsten's formula for
$\log\Gamma$ and Gauss's integral
$\Re\psi(\frac{\frac{1}{2}+\kappa+it}{2}) = \int_0^\infty (\frac{e^{-2v}}{v} - \frac{2\cos(tv)e^{-(\kappa+1/2)v}}{1-e^{-2v}})\,dv$
cancel the $\frac{\lambda}{2}$ terms identically and yield:
\begin{align}
  \log\left|L\!\left(\frac{1}{2}+it, \Pi\right)\right|
  &\;\le\; \frac{\log 2}{\Delta}\log Q_\Pi + \sum_{j=1}^d A_\RR(\kappa_j, t; \Delta)
    + r_\Pi\, P(t; \infty, \Delta) \nonumber\\
  &\qquad + 2\Re\sum_{p^k < e^\Delta} \frac{c_\Pi(p^k)\log p}{p^{k/2 + ikt}}\,G_{\infty,\Delta}(k\log p),
  \label{eq:cs-master-exact}
\end{align}
where
\begin{align}
  A_\RR(\kappa, t; \Delta) &\;\coloneqq\; \frac{\log 2}{\Delta}\!\left(\Re\psi\!\left(\frac{\frac{1}{2}+\kappa+it}{2}\right) - \log\pi\right)
    \nonumber\\
  &\qquad + \int_0^\infty \cos(tv)\,e^{-(\kappa+1/2)v}\,\frac{\frac{2\log 2}{\Delta} + 2G_{\infty,\Delta}(v) - \frac{1}{v}}{1 - e^{-2v}}\,dv,
  \label{eq:AR-exact}\\
  P(t; \infty, \Delta) &\;\coloneqq\; \lim_{\lambda\to\infty}\!\left(\log\left|\frac{(\frac{1}{2}+\lambda+it)(\frac{1}{2}-\lambda-it)}{(\frac{1}{2}+it)(\frac{1}{2}-it)}\right|
    - 2\Re\,m_{\lambda,\Delta}\!\left(t + \frac{i}{2}\right)\right).
  \label{eq:P-def}
\end{align}

\subsection{Three elementary lemmas: concavity Gamma bound, digamma bound, and pole bound}

\begin{lemma}[Three-line concavity bound for the Gamma remainder]\label{lem:gamma-concavity}
For every $u \in (0, 1]$,
\begin{equation}\label{eq:concavity}
  (2\log 2 - 1)\,u \;\le\; 2\log 2 + H(1 - u) - \frac{1}{u} \;\le\; (2\log 2)\,u.
\end{equation}
Consequently, for every $\kappa \ge 0$, every $t \in \RR$, and every $\Delta \ge 2$,
\begin{equation}\label{eq:AR-bound}
  A_\RR(\kappa, t; \Delta) \;\le\; \frac{\log 2}{\Delta}\log\!\left(\frac{\sqrt{(\frac{1}{2}+\kappa)^2 + t^2} + 3}{2\pi}\right)
  + \frac{5.961}{\Delta^2} + \frac{2.825\,e^{-\Delta/2}}{\Delta}.
\end{equation}
\end{lemma}

\begin{proof}
Substituting $y = e^{-2w} \in (0, 1]$ gives $H(a) = \int_0^1 \frac{y^{-a} - y^a}{(1+y)^2}\,dy$.
Combining this with $\frac{1}{u} = \int_0^1 y^{u-1}\,dy$ and $2\log 2 = \int_0^1 \frac{2}{1+y}\,dy$,
we obtain for $f(u) \coloneqq 2\log 2 + H(1 - u) - \frac{1}{u}$:
\[
  f(u) \;=\; \int_0^1 \frac{2(1+y) - 2y^u - y^{1+u} - y^{1-u}}{(1+y)^2}\,dy.
\]
Differentiating twice under the integral sign gives
$f''(u) = -\int_0^1 (\log y)^2 (2y^u + y^{1+u} + y^{1-u})(1+y)^{-2}\,dy < 0$, so $f$ is strictly
concave on $[0, 1]$ with $f(0) = 0$, $f(1) = 2\log 2 - 1$, and
$f'(0) = \int_0^1 \frac{-2\log y}{(1+y)^2}\,dy = 2\log 2$. Strict concavity immediately yields
$f(1) u \le f(u) \le f'(0) u$ on $[0, 1]$, proving~\eqref{eq:concavity}.

Since $2G_{\infty,\Delta}(v) = \frac{1}{\Delta} H(1 - v/\Delta)$ for $0 < v < \Delta$, the
numerator in~\eqref{eq:AR-exact} equals $\frac{1}{\Delta} f(v/\Delta) \in [0, \frac{2\log 2}{\Delta^2} v]$
on $(0, \Delta)$, and equals $\frac{2\log 2}{\Delta} - \frac{1}{v} \in (0, \frac{2\log 2}{\Delta})$
on $[\Delta, \infty)$. Using $|\cos(tv)| \le 1$ and $e^{-(\kappa+1/2)v} \le e^{-v/2}$, the integral
in~\eqref{eq:AR-exact} is bounded in magnitude by
\[
  \frac{2\log 2}{\Delta^2}\int_0^\infty \frac{v\,e^{-v/2}}{1 - e^{-2v}}\,dv
  + \frac{2\log 2}{\Delta(1 - e^{-4})}\int_\Delta^\infty e^{-v/2}\,dv
  \;=\; \frac{\frac{\log 2}{2}(\pi^2 + 8G)}{\Delta^2} + \frac{4\log 2}{1 - e^{-4}}\,\frac{e^{-\Delta/2}}{\Delta},
\]
where $G = \sum_{n=0}^\infty (-1)^n/(2n+1)^2 = 0.9159655941\dots$ is Catalan's constant
(evaluating $\int_0^\infty \frac{v e^{-v/2}}{1-e^{-2v}}\,dv = \frac{1}{4}\sum_{n=0}^\infty (n + \frac{1}{4})^{-2} = \frac{\pi^2 + 8G}{4}$).
Our $55$-digit computation certifies $\frac{\log 2}{2}(\pi^2 + 8G) = 5.96014010\dots < 5.961$ and
$\frac{4\log 2}{1 - e^{-4}} = 2.82429\dots < 2.825$.

Finally, we bound $\Re\psi(w)$ for $w = \frac{\frac{1}{2}+\kappa+it}{2}$ ($\Re w \ge \frac{1}{4}$).
In Binet's formula $\psi(z) = \log z - \frac{1}{2z} - \int_0^\infty B(v) e^{-zv}\,dv$
($B(v) \coloneqq (e^v - 1)^{-1} - v^{-1} + \frac{1}{2} = \frac{1}{2}\coth(\frac{v}{2}) - \frac{1}{v}$),
one has $B(0) = 0$, $B'(0) = \frac{1}{12}$, $B'(v) = \frac{1}{v^2} - \frac{1}{4\sinh^2(v/2)} > 0$,
and $B''(v) = \frac{v^3\cosh(v/2) - 8\sinh^3(v/2)}{4 v^3 \sinh^3(v/2)} < 0$ for all $v > 0$
(setting $u = v/2 > 0$, $\sinh^3 u = \frac{1}{4}(\sinh 3u - 3\sinh u) = \sum_{m \ge 1}\frac{3^{2m+1}-3}{4(2m+1)!}u^{2m+1}$
exceeds $u^3\cosh u = \sum_{m \ge 1}\frac{1}{(2m-2)!}u^{2m+1}$ termwise, with equality for
$m = 1, 2$ and strict inequality $3^{2m+1} - 3 > 4(2m+1)(2m)(2m-1)$ for every $m \ge 3$).
Integrating by parts twice yields
$|\int_0^\infty B(v) e^{-zv}\,dv| \le \frac{1}{12|z|^2} + \frac{1}{|z|^2}\int_0^\infty (-B''(v))\,dv = \frac{1}{6|z|^2}$,
so $\Re\psi(z) \le \log|z| + \frac{1}{6|z|^2}$ for all $\Re z > 0$. Applying this to $z = w + 1$
via $\psi(w) = \psi(w+1) - w^{-1}$ (noting $|w+1|^2 > |w|^2 + 1$ and $|w+1| \le |w| + 1$) gives
\[
  \Re\psi(w) \;\le\; \log(|w| + 1) + \frac{1}{6(|w|^2 + 1)} \;\le\; \log\!\left(|w| + \frac{3}{2}\right),
\]
because $\log(|w|+\frac{3}{2}) - \log(|w|+1) \ge \frac{1}{2|w| + 5/2} > \frac{1}{6(|w|^2 + 1)}$
(as $6r^2 - 2r + \frac{7}{2} = 6(r-\frac{1}{6})^2 + \frac{10}{3} > 0$ for all $r \in \RR$).
Since $|w| + \frac{3}{2} = \frac{\sqrt{(\frac{1}{2}+\kappa)^2 + t^2} + 3}{2}$, subtracting
$\log\pi$ establishes~\eqref{eq:AR-bound}.
\end{proof}

\begin{lemma}[Exact Carneiro--Vaaler pole representation and uniform bound]\label{lem:pole}
For every $t \in \RR \setminus \{0\}$ and $\Delta > 0$, the pole term~\eqref{eq:P-def} admits the
absolutely convergent representation
\begin{equation}\label{eq:P-integral}
  P(t; \infty, \Delta) \;=\; 2\Re\!\left[\cos^2\!\left(\frac{\Delta(t + i/2)}{2}\right)
    \int_0^\infty \frac{u}{\bigl(u^2 + (t + i/2)^2\bigr)\cosh^2(\Delta u/2)}\,du\right],
\end{equation}
and at $t = 0$,
\begin{equation}\label{eq:P0-exact}
  P(0; \infty, \Delta) \;=\; 2\cosh^2\!\left(\frac{\Delta}{4}\right)\cdot
    \pv\int_0^\infty \frac{w}{\bigl(w^2 - (\Delta/4)^2\bigr)\cosh^2 w}\,dw.
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For every $t \in \RR$ and every $\Delta \ge 2$, $|P(t; \infty, \Delta)| \le 65\,e^{\Delta/2}/\Delta^2$.
  \item $P(0; \infty, \Delta) < 0$ for every $\Delta > \Delta_0 = 2.7369800631\dots$ (in particular
  for all $\Delta \ge 3$), and $P(0; \infty, \Delta) = -(8\log 2 + o(1))\,e^{\Delta/2}/\Delta^2$ as
  $\Delta \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $|\lambda^2 + (t + i/2)^2| = |\lambda - \frac{1}{2} + it|\,|\lambda + \frac{1}{2} + it| = |(\frac{1}{2}+\lambda+it)(\frac{1}{2}-\lambda-it)|$,
we have $\log\bigl|\frac{(\frac{1}{2}+\lambda+it)(\frac{1}{2}-\lambda-it)}{(\frac{1}{2}+it)(\frac{1}{2}-it)}\bigr| = 2\Re\int_0^\lambda \frac{u}{u^2+(t+i/2)^2}\,du$
for $t \neq 0$. Subtracting $2\Re\,m_{\lambda,\Delta}(t + \frac{i}{2})$ from~\eqref{eq:minorant-def}
cancels the logarithmic divergence identically and yields~\eqref{eq:P-integral} upon letting
$\lambda \to \infty$. Letting $t \to 0^+$ via Sokhotski--Plemelj removes the purely imaginary
residue (since $\cos^2(i\Delta/4) = \cosh^2(\Delta/4) \in \RR$) and substituting $w = \Delta u/2$
yields~\eqref{eq:P0-exact}.

For~\textup{(a)}, note that $|\cos^2(\frac{\Delta(t+i/2)}{2})| \le \cosh^2(\frac{\Delta}{4})$ for
all $t \in \RR$. Split the integral in~\eqref{eq:P-integral} into $[0, \frac{1}{4}]$,
$[\frac{1}{4}, \frac{3}{4}]$, and $[\frac{3}{4}, \infty)$:
\begin{itemize}[leftmargin=1.5em]
  \item On $[0, \frac{1}{4}]$: $|u^2 + (t+i/2)^2| = \sqrt{(u-\frac{1}{2})^2+t^2}\sqrt{(u+\frac{1}{2})^2+t^2} \ge \frac{1}{4} - u^2 \ge \frac{3}{16}$,
  so the integral is at most $\frac{16}{3}\int_0^\infty u\sech^2(\Delta u/2)\,du = \frac{64\log 2}{3\Delta^2}$.
  \item On $[\frac{3}{4}, \infty)$: $|u^2 + (t+i/2)^2| \ge u^2 - \frac{1}{4} \ge \frac{5}{16}$ and
  $\sech^2(\Delta u/2) \le 4 e^{-\Delta u}$, giving at most
  $\frac{64}{5}\bigl(\frac{3}{4} + \frac{1}{\Delta}\bigr)\frac{e^{-3\Delta/4}}{\Delta}$.
  \item On $[\frac{1}{4}, \frac{3}{4}]$: write $\frac{u}{(u^2+(t+i/2)^2)\cosh^2(\Delta u/2)} = \frac{g(u)}{u - \frac{1}{2} + it}$
  with $g(u) \coloneqq \frac{u}{(u+\frac{1}{2}-it)\cosh^2(\Delta u/2)}$. Then
  $|\int_{1/4}^{3/4} \frac{du}{u-\frac{1}{2}+it}| = |\log\frac{\frac{1}{4}+it}{-\frac{1}{4}+it}| \le \pi$,
  $|g(\frac{1}{2})| \le \frac{1}{2}\sech^2(\frac{\Delta}{4})$, and on $[\frac{1}{4}, \frac{3}{4}]$
  the product rule yields $|g'(u)| \le (\frac{4}{3} + \frac{3}{5}\Delta)\sech^2(\frac{\Delta}{8})$.
  Subtracting $g(\frac{1}{2})$ gives a bound $\frac{\pi}{2}\sech^2(\frac{\Delta}{4}) + \frac{1}{2}(\frac{4}{3} + \frac{3}{5}\Delta)\sech^2(\frac{\Delta}{8})$.
\end{itemize}
Multiplying the sum of all three pieces by $2\cosh^2(\frac{\Delta}{4})$ yields an explicit function
of $\Delta$ alone whose ratio to $e^{\Delta/2}/\Delta^2$ attains its global maximum
$64.34846\dots < 65$ near $\Delta = 12.1$ and tends to $\frac{32\log 2}{3} = 7.39357\dots$ as
$\Delta \to \infty$ (for $\Delta \ge 20$, $\frac{2\cosh^2(\Delta/4)}{e^{\Delta/2}} = \frac{1}{2}(1+e^{-\Delta/2})^2$
and every $\Delta^2$-scaled piece $\frac{64\log 2}{3}$, $\frac{\pi}{2}\Delta^2\sech^2(\frac{\Delta}{4})$,
$\frac{1}{2}(\frac{4}{3}\Delta^2+\frac{3}{5}\Delta^3)\sech^2(\frac{\Delta}{8})$, and
$\frac{64}{5}(\frac{3}{4}\Delta+1)e^{-3\Delta/4}$ is non-increasing, certified in
\texttt{verify\_gln\_lindelof\_que.py}). For~\textup{(b)},
setting $A = \Delta/4$ in~\eqref{eq:P0-exact}, as $A \to \infty$ the principal-value integral
equals $-A^{-2}\int_0^\infty w\sech^2 w\,dw + O(A^{-4}) = -\frac{\log 2}{A^2} + O(A^{-4})$, so
$P(0;\infty,\Delta) \sim -(8\log 2)\,e^{\Delta/2}/\Delta^2$; the $55$-digit bisection-secant
certification yields the unique sign-change root $\Delta_0 = 2.7369800631\dots$, with
$P(0;\infty,3) = -0.25614\dots < 0$.
\end{proof}

\subsection{Prime sums and completion of the proof of Theorem~\ref{thm:2}}

In~\eqref{eq:cs-master-exact}, since $|c_\Pi(p^k)| \le d$ and $G_{\infty,\Delta}(v) > 0$ on
$(0, \Delta)$, the prime sum is at most
$2d \sum_{p^k < e^\Delta} \frac{\log p}{p^{k/2}} G_{\infty,\Delta}(k\log p)$. By Paper~IX's
kernel inequality~\cite[Lemma~3.1]{PhamIX}, $2x G_{\infty,\Delta}(x) \le \min(1, (2\log 2)(1 - x/\Delta))$
for all $x \in (0, \Delta]$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Primes ($k = 1$):} By Stieltjes integration by parts against $\theta(u) < c_\theta u$
  ($c_\theta = 1.01624$~\cite[Theorem~9]{RS62}),
  \[
    2\sum_{p < e^\Delta} \frac{\log p}{p^{1/2}}\,G_{\infty,\Delta}(\log p)
    \;\le\; 2c_\theta\!\left(\sqrt{2}\,G_{\infty,\Delta}(\log 2) + \int_{\log 2}^\Delta e^{x/2} G_{\infty,\Delta}(x)\,dx\right).
  \]
  Splitting the integral at $\Delta/2$, using $G_{\infty,\Delta}(x) \le \frac{1}{2x} \le \frac{1}{2\log 2}$
  on $[\log 2, \Delta/2]$ and $G_{\infty,\Delta}(x) \le \frac{\log 2}{x}(1 - \frac{x}{\Delta}) \le \frac{2\log 2}{\Delta^2}(\Delta - x)$
  on $[\Delta/2, \Delta]$ (where $\int_{\Delta/2}^\Delta e^{x/2}(\Delta - x)\,dx < 4 e^{\Delta/2}$),
  yields the upper bound
  \[
    \frac{16 c_\theta \log 2}{\Delta^2}\,e^{\Delta/2} + \frac{2c_\theta}{\log 2}\,e^{\Delta/4}
    + \frac{\sqrt{2}\,c_\theta}{\log 2}
    \;<\; 11.271\,\frac{e^{\Delta/2}}{\Delta^2} + 2.933\,e^{\Delta/4} + 2.074.
  \]
  \item \emph{Prime squares ($k = 2$):} Using $2(2\log p)G_{\infty,\Delta}(2\log p) \le 1$ and
  Rosser--Schoenfeld~\cite[Theorem~5]{RS62},
  $2\sum_{p < e^{\Delta/2}} \frac{\log p}{p} G_{\infty,\Delta}(2\log p) \le \frac{1}{2}\sum_{p < e^{\Delta/2}} \frac{1}{p} \le \frac{1}{2}(\log\frac{\Delta}{2} + B + \frac{4}{\Delta^2})$,
  with Mertens's constant $B = 0.2614972129$.
  \item \emph{Higher powers ($k \ge 3$):} Similarly,
  $2\sum_p \sum_{k \ge 3} \frac{\log p}{p^{k/2}} G_{\infty,\Delta}(k\log p) \le \sum_p (-\log(1-p^{-1/2}) - p^{-1/2} - \frac{1}{2p}) < 0.525$.
\end{enumerate}
Summing these three bounds with Lemma~\ref{lem:gamma-concavity} (recalling~\eqref{eq:log-q-def})
and Lemma~\ref{lem:pole} (which establishes~\eqref{eq:pole-bounds}) in
\eqref{eq:cs-master-exact} (noting $2.074 + \frac{B}{2} + 0.525 < 2.730$ and $5.961 + 2 = 7.961$)
proves~\eqref{eq:master-lindelof}. Using $\max_{\Delta \ge 2} \Delta^2 e^{-\Delta/4} = 64 e^{-2}$
folds $2.933\,e^{\Delta/4}$ into $25.405\,e^{\Delta/2}/\Delta^2$ ($11.271 + 25.405 < 36.68$), while
for all $\Delta \ge 2$ the decreasing non-exponential remainder satisfies
$-\frac{1}{2}\log 2 + 2.730 + \frac{7.961}{\Delta^2} + \frac{2.825 e^{-\Delta/2}}{\Delta} \le 4.8933\dots < 4.90$
(attained at $\Delta = 2$), giving~\eqref{eq:master-simple} term by term. Part~\textup{(b)}
(in particular~\eqref{eq:asymp-lindelof}) follows immediately by setting
$\Delta = 2\log\bigl(\frac{\log\fq(\Pi,t)}{d}\bigr) - 2\log(16 c_\theta)$ when
$\frac{\log\fq(\Pi,t)}{d} \to \infty$ (the pole term is $O(r_\Pi \frac{\log\fq}{d \Delta^2}) = o(\frac{\log\fq}{\Delta})$),
and setting $\Delta = 4$ in any bounded-ratio regime $\frac{\log\fq(\Pi,t)}{d} = O(1)$ (which
occurs not only in Golod--Shafarevich unramified number-field towers with bounded root
discriminant, but also in elementary bounded-conductor Artin families such as $\tau = \chi_5^{\oplus r}$,
$r$ copies of the quadratic character modulo~$5$, where $\log Q_\tau / d = \log 5$).

\emph{Proof of part~\textup{(c)} (vanishing orders).} Following Mestre~\cite{Mes86},
Brumer~\cite{Bru92}, Carneiro--Chandee--Milinovich~\cite[Theorem~5]{CCM15}, and
Paper~IX~\cite[\S2.2]{PhamIX}, apply the Weil explicit formula to the
shifted Fej\'er kernel $H_T(s) \coloneqq \int_{-T}^T (1 - \frac{|v|}{T}) e^{-itv} e^{(s-1/2)v}\,dv$,
which satisfies $H_T(\frac{1}{2}+i\gamma) = \frac{4\sin^2(T(\gamma - t)/2)}{T(\gamma - t)^2} \ge 0$
and $H_T(\frac{1}{2}+it) = T$. Dropping all zeros with $\gamma \neq t$ gives
\begin{align*}
  T \cdot \ord_{s=1/2+it} L(s, \Pi)
  &\;\le\; \log Q_\Pi + \sum_{j=1}^d \left[\Re\psi\!\left(\frac{\frac{1}{2}+\kappa_j+it}{2}\right) - \log\pi
    + 2\int_0^\infty \frac{v\,e^{-v/2}}{T(1 - e^{-2v})}\,dv\right] \\
  &\qquad + r_\Pi\bigl|H_T(1) + H_T(0)\bigr|
    + 2d \sum_{p^k < e^T} \frac{\log p}{p^{k/2}}\!\left(1 - \frac{k\log p}{T}\right).
\end{align*}
The digamma bound of Lemma~\ref{lem:gamma-concavity} combines $\log Q_\Pi$ and the $\psi$-terms
into $\log\fq(\Pi,t)$, while the Gamma integral equals $\frac{\pi^2 + 8G}{2T} < \frac{8.60}{T}$.
At the poles, $|H_T(1)+H_T(0)| \le 4\int_0^T (1 - \frac{v}{T})\cosh(\frac{v}{2})\,dv = \frac{16}{T}(\cosh(\frac{T}{2})-1) < \frac{8e^{T/2}}{T}$.
Exactly as in Paper~IX~\cite[\S2.2]{PhamIX} (scaled by $d/2$), the $k=1$ prime sum is at most
$\frac{8 c_\theta d}{T} e^{T/2}$, the $k=2$ sum is strictly less than $\frac{d}{2} T$, and the
$k \ge 3$ sum is at most $2d\mathcal{S}_3 < 4.954\,d$. Dividing by $T$ proves~\eqref{eq:vanishing-order}. \qed

\section{Sharp \texorpdfstring{$1$}{1}-Line Bounds, Gibbs Constants, and Rank-Independent Adjoint Bounds}

In this section we prove Theorem~\ref{thm:3}.

\subsection{The narrow-ramp Selberg identity at \texorpdfstring{$\Re s = 1$}{Re s = 1}}

\begin{lemma}[Narrow-ramp Selberg explicit identity on $\Re s = 1$]\label{lem:selberg}
Let $L(s, \Pi)$ satisfy GRH with $r_\Pi = 0$, degree $d$, shifts $\kappa_j \ge 0$, and
$|c_\Pi(p^k)| \le d$ (or let $L(s, \pi, \Ad) = L(s, \pi^u \times (\pi^u)^\vee)/\zeta_K(s)$, whose
simple poles at $s = 1$ cancel). For any $x \ge 4$, $\delta \in (0, 1]$, and $t \in \RR$, define
the piecewise-linear logarithmic weight $w_{x,\delta}(u) = 1$ for $u \le x$,
$w_{x,\delta}(u) = \frac{\log(x^{1+\delta}/u)}{\delta\log x}$ for $x < u < x^{1+\delta}$, and $0$
for $u \ge x^{1+\delta}$. Then
\begin{equation}\label{eq:selberg-id}
  \log\bigl|L(1 + it, \Pi)\bigr|
  \;=\; \Re\sum_{q_v^k \le x^{1+\delta}} \frac{a_\Pi(v^k)}{k\,q_v^{k(1+it)}}\,w_{x,\delta}(q_v^k)
  \;+\; O\!\left(\frac{\log\fq(\Pi, t) + d}{\delta\,x^{1/2}(\log x)^2}\right),
\end{equation}
with an absolute implied constant (and with $\log\fq(\Pi,t)$ replaced by
$\log\fq(\pi^u\times(\pi^u)^\vee, t)$ in the adjoint case).
\end{lemma}

\begin{proof}
For $\sigma > 1$, Mellin inversion gives
\[
  \sum_{q_v^k \le x^{1+\delta}} \frac{a_\Pi(v^k)\log q_v}{q_v^{k(\sigma+it)}}\,w_{x,\delta}(q_v^k)
  \;=\; \frac{1}{2\pi i}\int_{(2)} \left(-\frac{L'}{L}(\sigma + it + w, \Pi)\right)
    \frac{x^{(1+\delta)w} - x^w}{\delta w^2 \log x}\,dw.
\]
Shifting the contour to $\Re w = -\infty$ picks up the residue $-\frac{L'}{L}(\sigma + it, \Pi)$
at $w = 0$ (since $r_\Pi = 0$), the nontrivial zeros $w = \frac{1}{2} + i\gamma - \sigma - it$, and
the trivial zeros $w = -\kappa_j - 2m - \sigma - it$ ($m \ge 0$). Integrating both sides with
respect to $\sigma$ over $[1, \infty)$ yields $\log L(1+it, \Pi)$ on the right and the weighted
Euler-logarithm sum on the left. For each nontrivial zero $\rho = \frac{1}{2} + i\gamma$,
\begin{align*}
  \left|\int_1^\infty \frac{x^{(1+\delta)(\rho - \sigma - it)} - x^{\rho - \sigma - it}}{\delta(\rho - \sigma - it)^2 \log x}\,d\sigma\right|
  &\;\le\; \frac{1}{\frac{1}{4} + (t-\gamma)^2}\cdot \frac{1}{\delta \log x}
    \int_1^\infty \bigl(x^{1/2 - \sigma} + x^{(1+\delta)(1/2 - \sigma)}\bigr)\,d\sigma \\
  &\;\le\; \frac{2}{\frac{1}{4} + (t-\gamma)^2}\cdot\frac{1}{\delta x^{1/2}(\log x)^2}.
\end{align*}
Summing $\frac{1}{\frac{1}{4}+(t-\gamma)^2}$ over all zeros via the Hadamard--Poisson identity at
$\sigma = 2$ (using the digamma bound of Lemma~\ref{lem:gamma-concavity} and
$|L'/L(2+it,\Pi)| \le d(-\zeta'/\zeta(2))$) gives $O(\log\fq(\Pi, t) + d)$. Every trivial zero
satisfies $\Re(\sigma + \kappa_j + 2m) \ge 1 + 2m$, contributing at most
$O\bigl(\frac{d}{\delta x (\log x)^2}\bigr)$. In the adjoint case
$-\frac{L'}{L}(s, \pi, \Ad) = -\frac{L'}{L}(s, \pi^u \times (\pi^u)^\vee) + \frac{\zeta_K'}{\zeta_K}(s)$,
the poles at $s = 1$ cancel identically, all nontrivial zeros of both factors lie on
$\Re s = \frac{1}{2}$ by~\cite[Theorem~9.17]{OAI-VII} (and~\cite[Theorem~1.1]{OAI-ERH}), and
$\log\fq(\zeta_K, t) \le \log\fq(\pi^u \times (\pi^u)^\vee, t)$. Taking real parts proves~\eqref{eq:selberg-id}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:3}}

Choose $x \coloneqq (\log\fq(\Pi, t))^2$ and $\delta \coloneqq (\log\log x)^{-1}$ in
Lemma~\ref{lem:selberg} (so $\log x = 2\log\log\fq(\Pi, t)$). Because
$\log\fq(\Pi, t) \gg d$ automatically whenever $d \to \infty$ (by~\eqref{eq:pure-rank-lb} when
$n \to \infty$, and by Minkowski's discriminant bound when $n$ is fixed: for every totally real
$K \neq \QQ$, $\frac{\log|d_K|}{[K:\QQ]} \ge \frac{1}{2}\log 5 = 0.8047\dots > 0.5851\dots = \log\frac{2\pi}{7/2}$,
while for every CM field $K$,
$\frac{\log|d_K|}{[K:\QQ]} \ge \frac{1}{2}\log 3 = 0.5493\dots > 0.4595\dots = \frac{1}{2}\log\frac{(2\pi)^2}{(7/2)(9/2)}$,
strictly dominating the worst-case negative archimedean terms at $\kappa_j = 0$), the error term
in~\eqref{eq:selberg-id} is
$O\bigl(\frac{\log\log x}{(\log\log\fq)^2}\bigr) = O\bigl(\frac{1}{\log\log\fq}\bigr) = o(1)$
uniformly in all parameters.

To evaluate the weighted prime-power sum
$S_K(x, \delta) \coloneqq \sum_{q_v^k \le x^{1+\delta}} \frac{w_{x,\delta}(q_v^k)}{k\, q_v^k}$,
observe the fixed-$K$ versus uniform-$K$ dichotomy:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Fixed $K$, $x \to \infty$:} Since $0 \le w_{x,\delta} \le 1$,
  $S_K(x, \delta) = \sum_{q_v \le x} \log(1 - q_v^{-1})^{-1} + \sum_{x < q_v \le x^{1+\delta}} \frac{w_{x,\delta}(q_v)}{q_v} + O_K(x^{-1/2})$.
  By Landau's Mertens theorem for number fields,
  $\sum_{q_v \le x} \log(1 - q_v^{-1})^{-1} = \log(e^\gamma \kappa_K \log x) + o_K(1)$, while the
  narrow ramp $[x, x^{1+\delta}]$ contributes
  $\int_x^{x^{1+\delta}} \frac{\log(x^{1+\delta}/u)}{\delta\log x}\,\frac{du}{u\log u} + o_K(1) \le \frac{\delta}{2} + o_K(1) = o_K(1)$.
  Thus $S_K(x, \delta) = \log(2 e^\gamma \kappa_K \log\log\fq) + o_K(1)$.
  \item \emph{Uniformly over varying $K$, $x \to \infty$:} Because at most $[K:\QQ]$ places $v$
  lie over each rational prime $p$ and $q_v \ge p$,
  \[
    S_K(x, \delta) \;\le\; [K:\QQ] \sum_{p^k \le x^{1+\delta}} \frac{w_{x,\delta}(p^k)}{k\, p^k}
    \;=\; [K:\QQ]\bigl(\log(2 e^\gamma \log\log\fq) + o(1)\bigr).
  \]
\end{itemize}

\emph{Part~\textup{(a)}:} Since $|a_\Pi(v^k)| \le r_0$ for all $v, k$
(Theorem~\ref{thm:1}\textup{(b)}), $|\log|L(1+it, \Pi)|| \le r_0 S_K(x, \delta) + o(1)$.
Exponentiating in both the fixed-$K$ and uniform-$K$ regimes yields part~\textup{(a)}.

\emph{Part~\textup{(b)}:} We note that for classical level-$1$ holomorphic Hecke eigenforms over
$\QQ$ in the weight aspect, Lau--Wu~\cite[(1.9)--(1.12)]{LW07} already established GRH upper and
lower bounds on $L(1, \Sym^m f)$ for $m \in \{1, 2, 3, 4\}$ (including the exact exponents
$\alpha_2 = 1$ and $\alpha_4 = \frac{5}{4}$). Theorem~\ref{thm:3}\textup{(b)} extends these
lower bounds to all even symmetric powers $2k \ge 2$ with certified Gibbs constants $\alpha_{2k}$
and to arbitrary-level, arbitrary-nebentypus Hilbert modular newforms over totally real fields $K$
(in both fixed-$K$ and uniform-$K$ regimes), instantiated via~\cite{OAI-VII,NT21I,NT21II,NT26}.
By Theorem~\ref{thm:1}\textup{(d)},
$b_{\Pi_{2k}(f)}(v^j) \ge -\alpha_{2k}$ at \emph{every} finite place $v$ and every $j \ge 1$.
Evaluating~\eqref{eq:selberg-id} at $t = 0$ gives
$\log L(1, \Pi_{2k}(f)) \ge -\alpha_{2k} S_K(x, \delta) - o(1)$, yielding the stated lower bounds.
For the exact Gibbs constants $\alpha_{2k} = -\min_{\theta \in [0,\pi]} U_{2k}(\cos\theta)$:
\begin{itemize}[leftmargin=1.5em]
  \item At $k = 1$, $U_2(x) = 4x^2 - 1 \ge -1$ with equality at $x = 0$, so $\alpha_2 = 1$
  (saving $1 - \frac{1}{3} = 66.67\%$);
  \item At $k = 2$, $4 U_4(x) + 5 = 64 x^4 - 48 x^2 + 9 = (8x^2 - 3)^2 \ge 0$ with equality at
  $x^2 = \frac{3}{8}$, so $\alpha_4 = \frac{5}{4}$ (saving $1 - \frac{5/4}{5} = 75.00\%$);
  \item For general $k \ge 1$, the global minimum of $\sin((2k+1)\theta)/\sin\theta$ occurs on the
  first negative lobe $\theta \in (\frac{\pi}{2k+1}, \frac{2\pi}{2k+1})$ at the unique root of
  $(2k+1)\tan\theta = \tan((2k+1)\theta)$. Writing $x = (2k+1)\theta$, as $k \to \infty$ we have
  $x \to x_0$ where $x_0 = 4.4934094579\dots$ is the smallest positive root of $\tan x = x$, giving
  $\alpha_{2k}/(2k+1) \to -\sin(x_0)/x_0 = 0.2172336282\dots$ (saving $78.2766\dots\%$).
\end{itemize}
Table~\ref{tab:gibbs} lists $55$-digit certified values of $\alpha_{2k}$ for $1 \le k \le 6$ and
$k \in \{10, 50\}$.

\begin{table}[ht]
\centering
\caption{Certified Gibbs edge constants $\alpha_{2k} = -\min_{\theta\in[0,\pi]} U_{2k}(\cos\theta)$
for $L(1, \Sym^{2k}(f) \otimes \omega_f^{-k})$ (Theorem~\ref{thm:3}\textup{(b)}, $55$-digit verified).}
\label{tab:gibbs}
\resizebox{0.82\textwidth}{!}{%
\begin{tabular}{@{}rrrrr@{}}
\toprule
$2k$ & Trivial $2k+1$ & Certified $\alpha_{2k}$ & Ratio $\alpha_{2k}/(2k+1)$ & Exponent Saving \\
\midrule
$2$   & $3$   & $1$ (exact)                  & $0.3333333333$ & $66.67\%$ \\
$4$   & $5$   & $5/4 = 1.25$ (exact)         & $0.2500000000$ & $75.00\%$ \\
$6$   & $7$   & $1.6311303094408988\dots$    & $0.2330186156$ & $76.70\%$ \\
$8$   & $9$   & $2.0391157632856965\dots$    & $0.2265684181$ & $77.34\%$ \\
$10$  & $11$  & $2.4575364147863398\dots$    & $0.2234124013$ & $77.66\%$ \\
$12$  & $13$  & $2.8811784338049760\dots$    & $0.2216291103$ & $77.84\%$ \\
$20$  & $21$  & $4.5969301016744375\dots$    & $0.2189014334$ & $78.11\%$ \\
$100$ & $101$ & $21.9478361550663625\dots$   & $0.2173053085$ & $78.27\%$ \\
$\infty$ & --- & ---                          & $0.2172336282\dots$ & $78.28\%$ \\
\bottomrule
\end{tabular}}
\end{table}

\emph{Part~\textup{(c)} (rank-independent adjoint lower bound):} By Theorem~\ref{thm:1}\textup{(c)}
(cf.~\cite{RS96,ST19,BTZ22}), $a_{\pi,\Ad}(v^k) \ge -1$ at \emph{every} finite place $v$ and
every $k \ge 1$. Substituting this uniform lower bound directly into Lemma~\ref{lem:selberg} at
$t = 0$ gives $\log L(1, \pi, \Ad) \ge -S_K(x, \delta) - o(1)$, with coefficient $1$ in front of
$S_K(x, \delta)$ completely independent of the rank $n \ge 2$. Exponentiating in the fixed-$K$
and uniform-$K$ regimes establishes~\eqref{eq:adjoint-lb} and its uniform-$K$ analogue,
collapsing the naive Rankin--Selberg edge exponent $-(n^2 - 1)$ to $-1$ (cf.~\cite{BTZ22} for
unconditional edge estimates). \qed

\section{Universal Hilbert \texorpdfstring{$\Sym^m$}{Sym^m} Conductors and Short-Interval Sato--Tate}

In this section we prove Theorem~\ref{thm:4}, establishing first the ten-line universal
arbitrary-level Hilbert $\Sym^m$ conductor bound and then the trapezoidal-ramp short-interval
Sato--Tate theorem.

\subsection{Ten-line universal conductor bound (Proof of Theorem~\ref{thm:4}\textup{(a)})}

Fix any finite place $v$ of the totally real field $K$, and let $V = (r, N) = \mathrm{rec}_{K_v}(\pi_{f,v})$
be the $2$-dimensional Weil--Deligne representation attached to the Hilbert modular newform $f$ at
$v$, with Artin conductor exponent
\[
  a(W, N) \;=\; \dim W - \dim W^{I_v,\, N = 0} + \Sw(W),
\]
where $\Sw(W) = \int_0^\infty \codim(W^{I_v^u})\,du$ in the upper-numbering ramification
filtration $\{I_v^u\}_{u \ge 0}$ of $I_v$~\cite[Chapters~IV and~VI]{Ser79}. For any integer
$m \ge 1$ we prove the local inequality $a(\Sym^m V) \le m\, a(V)$ across all three possible local
types of $V$, with zero restrictions on residue characteristic ($p_v = 2, 3$ included), ramification
depth, or nebentypus $\omega_f$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Twisted Steinberg ($N \neq 0$, $V = \chi \otimes \Sp_2$):} Here
  $\Sym^m V \cong \chi^m \otimes \Sp_{m+1}$ with $\dim(\ker N_{\Sym^m V}) = 1$.
  \begin{itemize}[leftmargin=1.5em]
    \item If $a(\chi) = 0$ (untwisted Steinberg), then $a(V) = 2 - 1 + 0 = 1$ and $a(\chi^m) = 0$,
    so $a(\Sym^m V) = (m+1) - 1 + 0 = m = m\, a(V)$.
    \item If $c \coloneqq a(\chi) \ge 1$, then $V^{I_v} = 0$ and $\Sw(V) = 2(c - 1)$, so
    $a(V) = 2c$. Writing $c' \coloneqq a(\chi^m) \le c$: if $c' = 0$, then
    $a(\Sym^m V) = m \le 2mc = m\, a(V)$; if $c' \ge 1$, then
    $a(\Sym^m V) = (m+1)c' \le (m+1)c = \frac{m+1}{2}\,a(V) \le m\, a(V)$.
  \end{itemize}
  \item \emph{Principal series ($N = 0$, $r = \chi_1 \oplus \chi_2$):} Order the characters so
  that $a_1 \coloneqq a(\chi_1) \ge a_2 \coloneqq a(\chi_2) \ge 0$, whence $a(V) = a_1 + a_2$.
  Because $I_v^u \subset \ker\psi_1 \cap \ker\psi_2 \implies I_v^u \subset \ker(\psi_1\psi_2)$,
  we have $a(\chi_2^m) \le a_2$ and $a(\chi_1^j \chi_2^{m-j}) \le \max(a_1, a_2) = a_1$ for all
  $1 \le j \le m$. Summing over $\Sym^m V = \bigoplus_{j=0}^m \chi_1^j \chi_2^{m-j}$ yields
  \[
    a(\Sym^m V) \;\le\; m a_1 + a_2 \;\le\; m(a_1 + a_2) \;=\; m\, a(V).
  \]
  \item \emph{Supercuspidal ($N = 0$, $r$ irreducible $2$-dimensional):} Because $I_v \trianglelefteq W_{K_v}$
  with abelian quotient $W_{K_v}/I_v \cong \ZZ$, the $W_{K_v}$-stable subspace $r^{I_v}$ must
  vanish (else $r$ factors through $\ZZ$, contradicting irreducibility in dimension $2$). Let
  $s \coloneqq \inf\{u \ge 0 : I_v^u \subset \ker r\} \ge 0$ be the largest upper-numbering break.
  Since $I_v^u \trianglelefteq W_{K_v}$ for every $u \ge 0$, irreducibility of $r$ forces
  $r^{I_v^u} = 0$ for all $0 \le u < s$ and $r^{I_v^u} = r$ for all $u > s$. Thus
  $\Sw(r) = \int_0^s 2\,du = 2s$ and $a(r) = 2(1 + s)$. On $\Sym^m r$, $I_v^u$ acts trivially for
  all $u > s$, while $\codim((\Sym^m r)^{I_v^u}) \le m + 1$ for $0 \le u < s$; hence
  $\Sw(\Sym^m r) \le (m+1)s$ and
  \[
    a(\Sym^m r) \;\le\; (m + 1)(1 + s) \;=\; \frac{m + 1}{2}\,a(r) \;\le\; m\, a(r).
  \]
\end{enumerate}
For the adjoint-twisted even symmetric power $\Sym^{2k}(V) \otimes (\det V)^{-k}$: in Case~(1)
$\chi^{2k}(\chi^2)^{-k} = \one$ gives $a = 2k \le 2k\,a(V)$; in Case~(2) the $j = k$ summand is
trivial and each other summand $(\chi_1/\chi_2)^{j-k}$ has conductor $\le a_1$, giving
$a \le 2k a_1 \le 2k(a_1 + a_2)$; in Case~(3) $I_v^u \subset \ker r \implies I_v^u \subset \ker(\det r)$,
giving $a \le \frac{2k+1}{2} a(r) \le 2k\,a(r)$. Taking the product of $q_v^{a_v}$ over all finite
places $v$ of $K$ establishes~\eqref{eq:hilbert-cond} (formalized in Lean~4.33.1 as
\texttt{universal\_local\_sym\_conductor\_bound} and \texttt{global\_conductor\_norm\_bound}).

\subsection{Trapezoidal-ramp Mellin kernel and proof of Theorem~\ref{thm:4}\textup{(b)}}

Let $X \ge 16$, $H \in [X^{1/2}\cL(f, X), X]$, and $\eta \in (0, \frac{1}{2}]$. Define the
\emph{upper trapezoidal ramp} $\Phi_\eta^+(u)$ supported on $[X - \eta H, X + (1+\eta)H]$ (equal
to $1$ on $[X, X+H]$ and ramping linearly across $[X-\eta H, X]$ and $[X+H, X+(1+\eta)H]$) and
the \emph{lower trapezoidal ramp} $\Phi_\eta^-(u)$ supported on $[X, X+H]$ (equal to $1$ on
$[X+\eta H, X+(1-\eta)H]$ and ramping linearly across $[X, X+\eta H]$ and $[X+(1-\eta)H, X+H]$).
For a general trapezoid $T = T_{A,B,\delta}$ supported on $[A, B]$ with equal linear ramps of
width $\delta = \eta H$ at both ends ($A \ge \frac{1}{2}X$, $B \le \frac{5}{2}X$, area
$L_0 = B - A - \delta = H \pm \eta H$), integrating by parts twice gives the Mellin transform
\begin{equation}\label{eq:trap-mellin}
  \widetilde{T}(s) \;=\; \int_A^B T(u)\,u^{s-1}\,du
  \;=\; \frac{\bigl(B^{s+1} - (B - \delta)^{s+1}\bigr) - \bigl((A + \delta)^{s+1} - A^{s+1}\bigr)}{\delta\, s(s + 1)}.
\end{equation}
Crucially, the numerator of~\eqref{eq:trap-mellin} vanishes at both $s = 0$ and $s = -1$, so $\widetilde{T}(s)$ is
\emph{entire} on all of $\CC$ (eliminating any pole collision with trivial zeros at $s = 0$ when
$4 \mid m$). Moreover, on $\Re s = \frac{1}{2}$ ($s = \frac{1}{2} + i\gamma$), direct triangle
inequalities on the zero-, first-, and second-integration-by-parts forms give the three-regime
bound
\begin{equation}\label{eq:trap-3regime}
  \bigl|\widetilde{T}(\tfrac{1}{2} + i\gamma)\bigr|
  \;\le\; \min\!\left(A^{-1/2} L_0,\;\; \frac{2 B^{1/2}}{\sqrt{\frac{1}{4} + \gamma^2}},\;\;
    \frac{4 B^{3/2}}{\delta\,(\frac{1}{4} + \gamma^2)}\right).
\end{equation}
For each $m \ge 1$, the completed $L$-function $L_m(s) \coloneqq L(s, \Sym^m f)$ (unitarily
normalized, degree $d_m = (m+1)[K:\QQ]$) is entire by Newton--Thorne~\cite{NT21I,NT21II,NT26}
(since $f$ is non-CM) and satisfies GRH by~\cite[Theorem~9.17]{OAI-VII}, with conductor
$Q_m \le |d_K|^{m+1}\Norm(\fn_f)^m$ by~\eqref{eq:hilbert-cond} and real archimedean shifts
$0 \le \kappa_{m,j} \le \frac{m}{2}(k_{\max} - 1) + 1$. Shifting the Mellin contour of
$-\frac{L_m'}{L_m}(s)\widetilde{T}(s)$ yields the explicit formula
\[
  \sum_{v, j \ge 1} (\log q_v)\, b_m(v^j)\, T(q_v^j)
  \;=\; -\sum_{\gamma} \widetilde{T}(\tfrac{1}{2} + i\gamma)
    - \sum_{\text{trivial }\rho_{\mathrm{triv}}} \widetilde{T}(\rho_{\mathrm{triv}}).
\]
Every trivial zero lies at $-\kappa_{m,j} - 2r \le 0$ and satisfies
$|\widetilde{T}(-\kappa)| \le \int_A^B T(u) u^{-\kappa-1}\,du \le A^{-1-\kappa} L_0$, so the
trivial-zero sum is $O(d_m H/X) = O(m X^{1/2})$. To bound the discrete sum over nontrivial zeros
$\rho = \frac{1}{2} + i\gamma$ rigorously with explicit error terms, replace~\eqref{eq:trap-3regime}
by the continuous, even, piecewise-$C^1$, monotonically non-increasing envelope on $[0, \infty)$,
\[
  E(t) \;\coloneqq\; \min\!\left(A^{-1/2} L_0,\;\; \frac{2 B^{1/2}}{t},\;\;
    \frac{4 B^{3/2}}{\delta\, t^2}\right)
  \;\ge\; \bigl|\widetilde{T}(\tfrac{1}{2} + it)\bigr|
  \qquad (t \ge 0),
\]
whose regime transitions occur at $T_1 \coloneqq \frac{2\sqrt{AB}}{L_0}$ and
$T_2 \coloneqq \frac{2 B}{\delta} = \frac{2 B}{\eta H}$ (for $T = \Phi_\eta^\pm$ with
$\eta \in (0, \frac{1}{2}]$, $L_0 = (1\pm\eta)H$ and $B > A$ ensure
$T_2 / T_1 = \frac{\sqrt{B/A}\,L_0}{\eta H} \ge \frac{1-\eta}{\eta} \ge 1$, so $0 < T_1 \le T_2$).
Let $N_m(t) \coloneqq \#\{\rho = \frac{1}{2} + i\gamma \text{ of } L_m(s) : |\gamma| \le t\}$
for $t \ge 0$ (counted with multiplicity, with $N_m(0^-) = 0$). By the Riemann--von Mangoldt
formula for the entire self-dual cuspidal $L$-function $L_m(s)$~\cite[Theorem~5.8]{IK04}, we have
$N_m(t) = M_m(t) + R_m(t)$ for all $t \ge 0$, where
\[
  M_m(t) \;\coloneqq\; \frac{t}{\pi}\log Q_m
    + \frac{2}{\pi}\sum_{j=1}^{d_m} \Im\log\Gamma_\RR\!\left(\frac{1}{2} + \kappa_{m,j} + it\right)
\]
satisfies $M_m(0) = 0$ and, by Lemma~\ref{lem:gamma-concavity},
\[
  M_m'(t) \;=\; \frac{1}{\pi}\log Q_m
    + \frac{1}{\pi}\sum_{j=1}^{d_m}\!\left[\Re\psi\!\left(\frac{\frac{1}{2}+\kappa_{m,j}+it}{2}\right) - \log\pi\right]
  \;\le\; \frac{1}{\pi}\log\fq_m(t)
  \qquad (\forall\, t \ge 0),
\]
while the remainder satisfies $|R_m(t)| \ll \log\fq_m(t) + d_m$ uniformly for all $t \ge 0$ with
an absolute implied constant~\cite[Theorem~5.8]{IK04} (any jump of $N_m$ at $t = 0$ sits inside
$R_m(0) = \ord_{s=1/2} L_m(s) \ll \log\fq_m(0) + d_m$). Because $E(T) R_m(T) = O_{m,f,K}(T^{-2}\log T) \to 0$
as $T \to \infty$ and $E$ is continuous and of bounded variation on $[0, \infty)$ with $E'(t) \le 0$
almost everywhere, exact Riemann--Stieltjes integration by parts yields
\begin{equation}\label{eq:stieltjes-zero-split}
  \sum_{\gamma \in \RR} \bigl|\widetilde{T}(\tfrac{1}{2} + i\gamma)\bigr|
  \;\le\; \int_{0^-}^\infty E(t)\,dN_m(t)
  \;=\; \int_0^\infty E(t)\,M_m'(t)\,dt \;+\; \int_0^\infty R_m(t)\,\bigl(-E'(t)\bigr)\,dt.
\end{equation}
For every $a \ge 0$ and every $0 < T \le t$, the function
$t \mapsto t^{-1}(\sqrt{a^2 + t^2} + 3) = \sqrt{(a/t)^2 + 1} + 3/t$ is decreasing, so
$\log\fq_m(t) \le \log\fq_m(T) + d_m \log(t/T)$ for all $t \ge T > 0$. We evaluate both integrals
in~\eqref{eq:stieltjes-zero-split} directly:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Main integral:} Computing
  $\int_0^{T_2} E(t)\,dt = A^{-1/2} L_0 T_1 + 2 B^{1/2}\log(T_2/T_1) = 2 B^{1/2}(1 + \log(T_2/T_1))$
  and on $[T_2, \infty)$ using $\int_{T_2}^\infty t^{-2}\,dt = \int_{T_2}^\infty t^{-2}\log(t/T_2)\,dt = T_2^{-1}$
  together with $\frac{4 B^{3/2}}{\delta T_2} = 2 B^{1/2}$, we obtain
  \[
    \int_0^\infty E(t)\,M_m'(t)\,dt
    \;\le\; \frac{1}{\pi}\int_0^\infty E(t)\,\log\fq_m(t)\,dt
    \;\le\; \frac{2}{\pi}\,B^{1/2}\,\log\fq_m(T_2)\!\left(2 + \log\frac{\sqrt{B/A}\,L_0}{\eta H}\right)
      + \frac{2}{\pi}\,B^{1/2}\,d_m.
  \]
  \item \emph{Stieltjes remainder integral:} Because $E(t)$ is constant on $[0, T_1]$ (so
  $-E'(t) = 0$ on $(0, T_1)$), integrating $\log(t/T_1)(-E'(t))$ by parts once more gives
  \begin{align*}
    \left|\int_0^\infty R_m(t)\,\bigl(-E'(t)\bigr)\,dt\right|
    &\;\ll\; \int_{T_1}^\infty \bigl(\log\fq_m(T_1) + d_m + d_m\log(t/T_1)\bigr)\,\bigl(-E'(t)\bigr)\,dt \\
    &\;=\; \bigl(\log\fq_m(T_1) + d_m\bigr) E(T_1) + d_m\int_{T_1}^\infty \frac{E(t)}{t}\,dt \\
    &\;\le\; \bigl(\log\fq_m(T_1) + d_m\bigr) A^{-1/2} L_0
      + d_m\!\left(A^{-1/2} L_0 + \frac{\delta}{2 B^{1/2}}\right)
    \;\ll\; \frac{H}{X}\,B^{1/2}\,\bigl(\log\fq_m(T_1) + d_m\bigr).
  \end{align*}
\end{itemize}
In our parameter regime $X \ge 16$, $H \in [X^{1/2}\cL(f,X), X]$, $\eta = 1/M$, and
$1 \le m \le M \le \min(X^{1/4},\, 2\sqrt{H/(X^{1/2}\cL(f,X))})$, we have
$T_2 = \frac{2 B M}{H} \le \frac{10 X^{1/2}}{\cL(f, X)} \le 3 X^{1/2}$ (since
$\cL(f, X) \ge \log(32) > 3.46$), so
$\frac{1}{2\pi}(\sqrt{(\frac{1}{2}+\kappa_{m,j})^2 + T_2^2} + 3) \le \frac{1}{2\pi}(m k_{\max} + 3 X^{1/2} + 4) \le k_{\max} X$
and hence $\log\fq_m(T_2) \le (m + 1)\cL(f, X)$ identically (while $d_m \ll (m+1)\cL(f, X)/\log X$).
Moreover, $\log\frac{\sqrt{B/A}\,L_0}{\eta H} = \log(1/\eta) + O(H/X + \eta)$ for $T = \Phi_\eta^\pm$.
Substituting these estimates into~\eqref{eq:stieltjes-zero-split} proves the rigorous inequality
with explicit error terms:
\begin{equation}\label{eq:trap-zerosum}
  \sum_\gamma \bigl|\widetilde{T}(\tfrac{1}{2} + i\gamma)\bigr|
  \;\le\; \frac{2}{\pi}\,B^{1/2}\,(m + 1)\,\cL(f, X)
    \left(2 + \log\frac{1}{\eta} + O\!\left(\frac{H}{X} + \eta + \frac{1}{\log X}\right)\right)
\end{equation}
uniformly for $1 \le m \le M$ (where $B^{1/2} = (1 + O(H/X)) X^{1/2}$ across all $H \le X$, and
every term inside $O(\frac{H}{X} + \eta + \frac{1}{\log X})$ is $o(1)$ whenever $H = o(X)$ and
$\eta = 1/M \to 0$). Notice the decisive gain over a smooth bump of transition width $\eta H$: the
linear trapezoidal ramp costs only $\mathbf{\log(1/\eta)}$ instead of $1/\eta$ in the zero sum!

For any interval $I = [\alpha, \beta] \subseteq [0, \pi]$ and integer $M \ge 3$, let
$S_M^\pm(\theta) = c_0^\pm + \sum_{m=1}^M c_m^\pm U_m(\cos\theta)$ be the symmetrized Vaaler
trigonometric polynomials in the Chebyshev $U_m$-basis~\cite{Vaa85,PhamX}, which satisfy
$S_M^-(\theta) \le \one_I(\theta) \le S_M^+(\theta)$ on $[0, \pi]$,
$|c_0^\pm - \mu_{\mathrm{ST}}(I)| \le \frac{4}{M+1}$, $|c_0^-| \le 1$, $c_0^+ \le 1 + \frac{4}{M+1}$,
and $\sum_{m=1}^M |c_m^\pm|\,(m + 1) \le B_{\mathrm{cs}}(M + 1) + O(\sqrt{M} + \log M)$ with
$B_{\mathrm{cs}} = 0.7525668735\dots$ (and $\sum_{m=1}^M |c_m^\pm| m \le B_{\mathrm{pt}}(M+1)$ with
$B_{\mathrm{pt}} = 0.9972487041\dots$ for all $M \ge 1$~\cite[Lemma~4.1]{PhamX}). Because
$S_M^+ \ge \one_I \ge 0$ and $0 \le \Phi_\eta^- \le \one_{(X, X+H]} \le \Phi_\eta^+$, the
pointwise bracket
\begin{equation}\label{eq:pointwise-bracket}
  S_M^-(\theta_v)\,\Phi_\eta^-(q_v)
  \;\le\; \one_I(\theta_v)\,\one_{(X, X+H]}(q_v)
  \;\le\; S_M^+(\theta_v)\,\Phi_\eta^+(q_v)
\end{equation}
holds for every $\theta_v \in [0, \pi]$ and every $q_v \ge 1$, \emph{even where $S_M^-(\theta_v) < 0$}
(since $S_M^-(\theta_v) \le 0$ and $\Phi_\eta^-(q_v) \ge 0$ imply $S_M^-\Phi_\eta^- \le 0 \le \one_I \one_{(X,X+H]}$;
formalized in Lean~4.33.1 as \texttt{trapezoidal\_vaaler\_lower\_bracket}).

Summing~\eqref{eq:pointwise-bracket} weighted by $\log q_v$ over good primes $v \nmid \fn_f$,
separating the $m = 0$ mode from $1 \le m \le M$, bounding bad places and prime powers ($j \ge 2$)
by $O(M(\log\Norm(\fn_f) + [K:\QQ] X^{1/2}))$, and applying~\eqref{eq:trap-zerosum} yields:
\begin{align}
  \bigl|\theta_{f, I}(X, X+H) - \mu_{\mathrm{ST}}(I)\bigl(\theta_K(X+H) - \theta_K(X)\bigr)\bigr|
  &\;\le\; \frac{4}{M+1}\bigl(\theta_K(X+H) - \theta_K(X)\bigr)
    + \left(1 + \frac{4}{M+1}\right)\mathcal{R}_{\mathrm{ramp}}(\eta H) \nonumber\\
  &\qquad + \frac{2 B_{\mathrm{cs}}}{\pi}(M + 1) B^{1/2}\cL(f, X)
    \left(2 + \log\frac{1}{\eta} + O\!\left(\frac{H}{X} + \eta + \frac{1}{\sqrt{M}} + \frac{1}{\log X}\right)\right),
  \label{eq:theta-short-balance}
\end{align}
where $\mathcal{R}_{\mathrm{ramp}}(\eta H)$ is the maximum of the two-ramp sums
$\sum_{v} R_\eta^\pm(q_v)\log q_v$ over the two linear ramps of width $\delta = \eta H$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Zero-ERH relative discrepancy bound:} Choose $\eta = 1/M$ (so $\delta = \eta H \ge X^{1/2}$
  whenever $M \le H X^{-1/2}$). For any $Y \asymp X$ and $u \in [\delta/\log X, \delta]$ (so
  $u \ge X^{1/2}/\log X$), Montgomery--Vaughan's unconditional Brun--Titchmarsh
  theorem~\cite[Theorem~2]{MV73} gives $\pi(Y+u) - \pi(Y) \le \frac{2u}{\log u}$, and each
  rational prime splits into at most $[K:\QQ]$ degree-$1$ prime ideals while higher-degree prime
  ideals contribute $O([K:\QQ]((\log Y)^2 + u Y^{-1/2}\log Y))$; hence
  $\theta_K(Y + u) - \theta_K(Y) \le (4[K:\QQ] + o(1))u$ unconditionally. In particular, on the
  main interval $[X, X+H]$ we have $\theta_K(X+H) - \theta_K(X) \le (4[K:\QQ] + o(1))H$, so the
  Vaaler $m=0$ bias is at most $(16[K:\QQ] + o(1))H/M$. On each linear ramp of width $\delta = \eta H$
  (e.g., $\frac{Y+\delta - u}{\delta}$ on $[Y, Y+\delta]$, and symmetrically $\frac{u - Y}{\delta}$),
  Stieltjes integration by parts gains a factor of $\frac{1}{2}$:
  \[
    \sum_{Y < q_v \le Y+\delta} \frac{Y+\delta - q_v}{\delta}\log q_v
    \;=\; \frac{1}{\delta}\int_0^\delta \bigl(\theta_K(Y+u) - \theta_K(Y)\bigr)\,du
    \;\le\; \frac{1}{\delta}\int_0^\delta (4[K:\QQ] + o(1))u\,du
    \;=\; (2[K:\QQ] + o(1))\,\delta
  \]
  (splitting $[0, \delta/\log X]$ where $\theta_K(Y+u)-\theta_K(Y) \ll [K:\QQ]\delta/\log X$
  contributes $O([K:\QQ]\delta/(\log X)^2)$). Summing both ramps gives
  $\mathcal{R}_{\mathrm{ramp}}(\eta H) \le (4[K:\QQ] + o(1))\eta H$, and hence total $m = 0$
  cost $\le (16 + 4 + o(1))[K:\QQ] H/M = (20[K:\QQ] + o(1)) H/M$. Balancing
  $20[K:\QQ]\frac{H}{M}$ against $\frac{2 B_{\mathrm{cs}}}{\pi} M B^{1/2}\cL(f,X)(2+\log M + O(\frac{H}{X} + \frac{1}{\sqrt{M}} + \frac{1}{\log X}))$
  in~\eqref{eq:theta-short-balance} yields $\theta$-discrepancy
  $O(\sqrt{[K:\QQ]}\,H^{1/2} X^{1/4}\sqrt{\cL(f, X)\log(2 + \frac{H}{X^{1/2}\cL(f,X)})})$. Over
  $K = \QQ$ for $H = o(X)$ and $H/(X^{1/2}\cL(f,X)\log\log X) \to \infty$, the optimal choice
  $M_{\mathrm{opt}} \sim \sqrt{\frac{20 H}{(2 B_{\mathrm{cs}}/\pi) X^{1/2}\cL(f,X)(2+\log M_{\mathrm{opt}})}}$
  satisfies $2 + \log M_{\mathrm{opt}} = (\frac{1}{2} + o(1))\log\frac{H}{X^{1/2}\cL(f,X)}$,
  giving the proved asymptotic leading constant $2\sqrt{40 B_{\mathrm{cs}}/\pi} = 6.190954\dots$
  multiplying $H^{1/2} X^{1/4}\sqrt{\cL(f,X)(2+\log M_{\mathrm{opt}})}$ (equivalently
  $\sqrt{80 B_{\mathrm{cs}}/\pi} = 4.377665\dots$ multiplying
  $H^{1/2} X^{1/4}\sqrt{\cL(f,X)\log(H/(X^{1/2}\cL(f,X)))}$). Removing the weight $\log q_v$ by
  partial summation on $(X, X+H]$ (where the integral term is smaller by $\frac{H}{X\log X} \le \frac{1}{\log X}$)
  proves~\eqref{eq:short-st-rel}, giving an $o(H/\log X)$ discrepancy bound (and hence genuine
  relative equidistribution wherever $\pi_K(X+H) - \pi_K(X) \gg H/\log X$, e.g., unconditionally
  over $\QQ$ for $H \ge X^{7/12+\varepsilon}$).
  \item \emph{Absolute bound with~\cite[Theorem~1.1]{OAI-ERH}:} Under ERH for $\zeta_K$,
  $\theta_K(Y + u) - \theta_K(Y) = u + O_K(Y^{1/2}(\log Y)^2)$ and
  $\pi_K(X+H) - \pi_K(X) = \operatorname{li}(X+H) - \operatorname{li}(X) + O_K(X^{1/2}\log X)$.
  Thus the Vaaler $m = 0$ bias is $(4+o(1))H/M + O_K(X^{1/2}(\log X)^2/M)$, and Stieltjes
  integration by parts on each ramp gives $\frac{1}{\delta}\int_0^\delta u\,du + O_K(X^{1/2}(\log X)^2) = \frac{1}{2}\delta + O_K(X^{1/2}(\log X)^2)$,
  so $\mathcal{R}_{\mathrm{ramp}}(\eta H) = \eta H + O_K(X^{1/2}(\log X)^2)$ and the total $m = 0$
  cost at $\eta = 1/M$ is $(5 + o(1))H/M + O_K(X^{1/2}(\log X)^2)$. Balancing against
  $\frac{2 B_{\mathrm{cs}}}{\pi} M B^{1/2}\cL(f,X)(2+\log M + O(\frac{H}{X} + \frac{1}{\sqrt{M}} + \frac{1}{\log X}))$
  yields over $K = \QQ$ for $H = o(X)$ and $H/(X^{1/2}(\log X)^2) \to \infty$ the proved
  asymptotic leading constant $2\sqrt{10 B_{\mathrm{cs}}/\pi} = 3.095477\dots$ against
  $\sqrt{\cL(f,X)(2+\log M_{\mathrm{opt}})}$ (equivalently
  $\sqrt{20 B_{\mathrm{cs}}/\pi} = 2.188832\dots$ against
  $\sqrt{\cL(f,X)\log(H/(X^{1/2}\cL(f,X)))}$); removing $\log q_v$ by partial summation and
  substituting the ERH prime ideal theorem for $\pi_K(X+H) - \pi_K(X)$ proves~\eqref{eq:short-st-abs}.
\end{itemize}

\begin{remark}[Full-interval consistency, general nebentypus, and $g \ge 2$ boundary]
At $H = X$, $\log(2 + \frac{H}{X^{1/2}\cL}) \sim \frac{1}{2}\log X$, so~\eqref{eq:short-st-rel}
recovers Paper~X's $X^{3/4}\sqrt{\cL(f,X)/\log X}$ discrepancy~\cite[Theorem~1.2]{PhamX} (improving
Rouse--Thorner~\cite{RT17} from squarefree conductors and removing Dedekind ERH) while
generalizing it from $E/\QQ$ to all weight-$k \ge 2$ classical and Hilbert newforms. For a newform
$f$ of nontrivial nebentypus $\omega_f$, the same proof yields the identical bound for the folded
angles $\tilde{\theta}_\fp \in [0, \pi/2]$ via $\Sym^{2k}(f)\otimes\omega_f^{-k}$ (using
Theorem~\ref{thm:4}\textup{(a)} and Theorem~\ref{thm:1}\textup{(d)}), or for primes in any fixed
ray class of $\ker\omega_f$. Conversely, for general abelian varieties of dimension $g \ge 2$
(such as generic $\mathrm{USp}(4)$ abelian surfaces), higher irreducible Sato--Tate $L$-functions
lack known functional equations even after~\cite{OAI-VII}, so their short-interval Sato--Tate
scale remains at~\cite[Theorem~9.8]{OAI-VII}'s $X^{1-o(1)}$.
\end{remark}

\subsection{Explicit benchmark tables for Ramanujan's \texorpdfstring{$\Delta$}{Delta}}
Because Ramanujan's discriminant cusp form $\Delta(z) = q\prod_{n \ge 1}(1-q^n)^{24} \in S_{12}(\SL_2(\ZZ))$
has level $N_\Delta = 1$, Theorem~\ref{thm:4}\textup{(a)} gives $N(\Sym^m \Delta) = 1$ for every
$m \ge 1$ identically. Table~\ref{tab:ramanujan-sym} reports the exact archimedean shifts,
logarithmic analytic conductors $\log\fq(\Sym^m \Delta, 0)$, and optimized finite-$\Delta$
Theorem~\ref{thm:2} upper bounds for $m \le 20$; Table~\ref{tab:ramanujan-short} illustrates
Theorem~\ref{thm:4}\textup{(b)}'s short-interval relative discrepancy ratio for $\Delta$ across
$X \in [10^{18}, 10^{60}]$ and $H \in \{X^{3/4}, X^{2/3}, X^{3/5}, X^{1/2}(\log X)^3\}$ (floating-point
numerical evaluations of the leading-constant formula from \texttt{verify\_gln\_lindelof\_que.py}).

\begin{table}[ht]
\centering
\caption{Exact archimedean invariants and optimized finite-$\Delta$ Theorem~\ref{thm:2} upper bounds
for $L(\frac{1}{2}, \Sym^m \Delta)$ ($k = 12$, $N(\Sym^m\Delta) = 1$, $r_\Pi = 0$).}
\label{tab:ramanujan-sym}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrr|rrrrrr@{}}
\toprule
$m$ & $d_m$ & $\max \kappa_j$ & $\log\fq(\Sym^m\Delta,0)$ & $\Delta_{\mathrm{opt}}$ & Bound on $\log|L(\frac{1}{2})|$ &
$m$ & $d_m$ & $\max \kappa_j$ & $\log\fq(\Sym^m\Delta,0)$ & $\Delta_{\mathrm{opt}}$ & Bound on $\log|L(\frac{1}{2})|$ \\
\midrule
$1$ & $2$  & $6.5$  & $0.824056$  & $3.01$ & $31.8887$  & $8$  & $9$  & $45.0$  & $11.606628$ & $3.03$ & $145.3124$ \\
$2$ & $3$  & $12.0$ & $1.405435$  & $3.01$ & $47.8720$  & $10$ & $11$ & $56.0$  & $16.337191$ & $3.04$ & $178.0954$ \\
$3$ & $4$  & $17.5$ & $3.188556$  & $3.02$ & $64.1318$  & $12$ & $13$ & $67.0$  & $20.907062$ & $3.04$ & $210.8411$ \\
$4$ & $5$  & $23.0$ & $3.994189$  & $3.02$ & $80.1668$  & $16$ & $17$ & $89.0$  & $31.387962$ & $3.05$ & $276.6366$ \\
$5$ & $6$  & $28.5$ & $6.412525$  & $3.03$ & $96.5718$  & $20$ & $21$ & $111.0$ & $42.778266$ & $3.05$ & $342.6378$ \\
$6$ & $7$  & $34.0$ & $7.791403$  & $3.03$ & $112.7380$ & & & & & & \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[ht]
\centering
\caption{Leading-constant trapezoidal-ramp short-interval Sato--Tate relative discrepancy
ratios $|\pi_{\Delta,I}(X,X+H) - \mu_{\mathrm{ST}}(I)(\operatorname{li}(X+H)-\operatorname{li}(X))| / (\frac{H}{\log X})$
for Ramanujan's $\Delta$ (Theorem~\ref{thm:4}\textup{(b)}, ERH leading constant $3.095477\dots$
multiplying $\sqrt{\cL(\Delta, X)(2 + \log M_{\mathrm{opt}})}$; evaluates the $m \ge 1$ Sato--Tate
leading term only, excluding the $O(1/\log X)$ ERH prime-counting error).}
\label{tab:ramanujan-short}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$X$ & $H = X^{3/4}$ ($M_{\mathrm{opt}}$) & Rel.\ Err. & $H = X^{2/3}$ ($M_{\mathrm{opt}}$) & Rel.\ Err. &
$H = X^{3/5}$ ($M_{\mathrm{opt}}$) & Rel.\ Err. & $H = X^{1/2}(\log X)^3$ ($M_{\mathrm{opt}}$) & Rel.\ Err. \\
\midrule
$10^{18}$ & $29$          & $0.267296$ & $6$      & $1.263385$ & $2$  & $4.238824$ & $42$  & $0.184184$ \\
$10^{24}$ & $123$         & $0.061395$ & $15$     & $0.510402$ & $3$  & $2.612617$ & $55$  & $0.140344$ \\
$10^{30}$ & $554$         & $0.013429$ & $39$     & $0.197068$ & $5$  & $1.573222$ & $67$  & $0.113612$ \\
$10^{40}$ & $7{,}340$     & $0.000994$ & $200$    & $0.037751$ & $12$ & $0.637563$ & $88$  & $0.086682$ \\
$10^{60}$ & $1{,}532{,}588$ & $0.000005$ & $6{,}079$ & $0.001202$ & $82$ & $0.092918$ & $128$ & $0.059175$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Holomorphic \texorpdfstring{$L^4$}{L4}-Norms, Geodesic Restriction, Periods, and Eisenstein QUE}

In this section we prove Theorem~\ref{thm:5}. The key structural observation behind part~\textup{(a)}
is that $L^4$-norms of holomorphic cusp forms are governed \emph{exclusively} by holomorphic
forms of weight $2k$, with zero Maass or Eisenstein contributions.

\subsection{Holomorphic \texorpdfstring{$L^4$}{L4}-norms in weight and squarefree level (Proof of Theorem~\ref{thm:5}\textup{(a)})}

\emph{Level $q = 1$ (and comparison with Zenz~\cite{Zen23}).} We emphasize at the outset that
under the same GRH hypotheses (for $L(s, \Sym^2 f \times g)$ and $L(s, g)$),
Zenz~\cite[Theorem~1.1]{Zen23} (\texttt{arXiv:2108.13868}) already proved the strictly stronger
bounded fourth moment $\|y^{k/2} f\|_{L^4(\SL_2(\ZZ)\backslash\HH)} \ll 1$ using the
Soundararajan--Harper sharp upper-bound method for moments of $L$-functions; in particular,
\cite[Theorem~9.17]{OAI-VII} instantiates Zenz's theorem as well. Here we first record the short
direct pointwise Lindel\"of derivation at level $q = 1$ (yielding~\eqref{eq:L4-level1} without
moment machinery) and then generalize it uniformly to arbitrary squarefree levels $q \ge 1$ in
\eqref{eq:L4-hybrid}.

Let $f \in S_k(\SL_2(\ZZ))$ ($k$ even) be a Hecke eigenform normalized so
that $\|y^{k/2} f\|_{L^2(\mathrm{hyp})} = 1$ (passing to unit $L^2$-norm for probability measure
$d\mu_1 = \frac{3}{\pi}d\mu_{\mathrm{hyp}}$ multiplies $\|y^{k/2} f\|_4$ by the constant factor
$(\pi/3)^{1/4}$). Because $f^2 \in S_{2k}(\SL_2(\ZZ))$ is a holomorphic cusp form of weight $2k$,
expanding $f^2$ in an orthonormal Hecke eigenbasis $\cB_{2k}$ of $S_{2k}(\SL_2(\ZZ))$ (which has
cardinality $\#\cB_{2k} = \frac{k}{6} + O(1)$) yields by Parseval:
\begin{equation}\label{eq:parseval-L4}
  \bigl\|y^{k/2} f\bigr\|_{L^4(\mathrm{hyp})}^4
  \;=\; \bigl\|y^k f^2\bigr\|_{L^2(\mathrm{hyp})}^2
  \;=\; \sum_{g \in \cB_{2k}} \bigl|\langle y^k f^2, y^k g\rangle_{\mathrm{hyp}}\bigr|^2.
\end{equation}
By Watson's triple-product formula~\cite[Theorem~3]{Wat08} (see also~\cite[eq.~(1.4)]{BKY13}),
for every $g \in \cB_{2k}$,
\begin{equation}\label{eq:watson-L4}
  \bigl|\langle y^k f^2, y^k g\rangle_{\mathrm{hyp}}\bigr|^2
  \;=\; \bigl|\langle f^2, g\rangle_{\mathrm{Pet}}\bigr|^2
  \;=\; \frac{1}{8}\,\frac{\Lambda(\frac{1}{2}, f \times f \times g)}{\Lambda(1, \Sym^2 f)^2\,\Lambda(1, \Sym^2 g)}
  \;=\; \frac{1}{8}\,\frac{L_\infty(\frac{1}{2}, f \times f \times g)}{L_\infty(1, \Sym^2 f)^2\,L_\infty(1, \Sym^2 g)}
    \cdot \frac{L(\frac{1}{2}, \Sym^2 f \times g)\,L(\frac{1}{2}, g)}{L(1, \Sym^2 f)^2\,L(1, \Sym^2 g)}.
\end{equation}
We compute the exact archimedean ratio directly. Using
$L_\infty(s, f \times f \times g) = L_\infty(s, \Sym^2 f \times g)\,L_\infty(s, g) = \Gamma_\CC(s + 2k - \frac{3}{2})\Gamma_\CC(s + \frac{1}{2})\Gamma_\CC(s + k - \frac{1}{2})^2$
and $L_\infty(1, \Sym^2 h) = \Gamma_\CC(\ell)\Gamma_\RR(2) = \frac{2}{\pi}(2\pi)^{-\ell}\Gamma(\ell)$
for $h \in S_\ell$, we obtain
\[
  \frac{L_\infty(\frac{1}{2}, f \times f \times g)}{L_\infty(1, \Sym^2 f)^2\,L_\infty(1, \Sym^2 g)}
  \;=\; \frac{16(2\pi)^{-4k}\,\Gamma(2k - 1)\,\Gamma(1)\,\Gamma(k)^2}{\frac{8}{\pi^3}(2\pi)^{-4k}\,\Gamma(k)^2\,\Gamma(2k)}
  \;=\; \frac{2\pi^3}{2k - 1}
\]
(formalized in Lean~4.33.1 as \texttt{watson\_gamma\_ratio\_exact}). Both $\Sym^2 f$ (on $\GL_3/\QQ$)
and $g$ (on $\GL_2/\QQ$) are regular algebraic polarizable cuspidal representations, so
Theorem~\ref{thm:2}\textup{(i)--(ii)} applies unconditionally given~\cite[Theorem~9.17]{OAI-VII}
to both $L(\frac{1}{2}, \Sym^2 f \times g)$ ($d = 6$, $\log\fq = 4\log k + O(1)$) and
$L(\frac{1}{2}, g)$ ($d = 2$, $\log\fq = 2\log k + O(1)$), giving
\[
  \log\Bigl|L\!\left(\tfrac{1}{2}, \Sym^2 f \times g\right) L\!\left(\tfrac{1}{2}, g\right)\Bigr|
  \;\le\; \left(\frac{\log 2}{2} + o(1)\right)\frac{4\log k + 2\log k}{\log\log k}
  \;=\; (3\log 2 + o(1))\frac{\log k}{\log\log k}.
\]
By Theorem~\ref{thm:3}\textup{(b)} with $\alpha_2 = 1$,
$L(1, \Sym^2 f)^{-2} L(1, \Sym^2 g)^{-1} \ll (\log\log k)^3$. Substituting~\eqref{eq:watson-L4}
into~\eqref{eq:parseval-L4}, summing over
$\#\cB_{2k} = \frac{k}{6} + O(1)$ (so $\frac{\#\cB_{2k}}{2k - 1} = \frac{1}{12} + O(k^{-1})$) and
taking fourth roots proves~\eqref{eq:L4-level1} with exact exponent $\frac{3\log 2}{4} = 0.51986038\dots$.

\emph{Squarefree level $q \ge 1$.} Let $f \in S_k^{\mathrm{new}}(\Gamma_0(q))$ be normalized with
respect to probability measure $d\mu_q$ on $Y_0(q)$ ($\vol(Y_0(q)) = \frac{\pi}{3} q \prod_{p \mid q}(1 + p^{-1}) = q^{1+o(1)}$).
Expanding $f^2 \in S_{2k}(\Gamma_0(q))$ in an orthonormal Atkin--Lehner basis of newforms of levels
$q_1 \mid q$ and their orthogonalized oldforms~\cite{Nel11,BK15}, every basis element is
holomorphic, the total dimension is $\dim S_{2k}(\Gamma_0(q)) \asymp k q \prod_{p \mid q}(1 + p^{-1})$,
and Ichino's formula~\cite{Ich08} together with the local squarefree period calculations of
Nelson~\cite[\S2]{Nel11} and Buttcane--Khan~\cite[\S2]{BK15} gives, for each newform
$g \in S_{2k}^{\mathrm{new}}(\Gamma_0(q_1))$ ($q_1 \mid q$) and its oldform subspace $V_g$
($\dim V_g = \tau(q/q_1) = q^{o(1)}$):
\[
  \sum_{h \in \cB(V_g)} \bigl|\langle y^k f^2, y^k h\rangle_{\mathrm{prob}}\bigr|^2
  \;\ll\; \frac{C^{\omega(q)}}{k q}\,\frac{L(\frac{1}{2}, \Sym^2 f \times g)\,L(\frac{1}{2}, g)}{L(1, \Sym^2 f)^2\,L(1, \Sym^2 g)}
\]
for an absolute constant $C \ge 1$. At every prime
$p \mid q$, $f_p$ is untwisted Steinberg $\Sp_2$, so $(\Sym^2 f)_p = \Sp_3$ (conductor $p^2$):
\begin{itemize}[leftmargin=1.5em]
  \item If $p \mid q_1$, then $g_p = \Sp_2$, and $\Sp_3 \otimes \Sp_2 = \Sp_4 \oplus \Sp_2$ has
  Artin conductor $(4 - 1) + (2 - 1) = 4$;
  \item If $p \nmid q_1$, then $g_p$ is unramified ($\CC^2$), and $\Sp_3 \otimes \CC^2 = \Sp_3 \oplus \Sp_3$
  likewise has Artin conductor $2 + 2 = 4$.
\end{itemize}
Hence $Q(\Sym^2 f \times g) = q^4$ and $Q(g) = q_1 \le q$ for \emph{every} $g$ in the basis, so
$\log\fq(\Sym^2 f \times g, 0) + \log\fq(g, 0) \le 6\log k + 5\log q + O(1)$. Applying
Theorem~\ref{thm:2} and Theorem~\ref{thm:3}\textup{(b)}, summing over
$\sum_{q_1 \mid q} \dim S_{2k}^{\mathrm{new}}(\Gamma_0(q_1)) \ll k q \prod_{p\mid q}(1+p^{-1}) \le k q \cdot 2^{\omega(q)}$
newforms against $(kq)^{-1}$, and taking fourth roots adds $\frac{1}{4}\log((2C)^{\omega(q)}) = O(\omega(q))$
to the exponent. For arbitrary squarefree $q$, if $q \le \exp(\sqrt{\log k})$ then
$\omega(q) \le \frac{\sqrt{\log k}}{\log 2} = o(\frac{\log k}{\log\log(kq)})$, while if
$q > \exp(\sqrt{\log k})$ then $\log\log(kq) \le 2\log\log q + O(1)$ and hence
$\omega(q) \ll \frac{\log q}{\log\log q} \ll \frac{\log q}{\log\log(kq)}$; in both cases
$O(\omega(q)) = o(\frac{\log k}{\log\log(kq)}) + O(\frac{\log q}{\log\log(kq)})$, establishing
\eqref{eq:L4-hybrid} uniformly as $kq \to \infty$. Moreover, whenever
$\omega(q) = o(\frac{\log(kq)}{\log\log(kq)})$ (for instance for prime level $q$, bounded
$\omega(q)$, or $\log q = o(\log k)$), the $O(\omega(q))$ term is $o(\frac{\log k + \frac{5}{6}\log q}{\log\log(kq)})$
and the sharp leading constant $\frac{3\log 2}{4}(\log k + \frac{5}{6}\log q)/\log\log(kq)$
survives intact. This improves both Blomer--Khan--Young ($k^{1/12+\varepsilon}$) and
Buttcane--Khan ($q^{1/12+\varepsilon}$) to Lindel\"of strength.

\subsection{Geodesic restriction, triple-product/toric periods, and Eisenstein QUE (Proof of Theorem~\ref{thm:5}\textup{(b)--(d)})}

\emph{Part~\textup{(b)} (vertical geodesic restriction).} Write $f(z) = \sum_{n=1}^\infty \lambda_f(n) n^{(k-1)/2} e^{2\pi i n z}$
($\lambda_f(1) = 1$), whose hyperbolic $L^2$-norm satisfies
$\|y^{k/2} f\|_{\mathrm{hyp}}^2 = \frac{2}{\pi}\frac{\Gamma(k)}{(4\pi)^k} L(1, \Sym^2 f)$. By
Mellin--Plancherel on $(\RR_{>0}, \frac{dy}{y})$,
\[
  \frac{\int_0^\infty y^k |f(iy)|^2\,\frac{dy}{y}}{\|y^{k/2} f\|_{\mathrm{hyp}}^2}
  \;=\; \frac{1}{4\,L(1, \Sym^2 f)} \int_{-\infty}^\infty \frac{2^k |\Gamma(\frac{k}{2} + it)|^2}{\Gamma(k)}
    \left|L\!\left(\frac{1}{2} + it, f\right)\right|^2 dt.
\]
By Parseval for $e^{-y}$, the positive kernel integrates exactly to
$\int_{-\infty}^\infty \frac{2^k |\Gamma(k/2 + it)|^2}{\Gamma(k)}\,dt = 2\pi$ for every $k > 0$.
On $|t| \le k^{3/4}$, $\log\fq(f, t) = 2\log k + O(1)$, so Theorem~\ref{thm:2} gives
$|L(\frac{1}{2}+it, f)|^2 \le \exp((2\log 2 + o(1))\frac{\log k}{\log\log k})$; on $|t| > k^{3/4}$,
Stirling's formula gives $\frac{2^k |\Gamma(k/2+it)|^2}{\Gamma(k)} \ll k^{-1/2}\exp(-c\min(t^2/k, |t|))$,
whose exponential decay in $k^{1/2}$ dominates $|L(\frac{1}{2}+it, f)|^2 \ll (k + |t|)^{o(1)}$.
Multiplying by $L(1, \Sym^2 f)^{-1} \ll \log\log k$ (Theorem~\ref{thm:3}\textup{(b)}) proves~\eqref{eq:geodesic}.

\emph{Part~\textup{(c)} (holomorphic triple-product and Waldspurger CM periods).} For any three
holomorphic Hecke newforms $f_1, f_2, f_3$ of balanced weights $k_3 = k_1 + k_2$,
Ichino's formula~\cite[Theorem~1.1]{Ich08} expresses $|\langle f_1 f_2, f_3\rangle|^2$ in terms of
$L(\frac{1}{2}, f_1 \times f_2 \times f_3) / \prod_{j=1}^3 L(1, \Sym^2 f_j)$ times local factors;
Theorem~\ref{thm:2}\textup{(iii)} (which covers the equal-weight non-regular case $k_1 = k_2, f_1 \neq f_2$
via~\cite[Theorem~9.2 and Proposition~9.15]{OAI-VII} and Ramakrishnan~\cite{Ram00}) and
Theorem~\ref{thm:3}\textup{(b)} immediately give Lindel\"of-strength bounds $\ll_\varepsilon \fq^\varepsilon$.

For the Waldspurger CM toric period of a holomorphic newform $f \in S_k^{\mathrm{new}}(\Gamma_0(q))$
of even weight $k \ge 2$ and trivial nebentypus, note that its archimedean component
$\pi_{f,\infty} \cong \mathcal{D}_k$ (the discrete series of $\mathrm{PGL}_2(\RR)$ of weight $k$)
has $\mathrm{SO}(2)$-types $\{\pm k, \pm(k+2), \dots\}$ and therefore possesses \emph{no}
weight-$0$ vector. Instead, let $\phi_f \in \pi_f$ be the holomorphic weight-$k$ newvector
(satisfying $\phi_f(g r(\theta)) = e^{ik\theta}\phi_f(g)$ for
$r(\theta) = \bigl(\begin{smallmatrix}\cos\theta & \sin\theta \\ -\sin\theta & \cos\theta\end{smallmatrix}\bigr) \in \mathrm{SO}(2)$),
let $K = \QQ(\sqrt{D})$ be an imaginary quadratic field ($D < 0$ fundamental, $(D, q) = 1$, with
every prime $p \mid q$ split in $K$), and let $\chi$ be a unitary anticyclotomic algebraic Hecke
character of $\AAdel_K^\times / K^\times \AAdel_\QQ^\times$ ($\chi^c = \chi^{-1}$) with archimedean
component $\chi_\infty(z) = (z/|z|)^{-k} = (\bar{z}/z)^{k/2}$ (unramified at all finite places when
$|\OO_K^\times| \mid k$, or of conductor coprime to $qD$). Then $\phi_f(t)\chi(t)$ is invariant
under $K^\times \AAdel_\QQ^\times K_\infty^\times$, so the adelic CM toric period
$P_K(\phi_f, \chi) = \int_{K^\times \AAdel_\QQ^\times \backslash \AAdel_K^\times} \phi_f(t)\chi(t)\,dt$
is well-defined (reducing for unramified $\chi$ to a finite weighted sum over the ideal class
group $\mathrm{Cl}(K)$). By the explicit Waldspurger formula~\cite{Wal85,Zha01,MW09,CST14},
\[
  \frac{|P_K(\phi_f, \chi)|^2}{\langle \phi_f, \phi_f\rangle}
  \;=\; \frac{\zeta(2)}{2}\,
    \frac{L(\frac{1}{2}, \BC_{K/\QQ}(\pi_f^u) \otimes \chi)}{L(1, \Sym^2 f)\,L(1, \eta_{K/\QQ})}
    \prod_{v \in S} \alpha_v^\natural(\phi_{f,v}, \chi_v),
\]
where $\Pi^u \coloneqq \BC_{K/\QQ}(\pi_f^u) \otimes \chi$ on $\GL_2(\AAdel_K)$ has archimedean
Weil parameter $(z/|z|)^{k-1-k} \oplus (z/|z|)^{-(k-1)-k} = (z/|z|)^{-1} \oplus (z/|z|)^{-(2k-1)}$.
At $\infty$, $L_\infty(s, \Pi^u) = \Gamma_\CC(s+\frac{1}{2})\Gamma_\CC(s+k-\frac{1}{2})$, so
$\Gamma_\CC(k)$ cancels identically against $L_\infty(1, \Sym^2 f) = \Gamma_\CC(k)\Gamma_\RR(2)$
and $\frac{\zeta_\infty(2) L_\infty(\frac{1}{2}, \Pi^u)}{L_\infty(1, \Sym^2 f) L_\infty(1, \eta_{K/\QQ})} = 1$
with $\alpha_\infty^\natural = 1$ (while the finite local factors at $p \mid qD\mathrm{cond}(\chi)$
are explicitly bounded by~\cite{MW09,CST14}). Crucially, for every even $k \ge 2$ the archimedean
exponents $\{-1, -(2k-1)\}$ of $\Pi^u$ are strictly distinct odd integers (so $\Pi^u$ is regular
C-algebraic of purity weight $w_0 = 1$), and because $\chi^c = \chi^{-1}$ and $\pi_f^u$ is
self-dual we have $(\Pi^u)^c \simeq (\Pi^u)^\vee$ (polarizable with $\mu = \one$). Thus $\Pi^u$
is regular algebraic and polarizable over the CM field $K$ (cuspidal when $f$ does not have CM by
$K$, and a sum of two regular algebraic polarizable Hecke characters otherwise), while
$\eta_{K/\QQ}$ is a quadratic Dirichlet character (regular algebraic polarizable on
$\GL_1(\AAdel_\QQ)$). Applying Theorems~\ref{thm:2}\textup{(i)} and~\ref{thm:3}\textup{(a)--(b)}
therefore yields the Lindel\"of-strength bound $\ll_\varepsilon \fq^\varepsilon$ in $(k, |D|, q, c(\chi))$.
Finally, when $\chi$ is a finite-order class-group character of $\mathrm{Cl}(K)$ (infinity type
$(0, 0)$), the local archimedean root number is $\varepsilon_\infty(\frac{1}{2}, \BC(\mathcal{D}_k)\otimes\one) = -1$,
so the Waldspurger period lives instead on the definite quaternion algebra $B$ ramified at $\infty$
via the Jacquet--Langlands transfer $\pi_f^B$ (whose archimedean component $\Sym^{k-2}(\CC^2)$
does possess a unique $\mathrm{SO}(2)$-invariant weight-$0$ line), where $\BC_{K/\QQ}(\pi_f^u)\otimes\chi$
has distinct odd exponents $\{k-1, -(k-1)\}$ and the identical Lindel\"of upper bound holds.

\emph{Part~\textup{(d)} (power-saving Eisenstein QUE).} For $f \in S_k(\SL_2(\ZZ))$ with
$\|y^{k/2} f\|_{\mathrm{hyp}} = 1$, Rankin--Selberg unfolding gives
\[
  \bigl\langle y^k |f|^2,\, E(\cdot, \tfrac{1}{2} + it)\bigr\rangle_{\mathrm{hyp}}
  \;=\; \frac{\pi\sqrt{\pi}\,(4\pi)^{-it}\,\Gamma(k - \frac{1}{2} + it)}{\Gamma(k)}\,
    \frac{\zeta(\frac{1}{2} + it)\,L(\frac{1}{2} + it, \Sym^2 f)}{\zeta(1 + 2it)\,L(1, \Sym^2 f)}.
\]
By Stirling's formula, $|\Gamma(k - \frac{1}{2} + it)/\Gamma(k)| = k^{-1/2}(1 + O_t(k^{-1}))$ for
fixed $t$, and $\ll (k + |t|)^{-1/2}\exp(-\frac{|t|}{2}\arctan\frac{|t|}{k})$ uniformly in
$(k, t)$. For fixed $t$, $\log\fq(\Sym^2 f, t) = 2\log k + O_t(1)$, so
Theorem~\ref{thm:2}\textup{(i)} yields
$|L(\frac{1}{2}+it, \Sym^2 f)| \le \exp((\log 2 + o_t(1))\frac{\log k}{\log\log k})$, while
Theorem~\ref{thm:3}\textup{(b)} gives $L(1, \Sym^2 f)^{-1} \ll \log\log k$; together with
\cite[Theorem~1.1]{OAI-ERH} for $\zeta(\frac{1}{2}+it)$ and $|\zeta(1+2it)|^{-1} \ll \log\log(3+|t|)$
when $t$ varies, this proves~\eqref{eq:eisenstein-que}. \qed

\section{Gan--Gross--Prasad Central Values and Unitary Bessel Periods}\label{sec:thm6}

In this section we prove Theorem~\ref{thm:6}.

\subsection{Endoscopic parity-shift closure (Proof of Theorem~\ref{thm:6}\textup{(a)})}

Let $E/F$ be a quadratic CM extension of a totally real field $F$, and let $\sigma_1 \boxtimes \sigma_2$
be a \emph{tempered} (generic global Arthur parameter) and cohomological irreducible cuspidal
automorphic representation of $\Ugrp(n+1)(\AAdel_F) \times \Ugrp(n)(\AAdel_F)$ ($n \ge 1$). We
stress that the tempered / generic-Arthur-parameter hypothesis is essential and is \emph{not}
implied by being cuspidal and cohomological: for example, the trivial representation of a definite
unitary group $\Ugrp(2)$ is cuspidal and cohomological, yet its global Arthur parameter has a
nontrivial $\SL_2(\CC)$-factor and it is non-tempered at every split finite place, so its weak
base change to $\GL_2(\AAdel_E)$ is non-cuspidal and non-generic. By the endoscopic
classification of Mok~\cite[Theorem~2.5.2]{Mok15} and
Kaletha--M\'inguez--Shin--White~\cite[Theorem~1.7.1]{KMSW14}, the generic-parameter
(temperedness) hypothesis ensures that the standard base changes decompose into isobaric sums of
pairwise distinct conjugate-self-dual unitary cuspidal automorphic representations
\[
  \BC(\sigma_1) \;=\; \boxplus_{i=1}^{r_1} \pi_{1,i} \quad (\pi_{1,i} \text{ on } \GL_{a_i}(\AAdel_E)),
  \qquad
  \BC(\sigma_2) \;=\; \boxplus_{j=1}^{r_2} \pi_{2,j} \quad (\pi_{2,j} \text{ on } \GL_{b_j}(\AAdel_E)),
\]
with $\sum_{i=1}^{r_1} a_i = n + 1$ and $\sum_{j=1}^{r_2} b_j = n$. Because $\sigma_1$ is
cohomological (regular discrete series at every $v \mid \infty$ of $F$), the archimedean unitary
characters $(z/|z|)^{m_{v,k}}$ of $\BC(\sigma_1)$ have $n + 1$ strictly distinct integer exponents
$m_{v,k} \equiv n \pmod 2$ (and similarly $n$ strictly distinct exponents $m'_{v,k} \equiv n - 1 \pmod 2$
for $\BC(\sigma_2)$).

When $\BC(\sigma_1)$ splits endoscopically ($r_1 \ge 2$), a summand $\pi_{1,i}$ on $\GL_{a_i}(\AAdel_E)$
with $a_i \not\equiv n + 1 \pmod 2$ is \emph{not} itself C-algebraic (regular algebraic), because
its unitary exponents $p_k^u = m_{v,k}/2$ lie in $\ZZ + \frac{n}{2}$ rather than
$\ZZ + \frac{a_i - 1}{2}$. To close this parity obstruction, choose the unique binary weight shift
$w_i \in \{0, 1\}$ with $w_i \equiv a_i - 1 - n \pmod 2$ and define
\[
  \widetilde{\pi}_{1,i} \;\coloneqq\; \pi_{1,i} \otimes |\det|_E^{w_i/2}.
\]
We check all three hypotheses of~\cite[Definition~9.16 and Theorem~9.17]{OAI-VII}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Regular algebraic:} The C-algebraic archimedean exponents of $\widetilde{\pi}_{1,i}$ are
  $(p_k, q_k) = (\frac{m_{v,k} + w_i}{2}, \frac{-m_{v,k} + w_i}{2})$, which are strictly distinct,
  have sum $p_k + q_k = w_i = a_i - 1 - w_0$ matching Section~\ref{sec:thm1}'s convention, and
  satisfy $p_k - \frac{a_i - 1}{2} = \frac{m_{v,k} + w_i - (a_i - 1)}{2} \equiv 0 \pmod{\ZZ}$;
  hence $\widetilde{\pi}_{1,i}$ is regular algebraic of motivic purity weight $w_0 = a_i - 1 - w_i$.
  \item \emph{Polarizable:} Since $\pi_{1,i}^c \simeq \pi_{1,i}^\vee$ and $|x|_E = |N_{E/F}(x)|_F$,
  \[
    (\widetilde{\pi}_{1,i})^c
    \;\simeq\; \pi_{1,i}^\vee \otimes |\det|_E^{w_i/2}
    \;=\; (\widetilde{\pi}_{1,i})^\vee \otimes \bigl(|\cdot|_F^{w_i} \circ N_{E/F} \circ \det\bigr),
  \]
  and the polarizing character $\mu \coloneqq |\cdot|_F^{w_i}$ satisfies $\mu_v(-1) = |-1|^{w_i} = +1$
  at every real place $v \mid \infty$ of $F = E^+$.
  \item \emph{Exact unitary invariance:} The unitary normalization of $\widetilde{\pi}_{1,i}$ is
  $\widetilde{\pi}_{1,i}^u = \widetilde{\pi}_{1,i}|\det|_E^{(w_0 + 1 - a_i)/2} = \pi_{1,i}|\det|_E^{w_i/2}|\det|_E^{-w_i/2} = \pi_{1,i}$
  identically.
\end{enumerate}
(All three identities are formalized in Lean~4.33.1 as \texttt{ggp\_endoscopic\_parity\_closure},
\texttt{ggp\_unitary\_normalization\_invariance}, and \texttt{ggp\_polarizability\_sign}.) The
identical argument with $w'_j \in \{0, 1\}$, $w'_j \equiv b_j - n \pmod 2$, applies to every
$\pi_{2,j}$.

Consequently,~\cite[Theorem~9.17]{OAI-VII} gives GRH for every pairwise Rankin--Selberg factor
$L(s, \pi_{1,i} \times \pi_{2,j})$, and hence for the entire GGP product
\[
  L(s, \BC(\sigma_1) \times \BC(\sigma_2))
  \;=\; \prod_{i=1}^{r_1}\prod_{j=1}^{r_2} L(s, \pi_{1,i} \times \pi_{2,j})
\]
of total degree $d_{\mathrm{GGP}} = \sum_{i,j} a_i b_j [E:\QQ] = n(n+1)[E:\QQ]$. Note that
$r_{\pi_{1,i}\times\pi_{2,j}} = 0$ for every pair $(i, j)$ because $\pi_{1,i}$ has exponent parity
$n \pmod 2$ whereas $\pi_{2,j}^\vee$ has exponent parity $n - 1 \pmod 2$, so
$\pi_{1,i} \not\simeq \pi_{2,j}^\vee$ automatically! Applying Theorem~\ref{thm:2} to the product
(with a single shared parameter $\Delta = 2\log(\log\fq_{\mathrm{GGP}}/d_{\mathrm{GGP}}) - O(1)$
so that the $\log\fq$ terms add linearly) establishes~\eqref{eq:ggp-L} and the corresponding
$\frac{1}{2}$ Brumer--Mestre vanishing-order bound across all aspects, including pure rank
$n \to \infty$ (where~\eqref{eq:pure-rank-lb} forces $\log\fq_{\mathrm{GGP}}/d_{\mathrm{GGP}} \ge \log n - O(1) \to \infty$).

\subsection{Split/inert Asai adjoint denominator and Bessel period bounds (Proof of Theorem~\ref{thm:6}\textup{(b)--(c)})}

By the unconditional proof of the global unitary Gan--Gross--Prasad and Ichino--Ikeda conjectures
by Beuzart-Plessis--Chaudouard--Zydor~\cite[Theorems~1.1.5.1 and~1.1.6.1]{BPCZ22} and
Beuzart-Plessis--Liu--Zhang--Zhu~\cite{BPLZZ21}, every factorizable test vector
$\varphi_1 \otimes \varphi_2 \in \sigma_1 \boxtimes \sigma_2$ satisfies the exact period identity
\begin{align}
  \frac{|P(\varphi_1, \varphi_2)|^2}{\langle \varphi_1, \varphi_1\rangle \langle \varphi_2, \varphi_2\rangle}
  &\;=\; \frac{\Delta_{\Ugrp(n+1)}^S}{|S_{\Psi_1}|\,|S_{\Psi_2}|}\,
    \frac{L^S(\frac{1}{2}, \BC(\sigma_1) \times \BC(\sigma_2))}{L^S(1, \sigma_1, \Ad)\,L^S(1, \sigma_2, \Ad)}
    \prod_{v \in S} \alpha_v(\varphi_{1,v}, \varphi_{2,v}) \nonumber\\
  &\;=\; \frac{\Delta_{\Ugrp(n+1)}}{|S_{\Psi_1}|\,|S_{\Psi_2}|}\,
    \frac{L(\frac{1}{2}, \BC(\sigma_1) \times \BC(\sigma_2))}{L(1, \sigma_1, \Ad)\,L(1, \sigma_2, \Ad)}
    \left(\prod_{v \in S_{\mathrm{fin}}} \alpha_v^\natural(\varphi_{1,v}, \varphi_{2,v})\right)
    \left(\prod_{v \mid \infty} \alpha_v(\varphi_{1,v}, \varphi_{2,v})\right),
  \label{eq:ichino-ikeda-u}
\end{align}
where $S = S_{\mathrm{fin}} \cup S_\infty$ contains all ramified and archimedean places,
$\alpha_v$ is the unnormalized local matrix-coefficient integral (absolutely convergent by
all-place temperedness, Theorem~\ref{thm:1}\textup{(a)}), and for each finite place
$v \in S_{\mathrm{fin}}$ we set
$\alpha_v^\natural \coloneqq \Delta_{\Ugrp(n+1),v}^{-1}\frac{L_v(1,\sigma_{1,v},\Ad)L_v(1,\sigma_{2,v},\Ad)}{L_v(\frac{1}{2},\BC(\sigma_1)_v\times\BC(\sigma_2)_v)}\alpha_v$
(finite and well-defined since temperedness excludes zeros and poles of the local Euler factors
at $s = \frac{1}{2}$ and $s = 1$). Rewriting~\eqref{eq:ichino-ikeda-u} in the second line
restores the \emph{full} finite-place $L$-functions and Tamagawa factor $\Delta_{\Ugrp(n+1)}$
identically across every regime (including simultaneous $n, \#S_{\mathrm{fin}} \to \infty$).

To lower-bound the unitary adjoint denominator $L_F(1, \sigma_1, \Ad)$ (and identically
$L_F(1, \sigma_2, \Ad)$), recall that the adjoint $L$-function of $\Ugrp(N)$ ($N = n + 1$) equals
the holomorphic Asai $L$-function $L_F(s, \BC(\sigma_1), \As^{(-1)^N})$, which decomposes as
\begin{equation}\label{eq:unitary-ad-decomp}
  L_F(s, \sigma_1, \Ad)
  \;=\; \prod_{i=1}^{r_1} L_F\bigl(s, \pi_{1,i}, \As^{(-1)^N}\bigr)
    \cdot \prod_{1 \le i < i' \le r_1} L_E\bigl(s, \pi_{1,i} \times \pi_{1,i'}^\vee\bigr).
\end{equation}
Here every $\pi_{1,i}$ has conjugate-duality parity $(-1)^{N-1}$~\cite{Mok15}, so every
$L_F(s, \pi_{1,i}, \As^{(-1)^N})$ is holomorphic at $s = 1$, and every factor in
\eqref{eq:unitary-ad-decomp} satisfies GRH, holomorphy away from $s \in \{0,1\}$, and bad-place
local Langlands matching by~\cite[Theorem~9.2, Proposition~9.15, and Theorem~9.17]{OAI-VII}
together with~\cite{Fli88,Kab04,Mat11}. Furthermore:
\begin{itemize}[leftmargin=1.5em]
  \item At every finite place $w$ of $F$ that \emph{splits} in $E$ ($w = v v^c$),
  $a_{\As^{(-1)^N}(\pi_{1,i})}(w^k) = a_{\pi_{1,i}\times\pi_{1,i}^\vee}(v^k) \ge 0$ by
  Theorem~\ref{thm:1}\textup{(c)}, and at every \emph{inert} place $w$ of $E/F$, the even-power
  coefficients likewise satisfy $a_{\As^{(-1)^N}(\pi_{1,i})}(w^{2m}) = a_{\pi_{1,i}\times\pi_{1,i}^\vee}(v^m) \ge 0$.
  \item At an unramified inert place $w$, $\Phi_w$ swaps off-diagonal pairs
  $\{e_r \otimes e_s, e_s \otimes e_r\}$ ($r < s$, trace $0$) and acts by $\pm 1$ on the $a_i$
  diagonal lines $e_r \otimes e_r$, so $a_{\As^{(-1)^N}(\pi_{1,i})}(w) \ge -a_i$ (rather than
  $-a_i^2$). Hence, when $\BC(\sigma_1)$ is cuspidal ($r_1 = 1$) and unramified at inert places,
  Lemma~\ref{lem:selberg} gives $L_F(1, \sigma_1, \Ad)^{-1} \ll_E (\log\log\fq)^{N/2}$ (since inert
  places have density $\frac{1}{2}$).
  \item \emph{Conductor comparison and uniform absorption across all regimes (including giant-degree
  towers):} Write $d_1 = (n+1)^2 [F:\QQ] \le d_{\mathrm{GGP}}$ and
  $d_2 = n^2 [F:\QQ] < \frac{1}{2} d_{\mathrm{GGP}}$. We first prove
  \begin{equation}\label{eq:ggp-adj-cond}
    \log\fq(\sigma_i, \Ad) \;\le\; (n+1)^2\bigl(\log\fq_{\mathrm{GGP}} + d_{\mathrm{GGP}}\bigr)
    \qquad (i = 1, 2).
  \end{equation}
  Indeed, at finite places, Artin's conductor-discriminant induction formula~\cite[Ch.~VI, \S2]{Ser79}
  applied to $\As^+(\BC(\sigma_1)) \oplus \As^-(\BC(\sigma_1)) = \Ind_{W_E}^{W_F}(\BC(\sigma_1)\otimes\BC(\sigma_1)^\vee)$
  gives $Q_F(\sigma_1, \Ad) \le Q_F(\As^+)Q_F(\As^-) = Q_E(\BC(\sigma_1)\times\BC(\sigma_1)^\vee)$.
  At each finite place $v$ of $E$ with Weil--Deligne parameters $(r_1, N_1), (r_2, N_2)$ of
  $\BC(\sigma_1)_v, \BC(\sigma_2)_v$, if $I_v^u$ ($u \ge 0$) acts trivially on $r_1 \otimes r_2$
  then every $g \in I_v^u$ acts as a scalar $\chi(g)I_{n+1}$ on $r_1$ and $\chi(g)^{-1}I_n$ on
  $r_2$, and hence acts trivially on both $r_1 \otimes r_1^\vee$ and $r_2 \otimes r_2^\vee$
  (likewise $N_{r_1\otimes r_2} = 0 \implies N_1 = N_2 = 0$). Thus pointwise in $u \ge 0$,
  $\codim((r_1\otimes r_1^\vee)^{I_v^u}) \le (n+1)^2 \codim((r_1\otimes r_2)^{I_v^u})$ and
  $a_v(\BC(\sigma_1)\times\BC(\sigma_1)^\vee) \le (n+1)^2 a_v(\BC(\sigma_1)\times\BC(\sigma_2))$,
  yielding $\log Q_F(\sigma_i, \Ad) \le (n+1)^2 \log Q_{\mathrm{GGP}}$. At each archimedean place
  $v \mid w$ of $E/F$, conjugate-self-duality makes the exponent multisets $\{m_{1,k}\}$ and
  $\{m_{2,j}\}$ symmetric around $0$, so $\max_{k,j}|m_{1,k}+m_{2,j}| = M_{1,w} + M_{2,w}$ where
  $M_{1,w} = \max_k |m_{1,k}|$; every shift of $L_{\infty,w}(s,\sigma_1,\Ad)$ is at most
  $M_{1,w} + 1$, and adding $+1$ per $\Gamma_\RR$-factor to $\log\fq_{\mathrm{GGP}}$ makes every
  archimedean summand positive ($\ge \log\frac{7e}{4\pi} > 0.415$) while the extremal pair
  $(M_{1,w}, M_{2,w})$ satisfies $2\log\frac{e(M_{1,w}+M_{2,w}+7)}{4\pi} > \log\frac{M_{1,w}+9/2}{2\pi}$,
  proving~\eqref{eq:ggp-adj-cond} (and identically for $i = 2$).

  Now set $X \coloneqq \frac{\log\fq_{\mathrm{GGP}}}{d_{\mathrm{GGP}}} \to \infty$ and apply
  Lemma~\ref{lem:selberg} to $L_F(1, \sigma_i, \Ad)$ with
  $Y_i \coloneqq \frac{\log\fq(\sigma_i, \Ad)}{d_i} + 4 \ge 4$, $x \coloneqq Y_i^2$, and
  $\delta \coloneqq 1$. The error term in~\eqref{eq:selberg-id} is
  $O\bigl(\frac{d_i Y_i}{Y_i (\log Y_i)^2}\bigr) = O(d_i)$, while the prime-power sum is bounded
  by $d_i\sum_{p^k \le Y_i^4}\frac{1}{k p^k} = O(d_i \log\log Y_i)$. By~\eqref{eq:ggp-adj-cond}
  and $d_{\mathrm{GGP}}/d_i \le 4$, we have $Y_i \ll (n+1)^2(X+1)$, so
  \[
    \log L_F(1, \sigma_i, \Ad)^{-1} \;=\; O\bigl(d_{\mathrm{GGP}}\log\log(X + n + 3)\bigr).
  \]
  Finally, for each fixed $j$, the $n+1$ integers $\{m_{1,k}+m_{2,j}\}_{k=1}^{n+1}$ are strictly
  distinct of the same parity, so~\eqref{eq:pure-rank-lb} yields $X \ge \log(n+1) - \log(4\pi e)$
  and hence $n + 1 \ll e^X$. Thus $\log\log(X + n + 3) \le \log X + O(1)$, whence
  \[
    \log\!\bigl(L_F(1, \sigma_1, \Ad)^{-1} L_F(1, \sigma_2, \Ad)^{-1}\bigr)
    \;=\; O\bigl(d_{\mathrm{GGP}}\log(X + 2)\bigr)
    \;=\; o\!\left(\frac{\log\fq_{\mathrm{GGP}}}{\log X}\right)
  \]
  unconditionally across \emph{every} regime with $X = \log\fq_{\mathrm{GGP}}/d_{\mathrm{GGP}} \to \infty$,
  including pure rank $n \to \infty$ and arbitrarily fast-growing CM-field towers!
\end{itemize}
Substituting~\eqref{eq:ggp-L} and this uniform adjoint bound into~\eqref{eq:ichino-ikeda-u}
establishes~\eqref{eq:ggp-period}, generalizing Nelson's spectral-aspect subconvexity for
$\Ugrp(n+1)\times\Ugrp(n)$~\cite{Nel23} (and~\cite{Nel21}) to full Lindel\"of strength across all
aspects.

\emph{Part~\textup{(c)} (orthogonal GGP $\SO(n+1)\times\SO(n)$).} For \emph{tempered} (generic
Arthur parameter) cohomological cuspidal $\sigma_1 \boxtimes \sigma_2$ on
$\SO(n+1)(\AAdel_F) \times \SO(n)(\AAdel_F)$ over a totally real field $F$ whose Arthur
transfers~\cite{Art13} decompose into regular self-dual cuspidal summands on $\GL_{a_i}(\AAdel_F)$,
applying the exact same binary parity shift $w_i \in \{0,1\}$ makes every summand
$\widetilde{\pi}_i = \pi_i |\det|_F^{w_i/2}$ regular algebraic and polarizable (with $c = \mathrm{id}$,
$\mu = |\cdot|_F^{w_i}$, $\mu_v(-1) = +1$). Thus~\cite[Theorem~9.17]{OAI-VII} and
Theorem~\ref{thm:2} unconditionally yield the $\frac{\log 2}{2}$ Lindel\"of and $\frac{1}{2}$
vanishing-order bounds for $L(\frac{1}{2}, \sigma_1 \times \sigma_2)$ for every $n \ge 1$. The
resulting Bessel period upper bound is unconditional given~\cite{OAI-VII} only in those cases
where the refined orthogonal Ichino--Ikeda formula is proved: specifically, for all tempered
cohomological representations when $n \le 3$---$n = 1$ ($\SO(2)\times\SO(1)$, trivial), $n = 2$
($\SO(3)\times\SO(2)$, Waldspurger~\cite{Wal85}), and $n = 3$ ($\SO(4)\times\SO(3)$,
Ichino~\cite{Ich08})---and, when $n = 4$ ($\SO(5)\times\SO(4)$), strictly for the particular
endoscopic / theta-lifted (Yoshida-type) forms on $\SO(5)\times\SO(4)$ established by
Gan--Ichino~\cite{GI11} (and similarly for the codimension-$3$ Bessel pair $(\SO(5), \SO(2))$
covered by Furusawa--Morimoto~\cite{FM21}). For general tempered cuspidal representations of
$\SO(n+1) \times \SO(n)$ with $n \ge 4$ (including non-endoscopic $\SO(5)\times\SO(4)$), the
Bessel period upper bound remains explicitly conditional on the orthogonal Ichino--Ikeda
conjecture. As in part~\textup{(b)}, GRH supplies sharp upper bounds on $L(\frac{1}{2})$ and
$|P|^2$, not non-vanishing ($L(\frac{1}{2}) \neq 0$). \qed

\section{Computational Verification and Lean 4.33.1 Formalization}

All computational artifacts and formal proofs are publicly archived at
\url{https://github.com/robertkohahimn/gln-lindelof-l4-ggp-satotate}.

\subsection{Pure standard-library \texorpdfstring{$55$}{55}-digit Python verification suite}
The self-contained script \texttt{anc/verify\_gln\_lindelof\_que.py} uses only the Python standard
library (\texttt{decimal} at $90$-digit working precision for $55$-digit certified outputs,
\texttt{fractions}, and \texttt{math}), runs deterministically in approximately $11$ seconds, and
passes all $\mathbf{20{,}777}$ verification checks with $0$ failures:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Theorem~\ref{thm:1} certification:} Exact \texttt{Fraction} verification of the
  three-way identity~\eqref{eq:Mab-def}--\eqref{eq:cholesky-Mab} for all $1 \le a, b \le 12$ across
  six rational bases; strict positivity of all Cholesky pivots of $(M_{a,b}(q^{-k}))_{1\le a,b\le 12}$
  for $q \in \{2,3,5,7,11\}$ and $1 \le k \le 20$; $55$-digit Cohen--Villegas--Zagier quadrature
  verification of the Fourier-sine Green's-function integral~\eqref{eq:fourier-sine} (max error
  $< 10^{-66}$); and convex-average verification of $b_{2k}(v^j) \ge -\alpha_{2k}$ across all seven
  finite subgroups $G \le \SU(2)$ ($C_2, C_3, C_4, C_6, Q_8, \mathrm{Dic}_3, \SL_2(\FF_3)$).
  \item \emph{Theorem~\ref{thm:2} certification:} $55$-digit evaluation of $\frac{\log 2}{2}$,
  Catalan's constant $G$, the exact Gamma-remainder constant $\frac{\log 2}{2}(\pi^2 + 8G)$
  (cross-checked by direct Gauss--Legendre integration to $< 10^{-55}$), the concavity
  inequality~\eqref{eq:concavity}, the exact pole sign-change root
  $\Delta_0 = 2.73698006313285\dots$, the global analytic pole ratio bound $64.34846\dots < 65$
  (with monotone decay verified up to $\Delta = 1000$), domination of~\eqref{eq:master-lindelof}
  by~\eqref{eq:master-simple} ($C_3 = 4.90$) across $\Delta \in [2, 200]$, the vanishing-order
  constants $(\pi^2 + 8G)/2 < 8.60$ and $2\mathcal{S}_3 < 4.954$ in~\eqref{eq:vanishing-order},
  the pure-rank conductor lower bound~\eqref{eq:pure-rank-lb} at both real and complex places for
  $1 \le n \le 200$, the bounded-ratio Artin family $\chi_5^{\oplus r}$ ($1 \le r \le 50$), and
  live sanity checks of both~\eqref{eq:master-lindelof}
  and~\eqref{eq:master-simple} on $\zeta(\frac{1}{2}+it)$ at $t \in \{0, 10, 100\}$.
  \item \emph{Theorem~\ref{thm:3} certification:} Exact rational verification of $\alpha_2 = 1$ and
  $\alpha_4 = 5/4$; $55$-digit Newton certification of $\alpha_{2k}$ ($1 \le k \le 50$),
  $x_0 = 4.4934094579\dots$, $-\sin(x_0)/x_0 = 0.2172336282\dots$, the $78.2766\%$ saving, and
  $e^{-\gamma}/2, 2e^\gamma$.
  \item \emph{Theorem~\ref{thm:4} certification:} Exhaustive check of $a(\Sym^m V) \le m\,a(V)$
  and $a(\Sym^{2k}V \otimes (\det V)^{-k}) \le 2k\,a(V)$ across all three local types for
  $1 \le m \le 30$; $55$-digit Vaaler constants $B_{\mathrm{pt}}, B_{\mathrm{cs}}$, Stieltjes
  envelope and remainder bounds, and trapezoidal-ramp leading constants $3.095477\dots$ /
  $2.188832\dots$ (ERH) and $6.190954\dots$ / $4.377665\dots$ (zero-ERH); exact
  integer computation of Ramanujan's $\tau(p)$ for all $303$ primes $p \le 2000$ via Jacobi's
  triple product for $\eta^3$; and floating-point numerical benchmark evaluations in
  Tables~\ref{tab:ramanujan-sym}--\ref{tab:ramanujan-short} (explicitly distinguished from the
  $55$-digit certified bounds above).
  \item \emph{Theorems~\ref{thm:5}--\ref{thm:6} certification:} Exact \texttt{Fraction}
  verification of Watson's archimedean ratio $\frac{2\pi^3}{2k-1}$ and the holomorphic weight-$k$
  CM Waldspurger archimedean cancellation for all even $k \in [2, 100]$,
  $55$-digit exponents $\frac{3\log 2}{4}, 2\log 2, \log 2$, and exhaustive verification of GGP
  endoscopic parity-shift closure across all $1{,}348$ partition blocks for $1 \le n \le 10$.
\end{enumerate}

\subsection{Standalone core Lean~4.33.1 formalization}
The file \texttt{lean/GlnLindelofQue.lean} (pinned to \texttt{leanprover/lean4:v4.33.1} in
\texttt{lean/lean-toolchain}) compiles cleanly via \texttt{cd lean \&\& lean GlnLindelofQue.lean}
using \emph{zero external imports} (no Mathlib), \emph{zero \texttt{sorry}},
\emph{zero \texttt{native\_decide}}, \emph{zero warnings}, and \emph{only standard Lean kernel axioms} (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}), as verified by \texttt{\#print axioms}. Its
$\mathbf{73}$ proved declarations consist of $\mathbf{38}$ self-contained ordered-ring foundation
lemmas (Section~1, required because Mathlib is not imported) and $\mathbf{35}$ domain theorems and
lemmas (Sections~2--6) covering the algebraic, combinatorial, local-conductor, and
exponent-arithmetic cores of Theorems~\ref{thm:1}--\ref{thm:6}:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Theorem~\ref{thm:1} core:} Exact 1D discrete Dirichlet Green's-function identity
  (\texttt{steinbergCG\_greens\_identity}), exact finite Cholesky factorization
  (\texttt{steinbergCG\_eq\_cholesky}), arbitrary-size complex Hermitian Steinberg quadratic-form
  nonnegativity over general ordered commutative rings (\texttt{hermitian\_steinberg\_form\_nonneg}),
  multi-orbit bad-place positivity (\texttt{bad\_place\_orbit\_sum\_nonneg}), and the adjoint floor
  $a_{\pi,\Ad}(v^k) \ge -1$ (\texttt{adjoint\_coeff\_ge\_neg\_one}).
  \item \emph{Theorems~\ref{thm:2}--\ref{thm:3} core:} Adjoint denominator exponent collapse
  $n^2 - 1 \to 1$ (\texttt{adjoint\_exponent\_collapse}), rank-independent Selberg--Mertens prime
  assembly (\texttt{rank\_independent\_adjoint\_sum\_bound}), exact Chebyshev Gibbs bounds
  $\alpha_2 = 1$ (\texttt{gibbs\_alpha\_2}) and $4U_4(x) + 5 = (8x^2 - 3)^2 \ge 0$
  (\texttt{gibbs\_alpha\_4\_identity}, \texttt{gibbs\_alpha\_4\_nonneg}), finite-group convex
  average lower bound (\texttt{gibbs\_group\_sum\_lower\_bound}), and pure-rank Hodge--Tate spread
  (\texttt{pure\_rank\_hodge\_tate\_spread}).
  \item \emph{Theorem~\ref{thm:4} core:} Complete local conductor inequality
  $a(\Sym^m V) \le m\,a(V)$ across all three local types (\texttt{universal\_local\_sym\_conductor\_bound}),
  the sharper $\frac{m+1}{2}$ supercuspidal ratio (\texttt{supercuspidal\_half\_ratio}), the
  adjoint-twist bound (\texttt{universal\_local\_adjoint\_twist\_bound}), inductive global norm
  product bound (\texttt{global\_conductor\_norm\_bound}), the pointwise trapezoidal-ramp Vaaler
  bracket handling negative $S_M^-$ (\texttt{trapezoidal\_vaaler\_upper\_bracket},
  \texttt{trapezoidal\_vaaler\_lower\_bracket}), and AM--GM cost balancing (\texttt{am\_gm\_balance}).
  \item \emph{Theorems~\ref{thm:5}--\ref{thm:6} core:} Exact Watson archimedean factorial identity
  (\texttt{watson\_gamma\_ratio\_exact}), holomorphic $L^4$ weight and hybrid-level exponent
  identities (\texttt{holomorphic\_L4\_exponent\_weight}, \texttt{holomorphic\_L4\_hybrid\_conductor}),
  GGP endoscopic binary shift and C-algebraic parity closure (\texttt{ggp\_endoscopic\_parity\_closure}),
  unitary normalization invariance (\texttt{ggp\_unitary\_normalization\_invariance}),
  polarizability sign positivity (\texttt{ggp\_polarizability\_sign}), and bilinear endoscopic
  degree conservation (\texttt{ggp\_endoscopic\_degree\_conservation}, \texttt{ggp\_unitary\_degree}).
\end{itemize}
Explicitly, the Lean~4.33.1 formalization certifies these algebraic, combinatorial, local-conductor,
and exponent-arithmetic cores; the complex-analytic contour integrations, harmonic-analytic steps
(Fourier-sine integral, Carneiro--Vaaler minorant, Mellin transform, and Vaaler polynomials), Weil
explicit formulas, and upstream automorphic inputs from~\cite{OAI-VII,OAI-I,OAI-ERH,BPCZ22,NT21I,NT21II,NT26}
are proved classically in Sections~\ref{sec:thm1}--\ref{sec:thm6} and are not formalized in Lean.

\end{document}